\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{applemma}{Lemma}[section]
\newtheorem{appprop}[applemma]{Proposition}

\begin{document}

\title{Worst-Case $T$-Count for General $n$-Qubit Unitary Synthesis and All-Width Precision Bounds}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Non-Clifford $T$ gates dominate the resource cost of fault-tolerant quantum computation, yet the worst-case $T$-count required to approximate an arbitrary $n$-qubit unitary $U\in U(N)$ ($N=2^n$) to accuracy $\varepsilon=2^{-L}\le 1/2$ has long remained separated from the $\Omega(N\sqrt{L}+L)$ counting barrier. Here we resolve the optimal exponential rate in the adaptive Clifford+$T$ model and map the complete width--precision--$T$-count phase diagram. Allowing mid-circuit Pauli measurements, resets, and classical Clifford feedback without postselection, every $U\in U(N)$ admits a phase-sensitive full-isometry realization with worst-branch $T$-count and peak live clean ancilla count both $O(N\sqrt{n}+N\sqrt{L}+L)$, attaining the exact optimal scaling $\Theta(N\sqrt{L}+L)$ whenever $L\ge n$ and $\log_2 T_\infty/n\to 1$ whenever $\log_2 L=o(n)$. At any total width $m=n+a$, even channel approximation in half diamond distance requires $1+T_{\mathrm{ch}}=\Omega(\max\{N^2 L/m,\,N\sqrt{L},\,L\})$. This universal converse shows that the width-constrained prior benchmarks ($3/2$ at $\widetilde{O}(N^{1/2})$, $4/3$ at $\widetilde{O}(N^{2/3})$, and $8/7$ at $\widetilde{O}(N^{6/7})$) track their ancilla budgets along the width--magic hyperbola $mT\approx N^2$, and is matched within constant factors whenever $L\ge n$ or $m=O(\sqrt{NL})$ (for channel and projective error at all $a\ge 0$, and phase-sensitive error at $a\ge 1$), down to measurement-free zero-ancilla $\mathrm{SU}(N)$ synthesis at optimal cost $\Theta(4^n L/n)$ for $n\ge 2$. Without ancillas, phase-sensitive synthesis encounters a sharp inclusive determinant obstruction at $d_n=2\sin(\pi/(2\max\{16,N\}))$ with divergence $\Theta(4^n[1+\log_2(1/(\varepsilon-d_n))]/n)$ above $d_n$, vanishing immediately upon adding one clean qubit. Finally, a measurement-free coherent-bypass circuit achieves $O(N^{5/4}(n+1)^{5/8}+N\sqrt{L}+L)$, establishing unrestricted pure-unitary optimality for $L\ge\sqrt{N}(n+1)^{5/4}$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Synthesizing an arbitrary $n$-qubit unitary transformation $U\in U(N)$ ($N=2^n$) over the fault-tolerant Clifford+$T$ gate set is the quantum non-Clifford counterpart of Shannon's circuit-complexity problem. Because $U(N)$ carries $S=N^2=4^n$ real degrees of freedom, volume counting dictates that approximating a worst-case unitary within error $\varepsilon=2^{-L}$ ($L\ge 1$) requires at least $\Omega(N\sqrt{L}+L)$ gates of type $T$ or $T^\dagger$, even with unlimited auxiliary space. For years, however, constructive upper bounds lay far above the optimal exponential rate $2^n$: elementary decompositions into parity rotations require $\widetilde{O}(N^2)$ $T$ gates without ancillas, while state-preparation reductions yield $\widetilde{O}(N^{3/2})$ with $\widetilde{O}(\sqrt{N})$ ancillas~\cite{LowKliuchnikovSchaeffer2018,Rosenthal2023}. A rapid sequence of recent constructions lowered the fixed-error exponent from $3/2$ to $4/3$ via recursive cosine--sine decomposition~\cite{Tan2026}, to $5/4$ via block flattening and dilation~\cite{YuanZhangZi2026}, and to $8/7$ via block-sparse Hamiltonian simulation using $\widetilde{O}(N^{6/7})$ ancillas~\cite{LiuEtAl2026}.

This trajectory leaves three coupled foundational questions open. First, can the worst-case exponential rate for general $n$-qubit unitaries reach the information-theoretic limit $1$ on unknown, potentially reference-entangled inputs? Second, why did successive general algorithms stall at fractional exponents ($3/2\to 4/3\to 5/4\to 8/7$), and what exact law governs the tradeoff between circuit width $m=n+a$, target precision $L$, and non-Clifford gate count? Third, how do mid-circuit measurements, zero auxiliary space, and absolute global phase reshape the attainable boundaries?

Here we answer all three questions within a unified space--magic--precision framework (summarized in Table~\ref{tab:prior_work} and Fig.~\ref{fig:phase_diagram}). Our first main result (Theorem~\ref{thm:adaptive}) constructs an adaptive Clifford+$T$ circuit meeting the strongest phase-sensitive full-isometry criterion---counting workspace leakage, preserving global phase, and inducing a single common isometry across all measurement branches without postselection---with worst-branch $T$-count and peak live clean ancilla count both $O(N\sqrt{n}+N\sqrt{L}+L)$. This lowers the adaptive exponential rate all the way to the optimal value $1$ and settles the exact asymptotic order $\Theta(N\sqrt{L}+L)$ for all $L\ge n$.

\begin{table*}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Worst-case $T$-count and workspace comparison for general $n$-qubit unitary synthesis ($N=2^n$, $S=N^2=4^n$, $m=n+a$, $L=\log_2(1/\varepsilon)\ge 1$). Historical exponents refer to fixed error or $L\le\operatorname{poly}(n)$, where $\widetilde{O}$ suppresses factors polynomial in $n$; asymptotic $\Theta$ entries hold as $SL\to\infty$ (with $1+T=\Theta(F)$ uniformly in Theorem~\ref{thm:allwidth}(c)). Here $F=\max\{SL/m,\,N\sqrt{L},\,L\}$, $G=\max\{S(n+L)/m,\,N\sqrt{n+L},\,L\}$, and $H=SL/m+N\sqrt{NL}+NL$. ``Allowed'' indicates that mid-circuit Pauli measurements, resets, and classical Clifford feedback are permitted by the model.}
\label{tab:prior_work}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Construction / Bound & Clean Ancillas $a$ & Mid-Circuit Meas. & Precision Regime & Worst-Case $T$-Count \\
\midrule
Elementary rotation decomposition (up to phase) & $0$ & No & $L\le\operatorname{poly}(n)$ & $\widetilde{O}(N^2)$ \\
State-preparation reduction~\cite{LowKliuchnikovSchaeffer2018,Rosenthal2023} & $\widetilde{O}(\sqrt{N})$ & No & $L\le\operatorname{poly}(n)$ & $\widetilde{O}(N^{3/2})$ \\
Recursive CSD synthesis~\cite{Tan2026} & $\widetilde{O}(N^{2/3})$ & No & Fixed error & $O(N^{4/3}n^{2/3})$ \\
Block flattening and dilation~\cite{YuanZhangZi2026} & Ancilla-assisted & No & $L\le\operatorname{poly}(n)$ & $\widetilde{O}(nN^{5/4}(n+L)^{5/8})$ \\
Block-sparse Hamiltonian simulation~\cite{LiuEtAl2026} & $\widetilde{O}(N^{6/7})$ & No & $L\le\operatorname{poly}(n)$ & $\widetilde{O}(N^{8/7})$ \\
\midrule
\textbf{Theorem~\ref{thm:adaptive}} (adaptive phase-sensitive) & $O(N\sqrt{n}+N\sqrt{L}+L)$ & Yes (Clifford fb.) & All $L\ge 1$ & $O(N\sqrt{n}+N\sqrt{L}+L)$ \\
\textbf{Theorem~\ref{thm:allwidth}(a)} (universal channel converse) & Any $a\ge 0$ & Allowed & All $L\ge 1$ & $1+T_{\mathrm{ch}}\ge c_0 F$ \\
\textbf{Theorem~\ref{thm:allwidth}(b)--(c)} (all-width upper bounds) & $a\ge 0$ proj.; $a\ge 1$ vec. & Allowed & All $L\ge 1$ & $O(\min\{G,H\})$; $\Theta(F)$ for $L\ge n$ or $m=O(\sqrt{NL})$ \\
\textbf{Theorem~\ref{thm:allwidth}(d)} ($\mathrm{SU}(N)$ / projective $U(N)$) & $0$ & No & $n\ge 2$, all $L\ge 1$ & $\Theta(N^2 L/n)$ \\
\textbf{Theorem~\ref{thm:pure}} (pure-unitary bypass) & $O(N^{5/4}(n+1)^{5/8}+N\sqrt{L}+L)$ & No & All $L\ge 1$ & $O(N^{5/4}(n+1)^{5/8}+N\sqrt{L}+L)$ \\
\bottomrule
\end{tabularx}
\end{table*}

Our second main result (Theorem~\ref{thm:allwidth}) explains the width dependence of synthesis across the entire $(m,L)$ plane. Even under diamond-norm channel relaxation and unrestricted adaptive Pauli measurements, resets, and classical Clifford feedback, the worst-case channel $T$-count at total width $m$ must obey $1+T_{\mathrm{ch}}(n,a,\varepsilon)\ge c_0\max\{N^2 L/m,\,N\sqrt{L},\,L\}$. At fixed error, this forces the conservation hyperbola $m(1+T_{\mathrm{ch}})=\Omega(N^2)$: the width-constrained benchmarks at $\widetilde{O}(N^{1/2})$~\cite{LowKliuchnikovSchaeffer2018,Rosenthal2023}, $\widetilde{O}(N^{2/3})$~\cite{Tan2026}, and $\widetilde{O}(N^{6/7})$~\cite{LiuEtAl2026} were already width-optimal at their respective exponents ($3/2$, $4/3$, and $8/7$). Approaching exponent $1$ at fixed error requires width $m=N^{1-o(1)}$, and attaining the $O(N\sqrt{n})$ bound of Theorem~\ref{thm:adaptive} specifically requires $m=\Omega(N/\sqrt{n})$. Matching width-limited constructions close the bound to $\Theta(F)$ whenever $L\ge n$ (with critical saturation width $m_*=\min\{N\sqrt{L},N^2\}$) or $m=O(\sqrt{NL})$---for $T_{\mathrm{ch}},T_{\mathrm{proj}}$ at all $a\ge 0$ and $T_{\mathrm{vec}}$ at $a\ge 1$---including an elementary, measurement-free, zero-ancilla construction achieving optimal $\Theta(4^n L/n)$ synthesis of $\mathrm{SU}(N)$ for $n\ge 2$ (as $SL\to\infty$). At zero ancillas, global phase induces a sharp inclusive feasibility threshold $d_n=2\sin(\pi/(2\max\{16,N\}))$ with divergence $\Theta(4^n[1+\log_2(1/(\varepsilon-d_n))]/n)$ above $d_n$, which disappears completely as soon as one clean ancilla is available.

Our third main result (Theorem~\ref{thm:pure}) introduces a measurement-free coherent bypass that decouples precision refinement from coarse pure-unitary synthesis. It achieves $O(N^{5/4}(n+1)^{5/8}+N\sqrt{L}+L)$ in both $T$-count and peak live clean ancillas, proving unrestricted pure-unitary optimality $\Theta(N\sqrt{L}+L)$ for all $L\ge\sqrt{N}(n+1)^{5/4}$.

It is helpful to distinguish worst-case general unitary synthesis from related specialized or target-dependent tasks. For single-qubit compilation, Solovay--Kitaev recursion gives polylogarithmic word length $O(L^{\log_{3/2}5})$~\cite{DawsonNielsen2006}, while exact algebraic synthesis~\cite{KMM2013a}, constant-ancilla approximation~\cite{KMM2013b}, factoring-assisted $z$-rotation synthesis~\cite{RossSelinger2016}, and the $d=2$ spectral gap theorem of Bourgain and Gamburd~\cite{BourgainGamburd2012} yield $O(L)$; in our proofs, Bourgain--Gamburd is isolated strictly to the single-qubit ancilla-free endpoint $(n,a)=(1,0)$, and all other results are proved elementarily from scratch. For $n$-qubit state preparation and diagonal unitary synthesis, Gosset, Kothari, and Wu~\cite{GossetKothariWu2026} established the optimal scaling $\Theta(\sqrt{NL}+L)$; because a general unitary has $N^2$ parameters rather than $O(N)$, composing $O(N)$ optimal diagonal layers via cosine--sine decomposition stalls at $O(N\sqrt{N(n+L)}+N(n+L))$, and gate teleportation of a prepared $2n$-qubit Choi state requires non-Clifford Pauli corrections $UP^\dagger U^\dagger$.

Recent target-dependent or alternative-gate-set works treat unitaries close to the Clifford group in Frobenius distance~\cite{FangHeunenWang2026}, exact CNOT counts with continuous one-qubit rotations~\cite{YuanZiZhang2026Exact}, and cosine--sine decompositions with $K$ mixing branches assisted by unary trackers and phase-gradient states~\cite{Sun2026Unary} (giving $O(K+NL)$, where general worst-case $K$ is not bounded below $N$ and precision scales linearly as $NL$ rather than $N\sqrt{L}$). None of these specialized settings determines the uniform worst-case Clifford+$T$ complexity across all $U\in U(N)$ and widths $m$.

The remainder of the paper is organized as follows. Section~\ref{sec:models} specifies the circuit models, ancilla accounting, and error metrics. Section~\ref{sec:results} states Theorems~\ref{thm:adaptive}--\ref{thm:pure} and analyzes the width--precision phase diagram and global-phase transition. Section~\ref{sec:mechanisms} explains the core synthesis mechanisms and proof architecture, pointing to the self-contained proofs in Appendices~\ref{app:A}--\ref{app:H} and exact-arithmetic certificates in Appendix~\ref{app:I}. Section~\ref{sec:discussion} summarizes open problems and outlook.

\section{Circuit Models, Ancilla Accounting, and Error Metrics}
\label{sec:models}

Let $n\ge 1$ and $a\ge 0$ be integers, let $0<\varepsilon\le 1/2$, and fix an arbitrary target $U\in U(N)$ with $N=2^n$ and $S=N^2=4^n$. The precision parameter $L=\log_2(1/\varepsilon)\ge 1$ may be nonintegral. Key symbols are collected in Table~\ref{tab:symbols}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of notation used throughout the paper.}
\label{tab:symbols}
\begin{tabularx}{\columnwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Symbol & Definition \\
\midrule
$N=2^n,\; S=N^2=4^n$ & Data dimension and real parameter scale \\
$a,\; m=n+a$ & Peak live clean ancillas and total width \\
$L=\log_2(1/\varepsilon)\ge 1$ & Precision in bits (possibly nonintegral) \\
$J=J_a$ & Embedding $\psi\mapsto\ket{0^a}\otimes\psi$, $\mathbb{C}^N\to\mathbb{C}^{2^m}$ \\
$R_{\mathrm{zero}}=I-2JJ^\dagger$ & Reflection negating the zero-ancilla subspace \\
$\mathrm{H},\mathrm{S},\mathrm{T},\mathrm{X},\mathrm{Y},\mathrm{Z}$ & Fixed single-qubit matrix representatives \\
$F,G,H$ & All-width complexity envelopes (Theorem~\ref{thm:allwidth}) \\
$a_{\mathrm{suff}}$ & Sufficient peak live clean ancilla budget \\
$\|\cdot\|,\;\|\cdot\|_F,\;\|\cdot\|_1$ & Operator, Frobenius, and trace norms \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph*{Gate set and workspace accounting.}
Fix the standard single-qubit matrix representatives
\begin{equation}
\begin{aligned}
\mathrm{H}&=\frac{1}{\sqrt{2}}\begin{pmatrix}1&1\\1&-1\end{pmatrix},\\
\mathrm{S}&=\operatorname{diag}(1,i),\qquad
\mathrm{T}=\operatorname{diag}(1,e^{i\pi/4}),
\end{aligned}
\end{equation}
together with Pauli gates $\mathrm{X},\mathrm{Z}$, $\mathrm{Y}=i\mathrm{X}\mathrm{Z}$, and two-qubit controlled gates $\mathrm{CNOT}$ and $\mathrm{CZ}$. Free Clifford gates are generated by $\mathrm{H},\mathrm{S},\mathrm{CNOT}$ on arbitrary qubit pairs. Each $\mathrm{T}$ or $\mathrm{T}^\dagger$ gate carries unit cost; every non-Clifford gate used for coherent classical-table lookup and uncomputation is charged. The model provides no zero-cost global-phase gate. Classical computation, classical memory, Clifford count, and circuit depth are uncharged.

All auxiliary qubits start in $\ket{0}$. The budget $a$ counts \emph{peak live clean ancillas}---including quantum program registers, temporary scratch, and logical workspace---at any point during execution. Wires may be reused after reset, and no extra borrowed (dirty) ancillas are provided beyond the $n+a$ system wires. In all our constructions, temporary scratch registers are restored to $\ket{0}$ exactly, while any leakage into logical workspace contributes directly to the isometry approximation error.

\paragraph*{Adaptive circuits and error metrics.}
A finite adaptive Clifford+$T$ circuit allows free projective Pauli measurements $(I\pm P)/2$ (for Hermitian Paulis $P$), single-qubit resets (equivalently refined into $\mathrm{Z}$ measurements followed by conditional $\mathrm{X}$), and classical feedback selecting subsequent Clifford operations. Postselection is forbidden. For fixed $(n,a,\varepsilon,U)$, we minimize over all valid finite adaptive circuits the \emph{maximum} $T$-count along any nonzero-probability measurement branch (using $+\infty$ if no valid circuit exists); taking the supremum over $U\in U(N)$ defines three worst-case complexity functions:
\begin{itemize}
  \item \textbf{Channel ($T_{\mathrm{ch}}$):} Discarding the measurement record and auxiliary qubits yields a data channel $\mathcal{E}$ obeying $\frac{1}{2}\|\mathcal{E}-\mathcal{U}\|_\diamond\le\varepsilon$, where $\mathcal{U}(X)=UXU^\dagger$ and $\|\Phi\|_\diamond=\sup_{k\ge 1,\,\|X\|_1=1}\|(\Phi\otimes\mathrm{id}_k)(X)\|_1$.
  \item \textbf{Projective ($T_{\mathrm{proj}}$):} After resetting temporary registers, the unnormalized Kraus map of every nonzero record $\gamma$ equals $\sqrt{p_\gamma}V$ for a single common isometry $V:\mathbb{C}^N\to\mathbb{C}^{2^m}$, with input-independent probabilities $p_\gamma>0$, $\sum_\gamma p_\gamma=1$, and $\min_{|z|=1}\|V-zJ_a U\|\le\varepsilon$.
  \item \textbf{Phase-sensitive ($T_{\mathrm{vec}}$):} Imposes the same uniform branch condition together with $\|V-J_a U\|\le\varepsilon$. We set $T_\infty(n,\varepsilon)=\inf_{a\in\mathbb{Z}_{\ge 0}}T_{\mathrm{vec}}(n,a,\varepsilon)$.
\end{itemize}

These criteria are ordered monotonically:
\begin{equation}
T_{\mathrm{ch}}(n,a,\varepsilon)\le T_{\mathrm{proj}}(n,a,\varepsilon)\le T_{\mathrm{vec}}(n,a,\varepsilon).
\label{eq:metric_order}
\end{equation}
Indeed, for a minimizing scalar $|z|=1$ and $V_0=zJ_a U$, tensoring with a finite reference identity preserves operator norms, and suppressing that identity gives $VXV^\dagger-V_0XV_0^\dagger=(V-V_0)XV^\dagger+V_0X(V-V_0)^\dagger$. Using trace-norm duality $\|X\|_1=\sup_{\|D\|\le 1}|\operatorname{tr}(D^\dagger X)|$ (attained via singular value decomposition) and contractivity under partial trace, both the joint output and the traced data channel differ from $\mathcal{U}(X)$ by at most $2\varepsilon\|X\|_1$ in trace norm, while the scalar phase $z$ cancels and $\sum_\gamma p_\gamma=1$. Setting $z=1$ gives the second inequality.

\paragraph*{Pure-unitary circuits.}
For measurement-free synthesis, $T_{\mathrm{pure}}(n,\varepsilon)$ denotes the supremum over $U\in U(N)$ of the minimum $T$-count over all finite ancilla budgets $a\ge 0$ and single Clifford+$T$ unitaries $W$ on $n+a$ qubits satisfying $\|WJ_a-J_aU\|\le\varepsilon$. For any unitary subroutine $W$, we refer to $D=J^\dagger WJ$ as its \emph{zero block} (where $J$ appends the subroutine's logical work registers, suppressing exactly restored scratch).

\section{Main Results}
\label{sec:results}

All bounds below are uniform in their parameters unless explicitly qualified: the constructive upper bounds hold pointwise for every complex target $U\in U(N)$ (with certified entry approximations permitting finite program search as in Appendices~\ref{app:C} and~\ref{app:I}), while the lower bounds govern the worst-case complexity over $U\in U(N)$.

\subsection{Optimal Adaptive Rate and High-Precision Optimality}
\label{sec:res_adaptive}

\begin{theorem}[Adaptive Synthesis with Optimal Exponential Rate and High-Precision Optimality]
\label{thm:adaptive}
There exists an absolute constant $C_1>0$ such that for every integer $n\ge 1$, real $0<\varepsilon\le 1/2$, and $U\in U(N)$, an adaptive phase-sensitive Clifford+$T$ circuit simultaneously satisfies
\begin{equation}
\max\{T,\,a_{\mathrm{suff}}\}\le C_1\bigl(N\sqrt{n+2}+N\sqrt{L}+L\bigr),
\label{eq:thm1_upper}
\end{equation}
where $T$ is the worst-branch $T$-count. Combined with Theorem~\ref{thm:allwidth}(a), there exist absolute constants $c,C>0$ such that for all sufficiently large $SL$,
\begin{equation}
c(N\sqrt{L}+L)\le T_\infty(n,\varepsilon)\le C(N\sqrt{n}+N\sqrt{L}+L).
\label{eq:thm1_twosided}
\end{equation}
In particular, $T_\infty(n,\varepsilon)=\Theta(N\sqrt{L}+L)$ for all $L\ge n$, and $\log_2 T_\infty(n,\varepsilon)/n\to 1$ along every sequence with $n\to\infty$ and $\log_2 L=o(n)$.
\end{theorem}

Theorem~\ref{thm:adaptive} closes the exponential rate of general adaptive unitary synthesis from $8/7$ to the optimal value $1$. At constant error $L=O(1)$, only a factor $O(\sqrt{n})$ separates the upper bound from the unrestricted $\Omega(N)$ counting lower bound, and this gap closes completely once $L\ge n$. At ultra-high precision $L\ge S=N^2$, the additive $L$ term dominates and the worst-case complexity transitions cleanly to $\Theta(L)$.

Theorem~\ref{thm:adaptive} is a complexity-theoretic circuit-existence theorem: Clifford count, circuit depth, and classical compilation time are uncharged, and the recursive shared-field packing construction of Appendix~\ref{app:D} activates above the asymptotic cutoff $n\ge N_0=2^{59}$ (handling $n<N_0$ directly within the absolute constant $C_1$). By contrast, the universal channel converse, ancilla-free $\mathrm{SU}(N)$ synthesis, global-phase obstruction, and measurement-free coherent-bypass construction in Theorems~\ref{thm:allwidth} and~\ref{thm:pure} carry moderate, non-galactic constants.

\subsection{Universal All-Width Phase Diagram, Ancilla-Free Synthesis, and Phase Obstruction}
\label{sec:res_allwidth}

\begin{theorem}[All-Width Precision Bounds and Zero-Ancilla Phase Obstruction]
\label{thm:allwidth}
For all integers $n\ge 1$, $a\ge 0$, and every $0<\varepsilon\le 1/2$, define the three envelopes (with $m=n+a$ and $S=N^2$)
\begin{align}
F(n,a,L)&=\max\{N^2 L/m,\; N\sqrt{L},\; L\},\\
G(n,a,L)&=\max\{N^2(n+L)/m,\; N\sqrt{n+L},\; L\},\\
H(n,a,L)&=N^2 L/m+N\sqrt{NL}+NL.
\end{align}
There exist absolute constants $c_0,C>0$ with the following properties:
\begin{enumerate}
  \item[(a)] \textbf{Universal adaptive converse.} At every width $m$,
  \begin{equation}
  1+T_{\mathrm{ch}}(n,a,\varepsilon)\ge c_0 F(n,a,L).
  \label{eq:thm2_lower}
  \end{equation}
  For $SL$ above an absolute constant, the additive $1$ may be dropped after decreasing $c_0$.
  \item[(b)] \textbf{All-width upper bounds.} Suppressing common arguments,
  \begin{align}
  T_{\mathrm{ch}}\le T_{\mathrm{proj}}&\le C\min\{G,H\} &&(a\ge 0),\\
  T_{\mathrm{vec}}&\le C\min\{G,H\} &&(a\ge 1).
  \end{align}
  Throughout, $F\le G\le(1+n/L)F\le(n+1)F$.
  \item[(c)] \textbf{Matching regimes.} Fix any constant $K>0$. Whenever $L\ge n$ or $m\le K\sqrt{NL}$, both $1+T_{\mathrm{ch}}$ and $1+T_{\mathrm{proj}}$ are $\Theta(F)$ (and so is $1+T_{\mathrm{vec}}$ for $a\ge 1$), with implicit constants depending at most on $K$. For $L\ge n$, the critical width attaining the unrestricted optimal order is, up to constants,
  \begin{equation}
  m_*=\frac{N^2 L}{\max\{N\sqrt{L},\,L\}}=\min\{N\sqrt{L},\,N^2\}.
  \label{eq:crit_width}
  \end{equation}
  \item[(d)] \textbf{Ancilla-free synthesis.} Every $U\in\mathrm{SU}(N)$ admits a measurement-free, zero-ancilla approximation within $\varepsilon$ in operator norm (preserving global phase $+1$) using at most $C\,SL/n$ gates of type $\mathrm{T},\mathrm{T}^\dagger$. This worst-case order is optimal as $SL\to\infty$ and covers $U(N)$ projectively. Only $(n,a)=(1,0)$ invokes Theorem~1 of Bourgain and Gamburd~\cite{BourgainGamburd2012} ($d=2$); all proofs for $n+a\ge 2$ are elementary and self-contained. With one clean ancilla, $\operatorname{diag}(U,U^\dagger)\in\mathrm{SU}(2N)$ retains the global phase of $U$.
  \item[(e)] \textbf{Exact zero-ancilla phase obstruction.} Define
  \begin{equation}
  \begin{aligned}
  q_n&=2^{\max(4-n,0)}=\frac{8}{\gcd(8,N/2)},\\
  d_n&=2\sin\!\left(\frac{\pi}{2\max\{16,N\}}\right).
  \end{aligned}
  \label{eq:phase_threshold}
  \end{equation}
  Then $T_{\mathrm{vec}}(n,0,\varepsilon)=+\infty$ if and only if $\varepsilon\le d_n$. For $d_n<\varepsilon\le 1/2$, setting $\eta=\varepsilon-d_n$ and $L_\eta=\log_2(1/\eta)+1$, uniformly
  \begin{equation}
  \begin{aligned}
  1+T_{\mathrm{vec}}(n,0,\varepsilon)&=\Theta\!\left(\frac{S L_\eta}{n}\right)\\
  \text{and}\qquad
  T_{\mathrm{vec}}(n,0,\varepsilon)&=\Theta\!\left(\frac{S L_\eta}{n}\right).
  \end{aligned}
  \label{eq:phase_margin}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_phase_diagram.pdf}
\caption{Universal width--precision--$T$-count phase diagram (Theorem~\ref{thm:allwidth}) and fixed-error exponent benchmarks. (a)~Asymptotic complexity exponent $\alpha(\gamma,\lambda)=\lim_{n\to\infty}(\log_2 T)/n=\max\{2+\lambda-\gamma,\,1+\lambda/2,\,\lambda\}$ [Eq.~\eqref{eq:log_phase_diagram}] as a function of width exponent $\gamma=\log_N m$ and precision exponent $\lambda=\log_N L$ (for $T_{\mathrm{ch}},T_{\mathrm{proj}}$ at $a\ge 0$ and $T_{\mathrm{vec}}$ at $a\ge 1$). The solid curve marks the critical saturation width $\gamma_*(\lambda)=\min\{1+\lambda/2,2\}$ ($m_*=\min\{N\sqrt{L},N^2\}$), separating the width-limited, precision-limited optimal, and ultra-high-precision linear phases. Above the purple dashed exponent boundary $\lambda=1/2$, measurement-free pure-unitary synthesis (Theorem~\ref{thm:pure}) matches the universal optimal exponent (with constant-factor optimality holding for $L\ge\sqrt{N}(n+1)^{5/4}$). (b)~At fixed or polynomial precision ($\lambda=0$), Theorem~\ref{thm:allwidth}(a) enforces the width--magic hyperbola $\alpha_{\min}(\gamma)=\max\{2-\gamma,1\}$. Plotted at their actual reported width exponents $\gamma$, the width-constrained benchmarks~\cite{LowKliuchnikovSchaeffer2018,Rosenthal2023,Tan2026,LiuEtAl2026} lie directly along $\alpha+\gamma=2$---showing that the $8/7$ exponent is already width-optimal at $\widetilde{O}(N^{6/7})$ ancillas---whereas single-layer flattening~\cite{YuanZhangZi2026} and Theorem~\ref{thm:pure} sit at $\gamma=1$ above the width floor (dashed guide), and Theorem~\ref{thm:adaptive} reaches the optimal corner vertex $(1,1)$.}
\label{fig:phase_diagram}
\end{figure*}

Figure~\ref{fig:phase_diagram} illustrates the unifying physical content of Theorem~\ref{thm:allwidth}. Because $F\le G\le(1+n/L)F$, for any scaling $m=N^{\gamma+o(1)}$ and $L=N^{\lambda+o(1)}$ with fixed $\gamma,\lambda\ge 0$ as $n\to\infty$, all three criteria ($T_{\mathrm{ch}},T_{\mathrm{proj}}$ for $a\ge 0$, and $T_{\mathrm{vec}}$ for $a\ge 1$) share the exact asymptotic exponent
\begin{equation}
\frac{\log_2 T}{n}=\max\{2+\lambda-\gamma,\;1+\lambda/2,\;\lambda\}+o(1).
\label{eq:log_phase_diagram}
\end{equation}
At fixed or polynomially bounded precision ($\lambda=0$), this collapses to $\max\{2-\gamma,1\}$ [Fig.~\ref{fig:phase_diagram}(b)]: restricting quantum memory to $m=\widetilde{\Theta}(N^{6/7})$ forces $T_{\mathrm{ch}}=\widetilde{\Omega}(N^{8/7})$, explaining why the block-sparse Hamiltonian benchmark of Ref.~\cite{LiuEtAl2026} is already optimal at its width even beyond sequential block-SELECT models, and proving that reaching $T=O(N\sqrt{n})$ demands width $m=\Omega(N/\sqrt{n})$. All parameter regimes of Theorems~\ref{thm:adaptive}--\ref{thm:pure} are summarized in Table~\ref{tab:regimes}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Tight and near-tight complexity regimes across precision $L$ and total width $m=n+a$ as $SL\to\infty$ (with $a\ge 0$ for $T_{\mathrm{ch}},T_{\mathrm{proj}}$ and $a\ge 1$ for $T_{\mathrm{vec}}$ in the first four rows).}
\label{tab:regimes}
\begin{tabularx}{\columnwidth}{@{}>{\raggedright\arraybackslash}p{0.27\columnwidth}>{\raggedright\arraybackslash}p{0.30\columnwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Precision Regime & Width / Model & Worst-Case $T$-Count \\
\midrule
$1\le L<n$ & $m=O(\sqrt{NL})$ & $\Theta(SL/m)$ \\
$1\le L<n$ & Arbitrary $m$ & $\Omega(F)$ and $O(\min\{G,H\})$ \\
$n\le L\le S$ & Arbitrary $m$ & $\Theta(\max\{SL/m,\,N\sqrt{L}\})$ \\
$L\ge S$ & Arbitrary $m$ & $\Theta(\max\{SL/m,\,L\})$ \\
$1\le L<n$ & Adaptive, free $a$ & $\Omega(N\sqrt{L})$ and $O(N\sqrt{n})$ \\
$L\ge\sqrt{N}(n+1)^{5/4}$ & Pure unitary, free $a$ & $\Theta(N\sqrt{L}+L)$ \\
\bottomrule
\end{tabularx}
\end{table}

At zero ancillas ($a=0$), Theorem~\ref{thm:allwidth}(d)--(e) reveals a sharp operational dichotomy between projective (or $\mathrm{SU}(N)$) synthesis and phase-sensitive $U(N)$ synthesis [Fig.~\ref{fig:phase_certs}(a)]. For $\mathrm{SU}(N)$ and projective $U(N)$, measurement-free circuits achieve the exact optimal order $\Theta(4^n L/n)$ for every $n\ge 2$ without invoking spectral-gap machinery, removing the factor-$n$ overhead of separate Walsh parity rotations.

For phase-sensitive $U(N)$ synthesis at $a=0$, however, any nontrivial Pauli measurement irreversibly reduces operator rank to $N/2$, excluding adaptive feedback and confining achievable matrices to pure Clifford+$T$ words whose determinants form the cyclic subgroup $\mu_{q_n}$ of order $q_n=2^{\max(4-n,0)}$. For $n=1,2,3,4$, the shrinking group orders $q_n=8,4,2,1$ cancel the growing dimension $N=2,4,8,16$ exactly ($q_n N=16$), producing the flat plateau $d_n=2\sin(\pi/32)\approx 0.1960$ before $d_n$ decays as $\pi/2^n$ for $n\ge 4$. On the uncountable slice $\det U=e^{i\pi/q_n}$, achieving distance $d_n$ forces all $N$ eigenangles of $U^\dagger W$ to equal $\pm\pi/(q_n N)$, so each of the countably many gate words covers at most two targets and $T_{\mathrm{vec}}(n,0,d_n)=\infty$. Approaching $d_n$ from above forces the cost to diverge logarithmically in the margin $\eta=\varepsilon-d_n$, while adding a single clean ancilla removes the obstruction entirely via $\operatorname{diag}(U,U^\dagger)\in\mathrm{SU}(2N)$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_phase_threshold_and_certs.pdf}
\caption{Zero-ancilla global-phase obstruction (Theorem~\ref{thm:allwidth}(e)) and exact integer-arithmetic full-isometry certificates (Appendix~\ref{app:I}). (a)~Exact inclusive feasibility threshold $d_n=2\sin(\pi/(2\max\{16,2^n\}))$ across $n=1,\ldots,12$: for $n\le 4$, generator determinant orders $q_n=8,4,2,1$ lock $q_n N=16$ onto a constant plateau $d_n=2\sin(\pi/32)\approx 0.1960$, followed by $\pi/2^n$ decay for $n\ge 4$. Below and on the curve ($\varepsilon\le d_n$), $T_{\mathrm{vec}}(n,0,\varepsilon)=\infty$. Inset: logarithmic divergence of the margin complexity factor $L_\eta=1+\log_2(1/(\varepsilon-d_n))$ as $\varepsilon\downarrow d_n^+$ at $a=0$, contrasted with the smooth finite cost once $a\ge 1$. (b)~Exact arbitrary-precision stress certificates on the non-normal coarse block $B=\mathrm{X}\operatorname{diag}(1023,1019)/1024$ across four precision scales $f\in\{10,50,257,4096\}$ (spanning over $1{,}200$ orders of magnitude): both exact workspace leakage $\|I-Z^\dagger Z\|^{1/2}$ and full-isometry error $\|Y-JU\|$ strictly satisfy $0<\text{leakage}\le\|Y-JU\|<2\cdot 2^{-f}$ (dashed bound), complementing the 36 certified $n=2,3,4$ compilations below $2^{-32}$ and three exact zero-leakage bypasses.}
\label{fig:phase_certs}
\end{figure*}

\subsection{Measurement-Free High-Precision Optimality}
\label{sec:res_pure}

\begin{theorem}[Measurement-Free Pure-Unitary Synthesis and High-Precision Optimality]
\label{thm:pure}
There exists an absolute constant $C_2>0$ such that for every integer $n\ge 1$, real $0<\varepsilon\le 1/2$, and $U\in U(N)$, a single measurement-free Clifford+$T$ unitary $W$ meets the phase-sensitive full-isometry criterion $\|WJ_a-J_aU\|\le\varepsilon$ with
\begin{equation}
\max\{T,\,a_{\mathrm{suff}}\}\le C_2\bigl(N^{5/4}(n+1)^{5/8}+N\sqrt{L}+L\bigr).
\label{eq:thm3_upper}
\end{equation}
Uniformly for all $n\ge 1$ and $L\ge\sqrt{N}(n+1)^{5/4}$,
\begin{equation}
T_{\mathrm{pure}}(n,\varepsilon)=\Theta(N\sqrt{L}+L),
\label{eq:thm3_opt}
\end{equation}
even when minimizing over arbitrary finite auxiliary space per target.
\end{theorem}

Theorem~\ref{thm:pure} separates the cost of coarse pure-unitary approximation from the cost of high precision. Whereas block flattening alone couples precision into the $N^{5/4}$ term~\cite{YuanZhangZi2026}, our coherent bypass isolates all $L$-dependence into an additive optimal $O(N\sqrt{L}+L)$ correction without adding controls to the coarse unitary $W_c$. Once $L\ge\sqrt{N}(n+1)^{5/4}$---including a broad interval strictly below the $L=N^2$ crossover where $N\sqrt{L}$ dominates---a single measurement-free unitary matches the universal adaptive channel lower bound.

\section{Core Synthesis Mechanisms and Proof Architecture}
\label{sec:mechanisms}

Four interacting circuit engines power Theorems~\ref{thm:adaptive}--\ref{thm:pure}, illustrated schematically in Fig.~\ref{fig:mechanisms} and proved in full rigor in Appendices~\ref{app:A}--\ref{app:I}.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_mechanisms.pdf}
\caption{Core synthesis primitives underlying Theorems~\ref{thm:adaptive} and~\ref{thm:pure}. (a)~Conditioned graph-state phase injection (Lemma~\ref{lem:A1}): a coherent prefix $\ket{\lambda}$ carries a batch of graph states $\ket{G_{A_\lambda}}^{\otimes k}$; consuming one copy via $\mathrm{CNOT}$s and computational-basis measurement yields classical outcomes $(r,s)$, and diagonal classical feedback ($\mathrm{Z}/\mathrm{CZ}$ on the one-hot prefix $\ket{e(\lambda)}$ and data registers $\ket{x},\ket{y}$) cancels all three byproduct phases---including the prefix-dependent relative phase $s^{\mathsf T}A_\lambda r$---with uniform probability $2^{-B}$ and zero postselection. (b)~Actual-zero-block three-call refinement (Lemma~\ref{lem:C1}): multiplexing the executed coarse circuit $W_c$ (actual compression $B=J^\dagger W_c J$) against an encoded residual $U-B$ on disjoint work registers and applying $\mathcal{A}_3(W)=-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}}W$ yields full-isometry error $\le 8\|D-U/2\|$ including workspace leakage, with no normality assumption on $B$. (c)~Measurement-free coherent bypass (Lemma~\ref{lem:H2}): controlled swaps park the data in a clean buffer on arm~1 so $W_c$ runs unconditionally, producing exact arm blocks $B$ and $cI$ (with pivot $|c|=|B_{y0}|\ge 1/(2\sqrt{N})$) and decoupling precision $L$ without controlling $W_c$.}
\label{fig:mechanisms}
\end{figure*}

\subsection{Coherent-Prefix Batched Graph Injection and Shared-Field Packing}
\label{sec:mech_graph}

Two observations enable the $O(N\sqrt{n})$ adaptive rate: first, an arbitrary binary bilinear phase $(-1)^{y^{\mathsf T}Ax}$ can be encoded purely by Clifford $\mathrm{CZ}$ gates at zero $T$-cost; second, in a recursive block-selection tree, an outer address prefix $\lambda$ remains coherent and unaltered across many inner calls, even when entangled with the data. Instead of paying $T$-count to look up the matrix $A_\lambda$ on every inner invocation, we prepare a batch of graph states $\ket{G_{A_\lambda}}^{\otimes k}$ once upon entering a recursive level and consume one copy per inner phase query [Fig.~\ref{fig:mechanisms}(a)].

In Lemma~\ref{lem:A1} (Appendix~\ref{app:A}), XORing registers $(x,y)$ into one graph-state copy and measuring yields classical outcomes $(r,s)$ with phase $(-1)^{(y+s)^{\mathsf T}A_\lambda(x+r)}$. Expanding the exponent produces three unwanted terms: $s^{\mathsf T}A_\lambda x$, $y^{\mathsf T}A_\lambda r$, and the prefix-dependent scalar $s^{\mathsf T}A_\lambda r$. Because $\lambda$ is in coherent superposition, omitting the third term would destroy relative phases between distinct prefixes. Applying classically conditioned $\mathrm{CZ}$ gates between the one-hot prefix $\ket{e(\lambda)}$ and $(x,y)$ removes the first two terms, while classically conditioned $\mathrm{Z}$ gates on $\ket{e(\lambda)}$ remove $s^{\mathsf T}A_\lambda r$ exactly. Every measurement outcome $(r,s)$ occurs with exact input- and prefix-independent probability $2^{-B}$, and resetting the measured register yields the identical logical operator on every branch.

To prevent the bilinear table dimensions from compounding across recursive levels, Lemma~\ref{lem:A2} and Proposition~\ref{prop:A4} pack child tables over a single shared extension field $\mathbb{F}_{2^{24}}$ (splitting polynomial $x^{24}+x^4+x^3+x+1$). Dual basis pullbacks preserve binary endpoints without re-encoding, characteristic-$2$ bit-count filtering isolates selected copy products without needing the linear sum $P_2=\sum b_\nu$, and reversible Bene\v{s} networks (Lemma~\ref{lem:A3}) permute rows and columns in $O(\ell B')$ $T$ gates. Balancing this packing overhead against amplification visit multiplicities via the geometric ratio $c=33/58$ and batch exponent $\beta=986/1089$ (Lemma~\ref{lem:D1}, Appendix~\ref{app:D}) causes the cumulative batch cost across all levels to decay geometrically to $O(N\sqrt{n})$ with zero extra logarithmic factors.

\subsection{Brickwork Flattening and Actual-Zero-Block Refinement}
\label{sec:mech_refine}

Recursive block selection requires every child subblock to be a strict contraction. Appendix~\ref{app:B} proves from scratch---without invoking any external approximate-design theorem---that an eight-segment brickwork random circuit on $v\ge 3b/5$ qubits forms an approximate $b$-design for $b\ge 1024$ (Lemma~\ref{lem:B2}), yielding a common low-$T$-count flattening multiplier $G_i$ at each level that bounds all subblock norms by $128/\sqrt{r}$ (Proposition~\ref{prop:B3}).

To keep the final precision $L$ from entering the recursion, we apply three-call exact isometry amplification $\mathcal{A}_3(W)=-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}}W$ [Fig.~\ref{fig:mechanisms}(b)]. In Lemma~\ref{lem:C1} (Appendix~\ref{app:C}), for any unitary $W$ with zero block $D=J^\dagger WJ$---without assuming that $D$ is normal or commutes with $U$---direct noncommutative expansion yields the exact identity
\begin{equation}
\mathcal{A}_3(W)J=WJ(I-4D^\dagger D)+2JD.
\label{eq:a3_id}
\end{equation}
Whenever $\|D-U/2\|\le h$, contractivity $\|D\|\le 1$ gives $\|I-4D^\dagger D\|\le 6h$ and full-space isometry error $\|\mathcal{A}_3(W)J-JU\|\le 8h$, controlling workspace leakage automatically.

The residual arm $W_r$ must therefore encode $U-B$ for the \emph{actual} executed coarse block $B=J^\dagger W_c J$ rather than an idealized product of separate zero blocks; for example, two successive flips of a shared leakage qubit each have zero compression, yet their product is $I$. Inside the coarse recursion, Lemma~\ref{lem:C2} pushes one-qubit dilation solely to the leaves by pre-distorting singular values against the odd amplification polynomial $\sin(K\theta)$, while Lemma~\ref{lem:C3} shares a single $p$-qubit phase register across all scalar positions: one-sided telescoping against ideal prefixes (which preserve $\ket{0^p}$) and full-space unitarity of actual suffixes yield linear error accumulation $\le 24E\,2^{-p}$, achieving $\|B-U\|<1/(64N)$ at $p=8n+20$.

\subsection{Narrow-Width Compression, Sparse Hashing, and Ancilla-Free $\mathrm{SU}(N)$ Synthesis}
\label{sec:mech_narrow}

When total width $m=n+a$ is smaller than the unrestricted critical scale $m_*$, full table decoding exceeds the available space. Two complementary engines yield the all-width upper bound $O(\min\{G,H\})$ in Theorem~\ref{thm:allwidth}(b)--(d), which matches the lower bound $\Omega(F)$ whenever $L\ge n$ or $m=O(\sqrt{NL})$:
\begin{itemize}
  \item \textbf{Segmented dyadic lookup and local refinement (Appendix~\ref{app:E}):} Combining self-contained two-qubit Gaussian words of length $8p+4$ (Lemma~\ref{lem:E1}, via quaternion four-square descent) with a dyadic segmented lookup table using workspace $\le 64A$ and work $\le 16\max\{V/A,\sqrt{V},P\}$ (Lemma~\ref{lem:E2}) and nested actual-block refinement (Lemma~\ref{lem:E3}), Proposition~\ref{prop:E4} synthesizes $D$-dimensional local blocks and composes them via block elimination to establish $T_{\mathrm{vec}}\le CG$ for all $a\ge 1$ and $T_{\mathrm{proj}}\le CG$ for all $a\ge 0$.
  \item \textbf{Dirty-prefix sparse hashing and unbiased reflections (Appendix~\ref{app:F}):} In the narrow regime $m=O(\sqrt{NL})$ and at $a=0$, we cannot spare clean ancillas to store high-precision reflections. Lemma~\ref{lem:F1} uses four-map linear hashing and three-cycle commutators to evaluate sparse corrections on borrowed data wires while restoring every dirty bit exactly. Lemma~\ref{lem:F2} introduces unbiased tree rounding over a net of reflection vectors, compressing variable-length programs into orthogonal reflection batches whose product error is controlled by a martingale bound. Pairing consecutive reflections with data-only conjugation (Lemma~\ref{lem:F3}) cancels intermediate signs without extra ancillas, yielding both $O(H)$ and elementary, measurement-free, zero-ancilla $\mathrm{SU}(N)$ synthesis at optimal cost $O(4^n L/n)$ for every $n\ge 2$ (Proposition~\ref{prop:F4}).
\end{itemize}

\subsection{Universal Adaptive Converse, Coherent Bypass, and Exact-Arithmetic Certificates}
\label{sec:mech_converse}

To prove the universal lower bound $1+T_{\mathrm{ch}}\ge c_0 F$ (Proposition~\ref{prop:G1}, Appendix~\ref{app:G}), we feed half of a maximally entangled state into the adaptive channel and refine discarded registers into pure branches: half diamond distance $\le\varepsilon$ guarantees a nonzero branch with Choi fidelity $|\langle u,v\rangle|^2\ge 1-\varepsilon$, whose Haar measure is bounded by $2^{N-3SL/32}$ via sequential column exposure (Lemma~\ref{lem:B1}). To prevent arbitrarily many free Pauli measurements and resets from inflating the branch count, we track a containing stabilizer code of dimension $2^s$ along any fixed history: each $T^{\pm 1}$ increases $s$ by at most $1$, any anticommuting Pauli measurement collapses into a Clifford gate $(I+PD)/\sqrt{2}$ preserving $s$, and each genuine commuting projection decreases $s$ by $1$, leaving at most $t$ genuine projections and at most $2^{O(m^2+mt)}$ reachable rays regardless of measurement depth.

Replacing each $T^{\pm 1}$ by a Bell-pair magic-state port independently eliminates width $m$ to give $2^{O((2n+t)^2)}$ rays and a $\mathbb{Q}(\sqrt{2})$ algebraic norm floor $1/(12N4^t)$ on nonzero normalized amplitudes, producing the $\Omega(N\sqrt{L})$ and $\Omega(L)$ terms simultaneously. Proposition~\ref{prop:G2} handles the single-qubit endpoint $(n,a)=(1,0)$ via Theorem~1 of Bourgain and Gamburd~\cite{BourgainGamburd2012} and commutator phase cancellation, while Proposition~\ref{prop:G3} derives the exact zero-ancilla threshold $d_n$ and margin divergence $\Theta(4^n L_\eta/n)$.

In the measurement-free setting (Appendix~\ref{app:H}), single-layer block flattening and amplification produce a coarse unitary $W_c$ with $\|W_c J_c-J_c U\|\le 1/(64N^2)$ at cost $O(N^{5/4}(n+1)^{5/8})$ (Proposition~\ref{prop:H1}). Directly multiplexing $W_c$ against a residual arm would require controlling every gate of $W_c$ and adding $O(a_c)$ work controls. Lemma~\ref{lem:H2} avoids this completely via the coherent bypass shown in Fig.~\ref{fig:mechanisms}(c): a controlled swap parks the input in a clean $n$-qubit buffer on arm~1 while $W_c$ executes \emph{unconditionally}, acting on the data on arm~0 (block $B$) and on $\ket{0^n}$ on arm~1. Reversing the swap and XORing a pivot index $y$ with $|c|=|B_{y0}|\ge 1/(2\sqrt{N})$ produces exact arm blocks $B$ and $cI$, enabling a scaled residual $(U-B)/c$ followed by $\mathcal{A}_3(W)$ to achieve error $\le\varepsilon$ with optimal $O(N\sqrt{L}+L)$ precision cost. Combining this with the width-eliminated Bell-port count of Proposition~\ref{prop:G1} and the single-target stabilizer obstruction $U_0=(\mathrm{THT})\otimes I_{N/2}$ proves uniform optimality in Theorem~\ref{thm:pure}.

Finally, Appendix~\ref{app:I} documents the accompanying exact-arithmetic verification script, which mechanically checks every finite rational inequality used in Appendices~\ref{app:A}--\ref{app:G} and certifies 36 finite-circuit compilations ($n=2,3,4$) below full-isometry error $2^{-32}$, three exact zero-leakage attenuated bypasses, and four deep-precision non-normal stress bounds at $f=10,50,257,4096$ [Fig.~\ref{fig:phase_certs}(b)].

\section{Discussion and Outlook}
\label{sec:discussion}

We have established a unified complexity theory of worst-case Clifford+$T$ unitary synthesis spanning adaptive and measurement-free circuits, arbitrary workspace widths, continuous precision regimes, and all three operational error metrics. Taken together, Theorems~\ref{thm:adaptive}--\ref{thm:pure} demonstrate that quantum memory, mid-circuit measurement feedback, and precision refinement play distinct, sharply quantifiable roles: workspace width sets the universal hyperbola $mT=\Omega(N^2 L)$ governing all adaptive channels; coherent-prefix batched graph-state injection with classical Clifford feedback breaks through every prior fractional exponent to reach the optimal adaptive rate $2^n$; and actual-zero-block refinement---augmented by coherent bypass in the pure-unitary model---decouples precision $L$ from coarse synthesis without normality assumptions.

Three concrete open problems naturally follow from our results:
\begin{enumerate}
  \item \textbf{Unrestricted measurement-free synthesis at low precision.} While Theorem~\ref{thm:pure} achieves exact measurement-free optimality for $L\ge\sqrt{N}(n+1)^{5/4}$, at fixed or polynomial precision a gap remains between the $\Omega(N)$ counting lower bound, the $\widetilde{O}(N^{8/7})$ block-sparse Hamiltonian upper bound~\cite{LiuEtAl2026}, and our $O(N^{5/4}(n+1)^{5/8})$ single-layer bound. Combining our black-box coherent bypass with block-sparse Hamiltonian simulation or new measurement-free table-amortization primitives could clarify whether mid-circuit feedback creates a true exponential separation at fixed error.
  \item \textbf{Non-galactic constants and the low-precision $\sqrt{n}$ factor.} Replacing Theorem~\ref{thm:adaptive}'s $n\ge 2^{59}$ shared-field packing threshold with a non-asymptotic construction---and determining whether the residual $O(\sqrt{n/L})$ gap for $1\le L<n$ (and $O(n/L)$ at intermediate widths in Theorem~\ref{thm:allwidth}) can be eliminated down to $\Theta(\max\{SL/m,N\sqrt{L},L\})$ across all $L\ge 1$ (for $T_{\mathrm{ch}},T_{\mathrm{proj}}$ at all $a\ge 0$ and $T_{\mathrm{vec}}$ at $a\ge 1$)---would complete the worst-case $T$-count landscape.
  \item \textbf{Simultaneous resource tradeoffs.} Our results isolate worst-case non-Clifford $T$-count and peak live clean ancillas while leaving Clifford count, circuit depth, and classical compilation unbounded. Quantifying the joint tradeoff among $T$-count, Clifford overhead, circuit depth, and classical compilation complexity remains a central challenge for fault-tolerant architecture design.
\end{enumerate}

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\appendix

\section{Conditioned Graph Phases and Shared-Field Tiled Packing}
\label{app:A}

\emph{Proof strategy.}---We decouple classical table description from non-Clifford gate count by encoding bilinear phases into graph states indexed by a coherent address prefix. Lemma~\ref{lem:A1} removes all three Pauli measurement byproducts---including prefix-dependent relative phases---using free classical $Z$ and $\mathrm{CZ}$ feedback on a one-hot prefix. Lemmas~\ref{lem:A2} and~\ref{lem:A3} establish degree-$24$ dual pullbacks over $\mathbb{F}_{2^{24}}$, characteristic-$2$ bit-count filtering, and reversible Bene\v{s} routing, which Proposition~\ref{prop:A4} combines to pack exponentially many recursive phase tables into one shared field without dimension blowup.

Write $[k]=\{0,\ldots,k-1\}$ and $[E]$ for a truth indicator.
For binary $A$ of shape $p_b\times q_b$, set $B=p_b+q_b$ and define

\begin{gather*}
Q_A\lvert x,y\rangle=(-1)^{y^{\mathsf T}Ax}\lvert x,y\rangle,\\
\lvert G_A\rangle=Q_A\lvert+\rangle^{\otimes B},\qquad
\lvert+\rangle=(\lvert0\rangle+\lvert1\rangle)/\sqrt2 .
\end{gather*}

The strings $x,y$ have lengths $q_b,p_b$. A fixed $Q_A$ uses one
$\mathrm{CZ}$ per nonzero entry. Conjugate by $\mathrm{H}^{\otimes p_b}$
on $y$. The amplitude at $y'$ becomes
$2^{-p_b}\sum_z(-1)^{z^{\mathsf T}(y+y'+Ax)}=[y'=y+Ax]$
by cancellation in any nonzero coordinate.

\begin{applemma}[{Conditioned Graph-State Phase Injection and Exact Feedback Correction}]
\label{lem:A1}
Let a coherent prefix $\lambda$ index matrices $A_\lambda$ of this shape.
Given indicators $e_\mu=[\lambda=\mu]$ and a resource
$\lvert G_{A_\lambda}\rangle$ factoring from the rest conditional on
$\lambda$, Clifford operations and measurement feedback implement the
conditioned $Q_{A_\lambda}$ times $2^{-B/2}$ on every branch after reset.
\end{applemma}

\begin{proof}
Fix a basis component $(\lambda,x,y)$ with arbitrary vector
coefficient. XOR $x,y$ into the resource by $\mathrm{CNOT}$ gates and
measure it in the computational basis. Outcome $(r,s)$ selects original
resource indices $x+r,y+s$, giving multiplier

\[
2^{-B/2}(-1)^{(y+s)^{\mathsf T}A_\lambda(x+r)} .
\]

Apply a sign with exponent

\[
\sum_\mu e_\mu\bigl(s^{\mathsf T}A_\mu x+
              y^{\mathsf T}A_\mu r+s^{\mathsf T}A_\mu r\bigr).
\]

The first two terms use $\mathrm{CZ}$ between indicators and data.
The last uses $\mathrm{Z}$ on indicators and corrects a relative phase
across prefixes. Reset measured bits with $\mathrm{X}$. Cancellation
in $\mathbb F_2$ leaves $2^{-B/2}(-1)^{y^{\mathsf T}A_\lambda x}$.
Each outcome has probability $2^{-B}$ even with a reference. Iteration
preserves the conditional product of unused resources and multiplies
the positive scalars.
\end{proof}

Consume a batch before mixing its prefix. Inner addresses outside that
prefix can change between uses. Since $Q_A^2=I$, inverse calls consume
fresh copies in reverse logical order. Both arms of a coherent control
can use the same measurement schedule.

\textbf{Reversible costs.} Toffoli is a three-bit sign conjugated by
$\mathrm{H}$ on the target. Seven $\mathrm{T}^{\pm1}$ phases suffice by

\[
4xyz=x+y+z-(x\oplus y)-(x\oplus z)-(y\oplus z)+(x\oplus y\oplus z).
\]

Expand $x\oplus y=x+y-2xy$ to verify the identity. Compute and undo
each parity with $\mathrm{CNOT}$ gates. For a controlled linear map,
AND each input bit with the enable bit, XOR the fixed linear image into
the destination, then erase the ANDs. Cost depends on input length
independently of matrix density.

Decode a $k$-bit address from a constant one. At bit $x$ split each
prefix bit $b$ into $b\oplus bx,bx$. This costs $2^k-1$ ANDs each way
and $O(2^k)$ wires. Any Boolean function, including a shorter prefix
indicator, is a subset XOR. Charge the one-hot input strings separately
per entry into the recursion level, including storage, decoding, and
uncomputation. Decode the leaf address separately from the outer prefix.

\begin{applemma}[{Shared-Field $\mathbb{F}_{2^{24}}$ Dual Pullback and Characteristic-2 Bit-Count Filtering}]
\label{lem:A2}
Put $m_0=2^{24}$. Over one field $\mathbb F=\mathbb F_{m_0}$ there are
binary column coordinates $\rho$, dual row coordinates $\eta$, and a
binary functional $\pi_0$ such that every field matrix $A$ satisfies

\[
\eta(Y)^{\mathsf T}\rho(A)\rho(x)=\pi_0(YAx).
\]

Each field endpoint of length $p$ uses $24p$ bits at every level.

Let $P=\sum_{\nu=1}^h p_\nu$ count local bits, each depending only on
the label digit at $\nu$. If the used counts span less than $2^k$ for
integer $k\ge0$, equality to a used target count is a sum over $\mathbb F$
of at most $(h+1)^{2^k-1}$ products on at most $2^k-1$ positions each.
The target selects the enabled products.
\end{applemma}

\begin{proof}
Split $X^{m_0}-X$ over $\mathbb F_2$ by adjoining roots of
irreducible factors. Each quotient is a field by the Euclidean algorithm,
and each step splits off another linear factor. The derivative is one,
so all roots are distinct. Repeated squaring shows closure under sums,
products, and nonzero inverses. The roots form a field of size $2^{24}$,
thus of binary dimension 24 by counting basis expansions.

Fix a basis $e_0=1,e_1,\ldots,e_{23}$ with first coordinate $\pi_0$.
Let $\rho(x)$ stack basis coordinates and $\rho(A)$ represent the
induced binary map. Then $\rho(Ax)=\rho(A)\rho(x)$ and $\rho$ preserves
addition and composition. Define $\eta(Y)_{j,t}=\pi_0(Y_j e_t)$.
Expansion gives $\eta(Y)^{\mathsf T}\rho(x)=\pi_0(Yx)$. If $Y_j\ne0$,
the column supported at $j$ with entry $Y_j^{-1}$ pairs to one.
Thus $\eta$ is injective and hence bijective by equal dimensions.
For any left multiplier $M_L$, testing all columns gives

\begin{align*}
\eta(YM_L)&=\rho(M_L)^{\mathsf T}\eta(Y),\\
\eta(YM_1M_2)&=\rho(M_2)^{\mathsf T}\rho(M_1)^{\mathsf T}\eta(Y).
\end{align*}

Thus a term $M_L A R$ uses the row input $\rho(M_L)^{\mathsf T}\eta(Y)$ and
column input $\rho(R)\rho(x)$ to the same binary graph of $A$.

Embed a binary table $A^0$ in the prime subfield. Then
$\rho(A^0)=A^0\otimes I_{24}$ and $\eta(1)=\rho(1)$, so the original
operation uses just the first bit of each slot with the rest zero.
For the $w\times r_0^2$ leaf table the full binary budget is

\[
B_0=24(w+r_0^2).
\]

All subsequent sums and tensor products of tables are formed over
$\mathbb F$. Only the current complete table is converted to binary
wiring. Thus the factor 24 is paid once.

For the count test, equality modulo $2^k$ suffices on the given interval.
Partition the low $k$ bits into consecutive groups of at most six bits.
For a group starting at bit $o$ of length $j$, use the residue period
$M_{\mathrm{per}}=2^j\in\{1,2,4,8,16,32,64\}$, with the empty group
giving the trivial test. For target count $P^*$, the target residue is
$c=\lfloor P^*/2^o\rfloor\bmod M_{\mathrm{per}}$.
Write $d\succeq c$ when every one-bit of $c$ is a one-bit of $d$.
Then in characteristic two,

\[
[\lfloor P/2^o\rfloor\bmod M_{\mathrm{per}}=c]
 =\sum_{\substack{0\le d<M_{\mathrm{per}}\\d\succeq c}}
       [X^{2^o d}](1+X)^P .
\]

Indeed $(1+X)^P=\prod_{i:\,\operatorname{bit}_i(P)=1}(1+X^{2^i})$ by
squaring, so a coefficient is one exactly when the exponent's one-bits
occur in $P$. For actual group value $r$ no term survives unless
$r\succeq c$. In that case each extra one-bit of $r$ doubles the number
of surviving terms, so the number is odd exactly for $r=c$.

Multiply the group tests. Their exponent bits are disjoint, so a product
of coefficients equals the coefficient at the sum of the exponents by
the same bit criterion. Each combined degree $D<2^k$ has a unique group
decomposition. This tests all $k$ bits even when $2^k>64$. Finally

\[
[X^D](1+X)^P=[X^D]\prod_{\nu=1}^h(1+p_\nu X)
   =\sum_{\substack{I\subseteq\{1,\ldots,h\}\\ |I|=D}}
        \prod_{\nu\in I}p_\nu .
\]

Enumerate each subset once in canonical strictly increasing order, then
pad at the end with blanks to length $2^k-1$. The alphabet has $h+1$
symbols. This bounds the number of products over all degrees at once
and avoids multiplicities that could cancel in characteristic two.
For $k=0$ the empty product suffices.
\end{proof}

\begin{applemma}[{Reversible Bene\v{s} Routing and Rank-$m_0^2$ Superoperator Expansion}]
\label{lem:A3}
Any permutation of $2^b$ equal slots, $b\ge1$, selected by a supplied
one-hot string can be routed in $2b-1$ fixed layers of controlled swaps. For a
total of $B'$ slot bits, routing and its inverse together cost at most
$7(2b-1)B'$ charged gates. Every field-linear map on $m_0\times m_0$
matrices is a sum of at most $m_0^2$ maps $Z\mapsto LZR$, and the bound
is sharp.
\end{applemma}

\begin{proof}
Pair adjacent slots at each end. Use input and output pairs
as opposite vertex classes of a bipartite multigraph with one edge per
request. All degrees are two, giving even cycles including double edges.
Color alternately. Each color matches the pairs bijectively. First and
last switch layers split and merge the colors around two parallel networks
of half the size. Two slots need one layer and each doubling adds two.
Only the switch settings depend on the address.

Compute and erase each switch by subset XOR, reusing one control bit.
XOR the first bit of a pair into the second, flip the first conditional
on the switch and the second, then repeat the XOR. This swaps precisely
when enabled. Counting $B'/2$ Toffolis per layer in each direction
gives the claim.

For local dimension $r_{\mathrm{loc}}=m_0$ write
$(\mathcal D Z)_{uv}=\sum_{i,j}D_{uv,ij}Z_{ij}$. With $E_{ui}$ the
matrix unit, set $(R_{ui})_{jv}=D_{uv,ij}$. Then

\[
\mathcal D Z=\sum_{u,i} E_{ui} Z R_{ui},
\]

since entry $(u,v)$ on the right is $\sum_{i,j}Z_{ij}D_{uv,ij}$.
In the array with rows $(u,i)$ and columns $(j,v)$, one term $LZR$
contributes the outer product with entries $L_{ui}R_{jv}$. Conversely
a column basis and the coefficients of all columns in that basis give
one such product per basis column. The minimum length is therefore the
rank. Transposition gives $\delta_{uj}\delta_{vi}$, a permutation matrix
of rank $r_{\mathrm{loc}}^2$.
\end{proof}

\begin{appprop}[{Shared-Field Tiled Parallel Packing}]
\label{prop:A4}
Let $\ell\ge X_*=2^{49}$ be an integer and set

\begin{gather*}
\beta=\frac{986}{1089},\qquad
 h=\left\lceil\frac{\ell+\lceil\log_2\ell\rceil}{24}\right\rceil,\\
 Q=2^{24h-\ell},\qquad s_{\mathrm{tile}}=Q-1 .
\end{gather*}

Given $2^{2\ell}$ matrices $A_z\in\mathbb F^{p\times q}$ with
$p,q\ge Q^2$, put $p'=\lceil p/s_{\mathrm{tile}}\rceil$ and
$q'=\lceil q/s_{\mathrm{tile}}\rceil$. They can be stored in one matrix
$A'$ of size $m_0^h p'\times m_0^h q'$. Each dimension grows by a factor
between $2^\ell$ and $2^\ell(1+4/\ell)$.

Given the one-hot string for $z$, for every integer $1\le k'\le2^{\beta\ell}$
one can apply $Q_{\rho(A_z)}^{\otimes k'}$ coherently, preserving $z$,
with a fixed number $M(\ell)$ of calls to $Q_{\rho(A')}$ satisfying

\[
\log_2\bigl((\ell+1)M(\ell)\bigr)\le\ell/200 .
\]

Outside each such call the additional $T$-count and temporary space are
$O((\ell+1)B')$, where $B'=24m_0^h(p'+q')$. The wiring is independent
of the matrix entries. On all-plus inputs this prepares $k'$ graph
states in tensor product conditional on $z$, as required by Lemma~\ref{lem:A1}.
\end{appprop}

\begin{proof}
Write $s=s_{\mathrm{tile}}$. Pad each matrix with zeros and
partition it into $s^2$ tiles of shape $p'\times q'$. The ceiling in $h$
gives $\ell\le Q<2^{25}\ell$. Thus

\[
1\le \frac{m_0^hp'}{2^\ell p}
 \le\frac Q{Q-1}\left(1+\frac{s-1}{p}\right)
 \le 1+\frac2{Q-1}\le1+\frac4\ell ,
\]

and likewise for $q$. We will give each triple of address, tile row,
and tile column a distinct label.

\textbf{Labels and capacity.} Enumerate $\mathbb F$ as
$\alpha_0,\ldots,\alpha_{m_0-1}$. A digit consists of integers
$|g|<m_0$ and $b\in[L_g]$, where $L_g=m_0-|g|$. Define

\[
C_{g,b}(j,i)=[i=j+g]\alpha_{j-\max(0,-g)}^b,\qquad i,j\in[m_0],
\]

with invalid entries zero and $0^0=1$. On each diagonal these are the
evaluations of the first $L_g$ monomials at $L_g$ distinct points.
A nonzero polynomial of degree below $L_g$ cannot vanish there, since
each root removes a linear factor by division. Disjoint diagonals
therefore give a basis of $m_0^2$ matrices. A label
$\xi=(g,b)$ pairs two length-$h$ vectors of digit parameters, with
$C_\xi=\bigotimes_{\nu=1}^h C_{g_\nu,b_\nu}$. Comparisons and dot
products of indices use ordinary integers, with $\|g\|^2=g\cdot g$.

Sample digits independently and uniformly among the $m_0^2$ pairs.
Put $R_\nu=L_{g_\nu}-b_\nu$, $y=\lfloor\log_2 h\rfloor$, and
$\Delta=\lceil\sqrt{h(y+40)}\rceil$. For each of the 48 bit positions
of $g_\nu^2$ count the ones across $\nu$, and do the same for $b_\nu^2$.
Both squares are below $2^{48}$. Write $P_{\sigma,j}$ for these 96
counts, $\sigma\in\{g,b\}$ and $j\in[48]$. Require

\[
|P_{\sigma,j}-\mathbb E P_{\sigma,j}|\le\Delta\quad\text{for all }\sigma,j,\qquad
 \prod_\nu R_\nu\ge 2^{24\beta h}.
\]

For $R_\nu=r$ each $g_\nu$ with $|g_\nu|\le m_0-r$ fixes $b_\nu$.
Summing $2(m_0-r)+1$ over $1\le r\le k$ and dividing by $m_0^2$ gives
$\Pr(R_\nu\le k)=2k/m_0-(k/m_0)^2$ for $0\le k\le m_0$.
Integrate from $R_\nu/m_0$ to one and average. Since $2u-u^2$ increases
on $[0,1]$, rounding $m_0u$ down gives

\begin{align*}
\mathbb E\ln(m_0/R_\nu)
 &=\int_0^1\Pr(R_\nu/m_0\le u)\,\frac{du}{u}\\
 &\le\int_0^1(2-u)\,du=\frac32 .
\end{align*}

Integrating the midpoint tangent to $1/x$ on $[1,2]$ yields $\ln2\ge2/3$.
Consequently $Z_\nu=(\log_2 R_\nu)/24\in[0,1]$ has mean at least
$29/32>\beta+1/2048$.

For $0\le Z\le1$ the function $\ln\mathbb E\exp(t(Z-\mathbb EZ))$
vanishes with its derivative at zero.
Differentiating twice gives the variance under weights proportional to
$\exp(tZ)$, at most the weighted mean of $(Z-1/2)^2\le1/4$.
Integrating twice bounds the function by $t^2/8$. Independence and
Markov's inequality at $t=\pm4u/h$ therefore bound either tail at
distance $u>0$ from the mean of a sum of $h$ such variables by
$\exp(-2u^2/h)$.

For $j=\lfloor\log_2\ell\rfloor\ge49$ we have
$(\lceil\log_2\ell\rceil+23)/\ell\le(j+24)/2^j\le1/24$,
the last ratio decreasing. Hence $23h\le\ell\le24h$ and $h\ge2^{44}$.
Also $24h-\ell\le\lceil\log_2\ell\rceil+23\le y+29$ since
$\ell\le24h<2^{y+6}$. Finally $h/2048^2\ge2^{y-22}\ge y+40$,
by doubling from $y=44$. Use both tails at $\Delta$ for each count
and the lower tail at $h/2048$ for $\sum_\nu Z_\nu$. The failure
probability is at most

\[
193\exp(-2(y+40))<2^{-y-30}\le1/Q .
\]

Dependence between counts does not affect the union bound. Of
$m_0^{2h}=2^{2\ell}Q^2$ labels we need a fraction $s^2/Q^2\le1-1/Q$.
Inject the triples into retained labels. Let $A_\xi$ be the tile at
$\xi$, zero if unused, and store

\[
A'=\sum_\xi C_\xi\otimes A_\xi .
\]

\textbf{Filtering.} Choose $k$ least with $2^k>2\Delta$. Apply Lemma~\ref{lem:A2}
to all 96 counts of a target label. Unassigned labels carry zero tiles.
Multiplying the tests gives at most $(h+1)^{96(2^k-1)}$ products, each
active on at most $96(2^k-1)$ axes. For an active axis the product
$\phi(g,b)$ of its local bits defines a linear operator by
$C_{g,b}\mapsto\phi(g,b)C_{g,b}$ on the basis above. Expand each such
operator by Lemma~\ref{lem:A3}, leaving the inactive and tile axes unchanged.
Thus the phase for the sum restricted to matching counts costs at most

\[
D_*=\bigl((h+1)m_0^2\bigr)^{96(2^k-1)}
\]

calls to the same $A'$ phase. Each term uses fixed left and right maps
with the dual pullback of Lemma~\ref{lem:A2}. Enable one endpoint according to
the target, apply the phase, and reverse the wiring. Multiplying phases
adds the exponents since $\pi_0$ is additive. This uses one pair of
endpoints throughout. Matching counts imply equal squared norms of
$g$ and of $b$ by weighting their bit counts by powers of two.

\textbf{Extracting the copies.} Fix a target triple with label
$(g,b)$. Set $\tau_\nu=R_\nu-1$ and
$D_\nu=b_\nu+\tau_\nu=L_{g_\nu}-1$. Use the first $k'$ points $d$ in
lexicographic order in the box $0\le d_\nu\le \tau_\nu$, using the same
assignment at both endpoints. There is room since
$\prod_\nu R_\nu\ge2^{24\beta h}\ge2^{\beta\ell}$.
Group these copies by
$v(d)=(\sum_\nu d_\nu,b\cdot d)$. Define

\[
\lambda_{\nu,r}=\prod_{\substack{0\le t\le D_\nu\\t\ne r}}
                 (\alpha_r-\alpha_t)^{-1}.
\]

For $0\le e\le D_\nu$ the polynomial

\[
\sum_{r=0}^{D_\nu}\alpha_r^e\lambda_{\nu,r}
 \prod_{0\le t\le D_\nu,\,t\ne r}(X-\alpha_t)
\]

agrees with $X^e$ at all $D_\nu+1$ points and hence identically.
Comparing coefficients of $X^{D_\nu}$ gives

\[
\sum_{r=0}^{D_\nu}\lambda_{\nu,r}\alpha_r^e=[e=D_\nu].
\]

This includes $D_\nu=0$ by the empty product convention. When $R_\nu=1$
the only copy digit on that axis is zero.

For every integer $|u|\le hm_0^2$ and
$v\in[hm_0+1]\times[hm_0^2+1]$, form the following endpoints of the
filtered phase. Let $0\le r_\nu\le D_\nu$,
$j_\nu=\max(0,-g_\nu)+r_\nu$, $i=j+g$,
$\alpha_r^d=\prod_\nu\alpha_{r_\nu}^{d_\nu}$, and
$\lambda_r=\prod_\nu\lambda_{\nu,r_\nu}$. For the selected tile column
and row take the corresponding slices $x_d,Y_f^{\mathrm{in}}$. Set

\begin{align*}
X_i&=[g\cdot i=u+\|g\|^2]
          \sum_{d:\,v(d)=v}\alpha_r^d x_d,\\
 Y_j&=[g\cdot j=u]\lambda_r
          \sum_{f:\,v(f)=v}\alpha_r^{\tau-f}Y_f^{\mathrm{in}}.
\end{align*}

Here $\tau=(\tau_\nu)_\nu$. Both group coordinates are in range since
$b_\nu,d_\nu<m_0$. Populate the grids independently, with zero elsewhere.

A contributing label $(g',b')$ requires $i=j+g'$.
Subtracting the mask equations gives
$g\cdot g'=\|g\|^2$. Equal squared norms imply
$\|g'-g\|^2=0$. The two grid points now coincide and
each survives for exactly one $u=g\cdot j$, with $|u|\le hm_0^2$
since $|g_\nu|,j_\nu<m_0$. Summing
over $u$ restores the full grid. For any two copies in the same group,
the coefficient of their pairing through this tile is consequently

\[
\prod_{\nu=1}^h\sum_{r=0}^{D_\nu}\lambda_{\nu,r}
           \alpha_r^{b'_\nu+d_\nu+\tau_\nu-f_\nu}.
\]

All exponents are nonnegative. A nonzero product requires each exponent
to be at least $D_\nu$, since every smaller exponent gives zero.
Higher powers may survive interpolation. Thus
$b'\ge b+f-d$ coordinatewise. Taking the dot product
with $b\ge0$ and using $b\cdot(f-d)=0$ yields

\[
b\cdot b'\ge\|b\|^2,\qquad
 \|b'-b\|^2
 =2\|b\|^2-2b\cdot b'\le0 .
\]

It follows that $b'=b$ and $f\le d$. Equality of the
copy sums forces $f=d$. Conversely every desired pair has all exponents
$D_\nu$ and coefficient one. The 96 statistics therefore suffice
without a test of $P_2=\sum_\nu b_\nu$. The two grouping coordinates
refer to copy indices and are both used.

Within a tile pair, $f=d$ means exactly that the original copy indices
agree. Numbering may change at the next tile pair. For tile indices
$\alpha,\gamma\in[s]$, summing the recovered exponents gives

\[
\sum_{\alpha,\gamma}\sum_{t\in[k']}
 \pi_0(Y_{t,\alpha}A_{z,\alpha\gamma}x_{t,\gamma})
 =\sum_{t\in[k']}\pi_0(Y_t A_z x_t).
\]

Each matrix entry occurs once per copy. Lemma~\ref{lem:A2} allows arbitrary
binary endpoints. The identity preserves all basis inputs, so it holds
on superpositions entangled with any reference.

\textbf{Wiring and total cost.} For each tile pair, XOR the slices by
$\mathrm{CNOT}$ into the first $k'$ of $m_0^h$ zero slots, each holding
$24(p'+q')$ bits. Regard each $d$ as an $h$-digit base-$m_0$ slot number.
Complete the injection to a permutation and jointly route both slices
by Lemma~\ref{lem:A3} using $2(24h)-1$ layers. The original inputs fit in $B'$
bits since $k'\le2^\ell$ and each dimension grows at least that much.

Apply the group mask before the grid transforms and the $u$ masks after
them. Obtain each mask bit by XOR from the supplied indicators.
Between masks the two transforms factor over the $h$ axes. Set invalid
rows and out-of-box columns to zero before evaluating powers. On each
axis there are only constantly many local parameter choices, depending
on $m_0$ alone. For each choice gate the input bits by its indicator
and XOR the fixed binary linear image into a fresh string. This costs
$O(B')$ per axis. Retaining every intermediate string, applying the
filter term, and uncomputing after the call costs $O((\ell+1)B')$
in both charged gates and space. Pad disabled calls with a zero endpoint.
Executing one tile pair, one $u,v$, and one term at a time gives

\[
M(\ell)=s^2(2hm_0^2+1)(hm_0+1)(hm_0^2+1)D_* .
\]

By minimality $2^k\le4\Delta\le5\sqrt{h(y+40)}$ and
$\log_2(h+1)\le y+1$. Thus
$\log_2 D_*\le480\sqrt{h(y+40)}(y+49)$. The factors $s$ have logarithms at most
$y+29$, the three index ranges at most $y+50$ each, and
$\log_2(\ell+1)\le y+6$. Using $\ell\ge23h$ and $h\ge2^y$ gives

\[
\frac{\log_2((\ell+1)M(\ell))}{\ell}
 \le \frac{480\sqrt{y+40}(y+49)}{23\cdot2^{y/2}}
       +\frac{6(y+50)}{23\cdot2^y}.
\]

For integer $y\ge44$ the squared successive ratio of the first term
is at most $(85/84)(94/93)^2/2<1$ and the successive ratio of the
second is at most $95/188<1$. At $y=44$ use $\sqrt{84}<10$ to bound
their sum by $468084326541/101155069755392<1/200$. This proves the
claim for all $\ell\ge2^{49}$.
\end{proof}

\section{Brickwork Approximate Design Flattening}
\label{app:B}

\emph{Proof strategy.}---To prevent block norms from growing across recursive levels, we randomize the target matrix from the left using a low-$T$-count brickwork circuit. Lemma~\ref{lem:B1} derives exact complex-sphere tail bounds and Haar subblock concentration from scratch, Lemma~\ref{lem:B2} proves via an elementary Schur--Weyl commutant and polar-isometry telescoping argument that eight overlapping brickwork segments form an approximate $b$-design for $b\ge 1024$, and Proposition~\ref{prop:B3} deduces the simultaneous existence and negligible compilation cost of a common flattening multiplier across all nodes at a given recursion level.

One change of output basis will make every block small simultaneously.

Recall why singular value decomposition holds. Maximizing a Hermitian form
on the unit sphere gives an eigenvector, since first derivatives vanish along
each orthogonal direction and its imaginary multiple. Induct on the invariant
orthogonal complement to obtain an eigenbasis. For $A^\dagger A$ the nonzero
images of this orthonormal basis under $A$ are orthogonal, of lengths the
square roots of the eigenvalues. Normalize them and complete the basis.

\begin{applemma}[{Complex-Sphere Tail Probability for $d \ge 2$ and Haar Subblock Concentration}]
\label{lem:B1}
Let $\xi$ be uniform on the complex unit sphere in $\mathbb C^d$, where $d\ge2$.
For every fixed unit vector $y$ and every $z\in[0,1]$,

\[
\Pr\{|\langle y,\xi\rangle|>z\}=(1-z^2)^{d-1}.
\]

Equivalently, the squared distance from $\xi$ to the line through $y$ has
distribution function $x^{d-1}$ on $[0,1]$.

For positive integers $v,r,t$ with $D_v=2^v=rt$, fix a contraction $A$ of
order $D_v$. Let $Q$ be Haar distributed on $U(D_v)$. For any block $B$
of the $r\times r$ array of blocks of side $t$ in $QA$,

\[
\Pr\{\|B\|>16/\sqrt r\}\le e^{-16t}.
\]

If $b\ge1024$ is an integer, $v\le b$ and $t\ge 2^{b/4}$, then

\[
\mathbb E\operatorname{tr}[(B^\dagger B)^b]\le 2t(256/r)^b .
\]
\end{applemma}

\begin{proof}
A square matrix $Z$ of independent complex entries of density
$\pi^{-1}e^{-|w|^2}$ is almost surely invertible. Conditional on earlier
columns, each new column avoids their proper span, of real volume zero.
Left and right unitaries preserve volume and the joint density proportional
to $\exp(-\operatorname{tr}(Z^\dagger Z))$. By singular value decomposition
the unitary $Z(Z^\dagger Z)^{-1/2}$ transforms equivariantly and inverts
under $Z\mapsto Z^\dagger$. This gives Haar measure. Uniqueness follows by
conditioning the product of two independent invariant samples on either one.

Apply an independent Haar unitary to a normalized Gaussian column.
Conditioning in both orders identifies the invariant column law with
the image law of any fixed unit vector. Before normalization the
squared moduli $Y_j$ are independent with density $e^{-u}$ on $u\ge0$,
by $2r e^{-r^2}\,dr=e^{-u}\,du$ for $u=r^2$.
In a basis starting with $y$, the squared overlap is $Y_1/\sum_j Y_j$.
For $0\le z<1$ conditioning on the last $d-1$ variables gives the tail

\[
\mathbb E\exp\left(-\frac{z^2}{1-z^2}\sum_{j=2}^d Y_j\right)
 =\left(1+\frac{z^2}{1-z^2}\right)^{-(d-1)} .
\]

At $z=1$ the tail vanishes. The remaining sum is almost surely positive,
so the ratio has no atoms, giving the distance formula.

Write $B=E_i^\dagger QA E_j$ with $E_i,E_j$ the two coordinate embeddings.
For unit $x,y$ in $\mathbb C^t$, put $\rho=\|AE_jx\|\le1$. The tail of
$|y^\dagger Bx|$ is zero for $z\ge\rho$, including $\rho=0$. For $0\le z<\rho$
it is $(1-z^2/\rho^2)^{D_v-1}\le e^{-(D_v-1)z^2}$.

A maximal $1/4$-separated set on the sphere in $\mathbb C^t$ is a $1/4$-net.
The balls of radius $1/8$ have disjoint interiors inside the ball of radius
$9/8$, so real $2t$-dimensional volume limits greedy selection to $9^{2t}$
points. Replacing the two maximizing vectors by net points, one at a time,
loses at most $\|B\|/2$. A union bound at $8/\sqrt r$ gives

\[
\Pr\{\|B\|>16/\sqrt r\}\le9^{4t}e^{-64(D_v-1)/r}\le e^{-16t}
\]

since $D_v-1\ge D_v/2$ and $\ln9<4$. The trace sums the $2b$-th powers of
the singular values. Using $\|B\|\le1$ bounds its mean by
$t((256/r)^b+e^{-16t})$. For $b\ge1024$, $2^{b/4}/b^2$ exceeds one and
increases since $2^{1/4}>(1025/1024)^2$. Thus
$e^{-16t}\le2^{-b^2}\le(256/r)^b$.
\end{proof}

\begin{applemma}[{Eight-Segment Brickwork Approximate $b$-Design}]
\label{lem:B2}
For integers $b\ge1024$ and $3b/5\le v\le b$, set
$\mathcal R_b(Q)=Q^{\otimes b}\otimes\overline Q^{\otimes b}$, where the bar
denotes entrywise conjugation. Let $P$ be its Haar average on $v$ qubits.
Split these qubits as evenly as possible into eight consecutive segments.
In each round apply independent Haar unitaries first on pairs
$(1,2),(3,4),(5,6),(7,8)$ and then on $(2,3),(4,5),(6,7)$.
For the product $Q$ of $6b^2$ independent rounds,

\[
\|\mathbb E\mathcal R_b(Q)-P\|\le 2^{-6b^2}.
\]

The product has $42b^2$ factors, each on at most $b/4+2$ qubits.
\end{applemma}

\begin{proof}
Under the identification
$|x\rangle\otimes|\overline y\rangle\leftrightarrow |x\rangle\langle y|$
the action is conjugation by $Q^{\otimes b}$.
Left invariance puts the range of the Haar average in the invariant space,
which it fixes pointwise. Inversion preserves the law, giving self-adjointness.
Thus the average is the orthogonal projection onto that space.

In dimension $d\ge b$, suppose $Y$ commutes with all $Q^{\otimes b}$.
Independent diagonal phases allow nonzero entries only between strings with
identical symbol multiplicities. Thus $Y$ commutes with tensor powers of
arbitrary diagonal matrices, including singular ones, hence by singular value
decomposition with $T^{\otimes b}$ for every square $T$. For
$e=e_1\otimes\cdots\otimes e_b$ we have
$Ye=\sum_{\sigma\in\mathfrak S_b}c_\sigma P_\sigma e$, where $P_\sigma$
permutes copies. Applying $T^{\otimes b}$ gives the same formula on every
simple tensor since the images $Te_j$ are arbitrary. These tensors span,
and conversely every $P_\sigma$ commutes with the tensor powers.

Segment $j$ has $v_j\ge\lfloor v/8\rfloor\ge3b/40-1\ge b/16$ qubits and
dimension $d_j=2^{v_j}\ge b$. A pair uses at most $2\lceil v/8\rceil\le b/4+2$
qubits. On segment $j$ form the column map $V_j$ with unit columns
$d_j^{-b/2}\operatorname{vec}(P_\sigma)$. If $\kappa$ counts cycles including
fixed points, then

\[
(V_j^\dagger V_j)_{\sigma,\rho}
 =d_j^{\kappa(\sigma^{-1}\rho)-b},
\]

since each cycle permits one basis label. Inserting each new symbol as a
singleton or after any old symbol gives
$\sum_\sigma x^{b-\kappa(\sigma)}=\prod_{h=1}^{b-1}(1+hx)$.
Splitting cycles expresses permutations with $b-k$ cycles as products of
$k$ transpositions, at most $b^{2k}$ choices. With
$z=b^2/d_j$, each off-diagonal row sum is at most

\[
\sum_{k\ge1}z^k=\frac{z}{1-z}\le 2^{-20}=:\gamma .
\]

Indeed $b^2 2^{-b/16}$ starts at $2^{-44}$ and decreases, as the sixteenth
power of its successive ratio is at most $(1025/1024)^{32}/2<1$.

Evaluating the Hermitian Gram deviation on a largest coordinate of an
eigenvector gives $\|V_j^\dagger V_j-I\|\le\gamma$. The isometries
$W_j=V_j(V_j^\dagger V_j)^{-1/2}$ satisfy
$\|V_j\|<2$ and

\[
\|V_j-W_j\|=\|(V_j^\dagger V_j)^{1/2}-I\|
 \le\gamma/(1+\sqrt{1-\gamma})\le\gamma .
\]

For a neighboring pair or the full set of segments $\mathcal I$, let

\[
\Delta_{\mathcal I}|\sigma\rangle=\bigotimes_{j\in\mathcal I}|\sigma\rangle,
 \qquad
 M_{\mathcal I}=\left(\bigotimes_{j\in\mathcal I}V_j\right)\Delta_{\mathcal I}.
\]

Each normalized joint permutation factors into identically labeled local
columns upon regrouping. Hence $M_{\mathcal I}$ spans the invariant space.
Replace $V_j$ by $W_j$ to obtain $M_{\mathcal I}^0$. Telescoping before
restriction by the isometry $\Delta_{\mathcal I}$ gives

\[
\|M_{\mathcal I}-M_{\mathcal I}^0\|
 \le |\mathcal I|2^{|\mathcal I|-1}\gamma
 \le 8\cdot2^7\gamma=:\tau=1/1024 .
\]

This bound applies to the entire column map independently of $b!$.
The new map is isometric, so the original has least singular value at least
$1-\tau$. A unit vector in the original range has coefficients of norm at most
$1/(1-\tau)$, hence distance at most $\tau/(1-\tau)$ to the new range.
The reverse distance is at most $\tau$. Splitting the difference of range
projections as $(I-P_{\mathcal I}^0)P_{\mathcal I}-P_{\mathcal I}^0(I-P_{\mathcal I})$
bounds its norm by $\tau/(1-\tau)+\tau\le3\tau$.

Independence gives the one-round moment $\mathcal P$ as the ordered product
of the seven pair projections extended by identities.
Complete the columns of each $W_j$ to a basis. The modified pair projections
are diagonal in the product basis and accept exactly equal permutation labels
at their two ends. The path is connected, so their product is the modified
global projection. Replacing seven local projections and the global one gives

\[
\|\mathcal P-P\|\le 24\tau=3/128<1/2 .
\]

Every pair projection fixes the global invariant space, and so does its
adjoint. Consequently $\mathcal P P=P\mathcal P=P$ and
$\mathcal P^k-P=(\mathcal P-P)^k$ for $k\ge1$. For $k=6b^2$
independent rounds the error is at most $\|\mathcal P-P\|^k\le2^{-6b^2}$
by submultiplicativity, without assuming normality.
\end{proof}

\begin{appprop}[{One-Sided Flattening Existence and Synthesis Cost}]
\label{prop:B3}
For $b,v$ as in Lemma~\ref{lem:B2} write $D_v=2^v=rt$ with positive integers $r,t$
and $t\ge2^{b/4}$. Fix a family
$\mathcal C$ of contractions of order $D_v$ with $|\mathcal C|r^2\le2^{2b}$.
One product $G_{\mathrm{flat}}^\dagger$ as in that lemma satisfies, throughout
the $r\times r$ block array of every $A\in\mathcal C$,

\[
\|(G_{\mathrm{flat}}^\dagger A)_{ij}\|\le128/\sqrt r
 =128\sqrt{t/D_v}.
\]

In the recursion of Appendix~\ref{app:D}, the total cost of implementing all such basis
changes and their inverses at the specified precision is
$O(n^3 2^{0.70n})$ in both $T$ gates and clean auxiliary qubits.
\end{appprop}

\begin{proof}
Draw $Q$ as in Lemma~\ref{lem:B2} after fixing the family. For one block
$B=(QA)_{ij}$ let $u_h,v_h$ run through its global row and column indices,
respectively, and put $v_{b+1}=v_1$. Expanding the matrix power gives

\[
\operatorname{tr}[(B^\dagger B)^b]
 =\sum_{\mathbf u,\mathbf v}\sum_{\boldsymbol\alpha,\boldsymbol\delta}
 \prod_{h=1}^b
 \overline{Q_{u_h\alpha_h} A_{\alpha_h v_h}}\,
 Q_{u_h\delta_h} A_{\delta_h v_{h+1}},
\]

where each inner index runs over all $D_v$ coordinates. Each product of the
unitary entries is a matrix element of $\mathcal R_b(Q)$, and its coefficient
has modulus at most one. The difference of expectations from Haar is at most

\[
t^{2b}D_v^{2b}2^{-6b^2}\le2^{-2b^2}\le t(256/r)^b .
\]

Lemma~\ref{lem:B1} and $\|B\|^{2b}\le\operatorname{tr}[(B^\dagger B)^b]$ give
by Markov's inequality a failure probability at most
$3t(256/r)^b/(128^2/r)^b=3t/64^b$. The union bound gives at most
$3\cdot2^{2b}2^b/64^b=3\cdot2^{-3b}<1$. Fix a successful
$G_{\mathrm{flat}}^\dagger=Q$ offline.

At level $i$ let $G_i=G_{\mathrm{flat}}^\dagger$ for $b=n$. Lemma~\ref{lem:C2}
uses $G_i^\dagger$ once per forward visit or $G_i$ once per inverse visit,
outside the amplification loop. By Lemma~\ref{lem:C3} each factor on at most
$n/4+2$ qubits uses at most $2^{n/2+5}$ scalar positions, each costing
$O(n)$ at $p=8n+20$. The visit counts of Lemma~\ref{lem:D1}
satisfy $C_{i-1}=K_i C_i$, $K_i\ge2$ and $C_0\le2^{0.501(33/83)n}$.
Thus $C_i\le2^{-i}C_0$ and $\sum_i C_i<2C_0$, giving at most

\[
42n^2\,2^{n/2+5}\sum_i C_i
 <84n^2\,2^{(58033/83000)n+5}
\]

positions, since $1/2+0.501(33/83)=58033/83000<0.70$.
\end{proof}

\section{Leaf-Only Dilation, Singular-Value Pre-Distortion, and Actual-Block Refinement}
\label{app:C}

\emph{Proof strategy.}---Propagating final precision $\varepsilon$ through every recursive level would inflate the $T$-count by polynomial factors in $L$. Lemma~\ref{lem:C1} proves that applying three-call exact amplification $\mathcal{A}_3(W)$ to the sum of an executed coarse unitary $W_c$ and the residual of its \emph{actual} zero block $B=J^\dagger W_c J$ suppresses both non-normal error and workspace leakage simultaneously. Lemma~\ref{lem:C2} pushes one-qubit dilation down to the leaves by inverting the odd amplification polynomial on singular values, and Lemma~\ref{lem:C3} bounds error accumulation across one shared $p$-qubit phase register via one-sided telescoping against ideal prefixes.

At each call $J$ appends its logical work qubits in state zero, omitting
exactly restored scratch. Put $\Pi=JJ^\dagger$, $R_{\mathrm{zero}}=I-2\Pi$.
For a unitary $W$ with zero block $D=J^\dagger WJ$ and positive odd $K$ put

\[
\mathcal A_K(W)=(-W R_{\mathrm{zero}} W^\dagger R_{\mathrm{zero}})^{(K-1)/2}W .
\]

\begin{applemma}[{Three-Call Exact Isometry Amplification and Actual-Zero-Block Correction}]
\label{lem:C1}
For any such $W$,

\[
(-W R_{\mathrm{zero}} W^\dagger R_{\mathrm{zero}})WJ
 = WJ(I-4D^\dagger D)+2JD .
\]

For unitary $U$, if $\|D-U/2\|\le h$, then
$\|\mathcal A_3(W)J-JU\|\le8h$. For two unitaries with actual zero blocks
$B,B_r$, three calls to their multiplexed unitary, counting its adjoint,
give isometry error at most $4\|B_r-(U-B)\|$.
\end{applemma}

\begin{proof}
Put $\Pi'=W\Pi W^\dagger$. We have $\Pi'WJ=WJ$, $\Pi WJ=JD$
and $\Pi'J=WJD^\dagger$. Expanding $-(I-2\Pi')(I-2\Pi)WJ$ gives the
identity. Since $\|D\|\le1$, subtracting products gives

\[
\|I-4D^\dagger D\|\le4(\|U/2\|+\|D\|)h\le6h .
\]

Also $\|2JD-JU\|\le2h$. This bounds the full output including leakage,
without normality or postselection.

Give each unitary disjoint work, extending by identity on the other's work.
Between two selector Hadamards apply the first on zero and the second on one.
Including the selector and both work registers in $J$ gives $D=(B+B_r)/2$,
as required. Both reflections test all three. Using the actual $B$ matters.
For $B=\alpha U$, $0<\alpha<1$, a zero correction yields amplified block
$(3\alpha-\alpha^3)U/2$ and squared isometry error $2-3\alpha+\alpha^3>0$.
\end{proof}

\begin{applemma}[{Leaf-Only One-Qubit Dilation and Singular-Value Pre-Distortion}]
\label{lem:C2}
Under the hypotheses of Proposition~\ref{prop:B3} with $r=2^\ell$, let $K$ be the least
odd integer at least $256\sqrt r$. Each target $X$ is realizable as a zero block
using $K$ calls (including inverses) to a multiplexed child unitary, a common
basis change and $\ell$ address qubits. Child targets have order divided by
$r$ and norm at most $\pi/4$. One dilation qubit at the leaf suffices.
Adjoints and controls preserve the call counts.
\end{applemma}

\begin{proof}
First consider any zero block $D$ with paired singular vectors
$Dv_j=\sin\theta_j\,u_j$, $D^\dagger u_j=\sin\theta_j\,v_j$,
$0\le\theta_j\le\pi/2$. Put $g_j=Ju_j$, $w_j=WJv_j$. The two orthonormal
families have cross inner products
$\langle g_i,w_j\rangle=\delta_{ij}\sin\theta_j$. Hence the spaces for
distinct indices are orthogonal, including at repeated singular values.
Suppress the index and put $s_\theta=\sin\theta$, $c_\theta=\cos\theta$.
With $\Pi'=W\Pi W^\dagger$ we have $\Pi w=s_\theta g$ and $\Pi'g=s_\theta w$.
For $c_\theta>0$, in the basis $g,(w-s_\theta g)/c_\theta$ these project onto
$(1,0)$ and $(s_\theta,c_\theta)$, respectively. Thus

\[
-(I-2\Pi')(I-2\Pi)=
 \begin{pmatrix}\cos 2\theta&\sin 2\theta\\
                -\sin 2\theta&\cos 2\theta\end{pmatrix}.
\]

This takes $(\sin t,\cos t)$ to $(\sin(t+2\theta),\cos(t+2\theta))$.
Consequently $J^\dagger\mathcal A_K(W)J$ maps $v_j$ to
$\sin(K\theta_j)u_j$, also at $\theta_j=0$. At $\theta_j=\pi/2$ we have
$g_j=w_j$ and each step gives a minus sign, again yielding the formula.
Any unitary completion works with its true inverse.

For each $X=L_X\operatorname{diag}(\sigma_j)R_X^\dagger$ at this level define

\begin{align*}
Z_X&=L_X\operatorname{diag}\!\left(\sin\!\left(
       \frac{\arcsin(\sigma_j)}{K}\right)\right)R_X^\dagger,\\
A_X&=\frac{2K}{\pi}Z_X .
\end{align*}

Since $0\le\arcsin(\sigma_j)/K\le\pi/(2K)$ and $\sin t\le t$ there,
each $A_X$ is a contraction. Fix all of them before choosing the common
left multiplier $G_i$ of Proposition~\ref{prop:B3}. The child targets satisfy

\[
X_{uv}=r(G_i Z_X)_{uv},\qquad
 \|X_{uv}\|\le r\frac{\pi}{2K}\frac{128}{\sqrt r}\le\pi/4 .
\]

Proceed from the outermost level inward, fixing ideal targets at each step.

Let $W_{uv}$ be child unitaries on common work with clean embedding $J'$,
so $(J')^\dagger W_{uv}J'=X_{uv}$. Given high address $v$ and low data
$\psi$, apply $\mathrm{H}^{\otimes\ell}$ to a zero work address. Call $W_{uv}$
controlled by the new address $u$ and old address $v$, swap addresses and
apply $\mathrm{H}^{\otimes\ell}$ to the work address now holding $v$. This gives

\[
\frac1{\sqrt r}\sum_u |u\rangle_{\mathrm{high}}\otimes
 (\mathrm{H}^{\otimes\ell}|v\rangle)_{\mathrm{addr}}
 \otimes W_{uv}J'|\psi\rangle .
\]

Compression contributes another $1/\sqrt r$, so the base unitary $W$
has zero block $(X_{uv}/r)_{uv}=G_i Z_X$. With singular bases $G_i L_X,R_X$,
amplification gives zero block $G_i X$. Apply $G_i^\dagger$ to data alone.
The routing identity holds for arbitrary child blocks, even scalars.

At a leaf of dimension $d$ form on one extra qubit the direct sum over $j$ of

\[
\begin{pmatrix}
 \sigma_j&\sqrt{1-\sigma_j^2}\\
 \sqrt{1-\sigma_j^2}&-\sigma_j
 \end{pmatrix}.
\]

Each matrix is orthogonal. Multiplying on the left by $I_2\otimes L_X$ and
right by $I_2\otimes R_X^\dagger$ gives an order-$2d$ unitary with zero block
$X$. All prefixes share this qubit.
At every internal level the reflection tests the new address, every child work
qubit, the dilation qubit and any shared phase register. With levels numbered
from the inside out and $p$ such phase qubits, the exact logical work counts are

\[
a_{-1}^{\mathrm{log}}=1+p,\qquad
 a_i^{\mathrm{log}}=\ell_i+a_{i-1}^{\mathrm{log}}=1+p+\sum_{j=0}^i\ell_j .
\]

Outer addresses remain controls. The ideal top zero block $U$ preserves norm,
so its orthogonal output component vanishes on clean inputs.

To see why all tests matter, take scalar children $\delta_{uv}$ for $r=2$, dilated by
$\mathrm{Z}$ on the diagonal and $\mathrm{X}$ off it. The full zero block is
$I_2/2$, amplified to $I_2$ by three calls. Testing only the address gives
$D'=(I\otimes\mathrm{Z}+\mathrm{X}\otimes\mathrm{X})/2$ with
$(D')^\dagger D'=I/2$. Its three-call block remains $D'$ by Lemma~\ref{lem:C1},
leaving only $I_2/2$ after compression of the dilation qubit.

Reading the alternating product backwards gives
$\mathcal A_K(W)^\dagger=\mathcal A_K(W^\dagger)$. There are $K-1$ reflections
and $(K+1)/2$ forward and $(K-1)/2$ inverse base calls, interchanged in the
adjoint, which starts with $G_i$. A common enable controls the child, the
basis change, the routing and each reflection, with one more bit in the zero
test. Each external minus sign becomes $\mathrm{Z}$ on the enable, or
$\mathrm{X}\mathrm{Z}\mathrm{X}\mathrm{Z}$ unconditionally. A controlled swap
uses two $\mathrm{CNOT}$ gates around a Toffoli per bit. For
$D_{\mathrm{rot}}=(\mathrm{S}\mathrm{H})\mathrm{T}(\mathrm{S}\mathrm{H})^\dagger$
we have

\[
D_{\mathrm{rot}}=e^{i\pi/8}e^{-i\pi\mathrm{Y}/8},\qquad
 D_{\mathrm{rot}}\mathrm{Z} D_{\mathrm{rot}}^\dagger
 =(\mathrm{Z}+\mathrm{X})/\sqrt2=\mathrm{H} .
\]

Conjugating the target of $\mathrm{CZ}$ implements controlled $\mathrm{H}$.
Reversible conjunctions and their inverses give linear cost in the number of
routed or tested bits.
\end{proof}

\begin{applemma}[{Shared Phase Register and Error-Certified Entry Interface}]
\label{lem:C3}
Let $D_0$ be a power of two and $p\ge1$ an integer. Every unitary of order
$D_0$ admits the same Clifford sequence interleaved with

\[
E(D_0)=D_0+3\binom{D_0}{2}\le2D_0^2
\]

scalar phase positions. A $3(p+1)E(D_0)$-bit program uses one shared $p$-qubit
phase register. Each position, including controlled and adjoint forms, costs
$O(p+\log_2 D_0+1)$ in $T$ gates and scratch, excluding program access.
Its error on inputs with the register zero is at most $24\cdot2^{-p}$.
Errors add over executed positions in the recursion.

Assume an oracle that, given $(i,j,t)$ with integer $t\ge1$, returns rational
approximations to $\Re U_{ij}$ and $\Im U_{ij}$ with certified errors
at most $2^{-t}$ each. If the coarse circuit format admits a program with
actual zero block $B$ satisfying $\|B-U\|<1/(64N)$, one can certify a program
with $\|B-U\|<1/(32N)$.
\end{applemma}

\begin{proof}
Eliminate subdiagonal entries column by column in fixed order. For
pivot $x$ and lower entry $y$, multiply the lower row by
$e^{i(\arg x-\arg y)}$ with $\arg 0=0$, then rotate the two rows by
$\left(\begin{smallmatrix}\cos t&\sin t\\-\sin t&\cos t\end{smallmatrix}\right)$
with cosine and sine proportional to $(|x|,|y|)$, using $t=0$ for two zeros.
This preserves earlier zeros. The triangular unitary is diagonal by successive
column orthogonality. Restore all $D_0$ diagonal phases and undo the eliminations.
Each inverse rotation is $e^{-it\mathrm{Y}}$ on the chosen pair. Translate the
pair by $\mathrm{X}$ gates to start at zero and clear all but one differing
bit by $\mathrm{CNOT}$ gates. Conjugate phases $-t,t$ on the two positions by
$\mathrm{S}\mathrm{H}$ on that bit, since
$(\mathrm{S}\mathrm{H})\mathrm{Z}(\mathrm{S}\mathrm{H})^\dagger=\mathrm{Y}$.
Conjugations cancel elsewhere. One phase undoes the row phase. Keeping all
slots, even for zero angles, gives the count and preserves global phase.

For $z=x+iy$ with $|x|,|y|\le1/2$, the weights

\[
(1/4+x/2,\ 1/4+y/2,\ 1/4-x/2,\ 1/4-y/2)
\]

on $1,i,-1,-i$ have sum one and mean $z$. Multiply the first three cumulative
sums by $2^p$ and round to nearest integers, breaking ties upwards. These
ordered thresholds require $p+1$ bits each to include $2^p$. Between two
$\mathrm{H}^{\otimes p}$ layers apply one $\mathrm{S}$ phase for each threshold
at most the register value, by computing the comparison into a bit, applying
$\mathrm{S}$ and uncomputing. The zero block is the discrete mean. Moving a
boundary by at most half a grid interval changes it by at most
$\sqrt2\,2^{-p-1}$ since consecutive phases differ by $\sqrt2$. This remains
true for endpoints and coincident boundaries, so the error is at most
$3\cdot2^{-p}$. Compare with a leading zero on the register by propagating
subtraction borrows from low bits. Each next borrow is the majority of the
complemented minuend bit, the subtrahend bit and the incoming borrow, using
a constant number of Boolean operations. All intermediate bits are uncomputed.

For a phase $\theta$ set $z=e^{i\theta}/2$. Include position and enable tests
in the marks. On the selected sector Lemma~\ref{lem:C1} applied to the Walsh circuit
gives error $8\cdot3\cdot2^{-p}$, also for the inverse by Lemma~\ref{lem:C2}.
Elsewhere the Walsh circuit is $I$, so amplification gives $-I$. Supply a
minus sign precisely there to obtain identity for every register input.
Paired basis changes cancel when disabled. The tests, three comparison
rounds, two reflections and uncomputation give the cost.

Write $A_j,Q_j$ for actual and ideal gates, grouping each scalar circuit as
one gate. Ideal phases act trivially on the phase register. On inputs with
that register zero, the restricted norm of $A_j-Q_j$ is at most
$24\cdot2^{-p}$ by taking the maximum over coherent addresses, even if distinct
angles share a rounded word. For $k$ gates the difference on clean input is

\[
\sum_{j=1}^k A_k\cdots A_{j+1}(A_j-Q_j)Q_{j-1}\cdots Q_1J .
\]

Every ideal prefix keeps the phase register zero, since external reflections
are diagonal there and routing leaves it alone. Every actual suffix is unitary
even on leaked amplitudes. Hence errors add without resets.
For $\theta=0$ and $p\ge2$ the Walsh circuit has a $+1$
eigenspace of dimension $2^{p-1}$, containing a vector orthogonal to $|0^p\rangle$.
The three-call operation negates this vector in the marked sector, so a
uniform full-space gate estimate would fail.

Enumerate all ordered integer threshold triples in all slots, including the
small basis changes, reusing each choice at repetitions and adjoints.
Compute each candidate's actual $B$ by finite matrix multiplication. Logical
lookups are signs or permutations and gate entries use rational arithmetic,
$i$ and $\sqrt2$ (obtainable by bisection). Test

\[
(32N)^{-2}I-(B-U)^\dagger(B-U)\succ0 .
\]

By completing the square a Hermitian matrix with first pivot $\alpha$,
remaining first column $y$ and trailing block $Z$ is positive definite exactly when
$\alpha>0$ and $Z-yy^\dagger/\alpha\succ0$. At increasing precision revisit
all candidates with rational interval arithmetic. Divide only by certified
positive pivots and accept only when all are positive. By continuity a
strictly feasible candidate eventually passes every test. Undecided cases
cannot delay termination. No equality tests on real inputs are needed.
\end{proof}

\section{Balanced Geometric Recursion and Proof of Theorem~\ref{thm:adaptive}}
\label{app:D}

\emph{Proof strategy.}---Lemma~\ref{lem:D1} calibrates the geometric recursion ratio $c=33/58$ and batch exponent $\beta=986/1089$ above the cutoff $N_0=2^{59}$ (handling $n<N_0$ directly), ensuring that visit multiplicities, flattening dimensions, and shared-field packing capacities satisfy all upstream hypotheses with exponentially decaying batch overhead. The proof of Theorem~\ref{thm:adaptive} then aggregates coarse $T$-count, peak live clean ancillas, shared-register error $\|B-U\|<1/(64N)$, residual refinement, and the Proposition~\ref{prop:G1} lower bound.

\begin{applemma}[{Balanced Ratio $c=33/58$ Schedule and Cutoff Analysis}]
\label{lem:D1}
Take $X_*=2^{49}$, $N_0=2^{59}$, $p=8n+20$ and $\beta=986/1089$.
For $n\ge N_0$ there is a schedule of strictly decreasing integer lengths
$\ell_0,\ldots,\ell_{J_*}\ge X_*$, numbered from the innermost level outwards,
such that

\begin{gather*}
\ell_{i+1}\ge(9/16)\ell_i,\qquad \ell_{J_*}<2X_*,\\
0.696n\le s:=\sum_i\ell_i\le0.700n .
\end{gather*}

Set $r_i=2^{\ell_i}$, $S_i=\sum_{j>i}\ell_j$ and $d=2^{n-s}$. The schedule
meets the flattening and packing hypotheses. Its binary endpoint lengths
satisfy $B_i=O(N\sqrt n\,2^{-S_i})$, and the sum of the batch preparation
costs is $O(N\sqrt n)$. For $1\le n<N_0$ a direct coarse construction has
the same asymptotic budget.
\end{applemma}

\begin{proof}
The capacity exponent in Proposition~\ref{prop:A4} satisfies
$29/32-\beta=29/34848>1/2048$.
To choose a ratio, first take unrounded lengths $x_i=x_0c^i$ for $0<c<1$.
Balancing the leading exponents of the address and leaf program lengths
requires $x_0=n-\sum_{i\ge0}x_i$, giving

\[
x_0/n=(1-c)/(2-c),\qquad \sum_{i\ge1}x_i/n=c/(2-c).
\]

If $\alpha$ bounds both the call and batch exponents per bit, parent capacity
requires $\alpha\le\beta c$. Decoding a prefix of $2\sum_{i\ge1}x_i$ bits at
each of $2^{\alpha\sum_{i\ge1}x_i}$ visits requires
$(2+\alpha)c/(2-c)\le1$. The bounds $\beta c$ and $2/c-3$ on $\alpha$,
one increasing and one decreasing, meet at

\[
c=33/58,\qquad \beta c=2/c-3=17/33=1/2+1/66 .
\]

This maximizes the smaller bound for this budget. We use $\alpha=0.506$.

For $n<N_0$ apply Lemma~\ref{lem:C3} directly to $U$. At most $2N^2$ positions cost
$O(nN^2)$ in either resource. Here $nN^2/(N\sqrt n)\le2^{N_0}\sqrt{N_0}$,
a large absolute constant.

Now let $n\ge N_0$. Put $q=\lceil\log_2 n\rceil$ and define

\begin{align*}
x_i&=(25n/83)c^i,\qquad J_*=\max\{i:x_i\ge X_*\},\\
 \ell_i&=\lfloor x_i\rfloor\quad(1\le i\le J_*),\qquad
 A_{\mathrm{out}}=\sum_{i=1}^{J_*}\ell_i,\\
 \ell_0&=\left\lfloor\frac{2(n-A_{\mathrm{out}})+q}{4}\right\rfloor .
\end{align*}

We have $x_1\ge X_*$ and $c^2<1/2$, so $1\le J_*\le2q$.
Also $q/n\le2^{-20}$ at $n=2^{59}$ and on each subsequent interval
$2^{q-1}<n\le2^q$, since $q/2^{q-1}$ decreases from $q=60$.
The discarded tail is below $X_* /(1-c)<3X_*$. Each floor loses less
than one, so

\[
0\le33n/83-A_{\mathrm{out}}<3X_*+2q\le n/256 .
\]

It follows that $(n+A_{\mathrm{out}})/2-1\le s\le(n+A_{\mathrm{out}})/2+q/4$,
giving the stated bounds on $s$, and
$x_0-1\le\ell_0\le x_0+n/512+q/4$. In particular $\ell_0\ge X_*$.
For the first ratio use $\ell_1\ge cx_0-1$ and

\[
(c-9/16)25/83>(9/16)(1/512+2^{-22})+2^{-59}.
\]

For all later ratios use $(c-9/16)X_*>1$. Strict decrease follows from
$(1-c)X_*>1$ and $\ell_1\le cx_0<x_0-1$. Finally $x_{J_*}<X_* /c<2X_*$.

Level $i$ has $2^{2S_i}$ possible outer prefixes and order $2^{n-S_i}$.
Since $S_i\le33n/83$, $n-S_i\ge3n/5$. Its block side is at least
$d\ge2^{0.30n}$, and $2^{2S_i}r_i^2\le2^{2n}$. This checks Proposition~\ref{prop:B3}
with $b=n$ at every level. The exact child order is $2^{n-S_i-\ell_i}$.
With $K_i$ from Lemma~\ref{lem:C2} we have

\begin{align*}
K_i&<256\sqrt{r_i}+2\le512\sqrt{r_i}\le2^{0.501\ell_i},\\
 C_i&=\prod_{j>i}K_j\le2^{0.501S_i},\qquad
 K_*=\prod_j K_j\le2^{0.501s}.
\end{align*}

Here $9\le0.001\ell_i$. Let $C_i$ count visits to level $i$. There is one
root visit. Each visit makes $K_i$ child calls, so $C_{i-1}=K_i C_i$
for $i\ge1$ and $K_*$ counts leaf calls.
These counts include both directions. Coherent prefixes share the same slots.

The leaf word has length $w=3(p+1)E(2d)=3(8n+21)(6d^2-d)$.
With $\delta_0=(2(n-A_{\mathrm{out}})+q)\bmod4$ we have

\begin{gather*}
2\ell_0-2(n-s)=q-\delta_0,\\
 (n/8)d^2\le r_0^2=2^{q-\delta_0}d^2<2nd^2 .
\end{gather*}

The initial table has $r_0^2$ columns of $w$ bits. Embed its entries in the
prime subfield of $\mathbb F_{2^{24}}$. The total binary endpoint length is

\[
B_0=24(w+r_0^2)=\Theta(nd^2)=\Theta(\sqrt n\,d\,2^{\ell_0}).
\]

Both field lengths exceed the squared padding parameter of Proposition~\ref{prop:A4},
since each is at least $d^2\ge2^{0.6n}\ge(2^{25}n)^2$ by
$0.6n\ge2(25+q)$ and only grows.
All tables stay over the same field, so the factor $24$ occurs once.
For $i\ge1$,

\[
2^{\ell_i}B_{i-1}\le B_i\le2^{\ell_i}(1+4/\ell_i)B_{i-1}.
\]

Since $\ell_i\ge x_i/2$, summing reciprocals backwards from $x_{J_*}\ge X_*$
gives

\[
\prod_{i=0}^{J_*}(1+4/\ell_i)
 \le\exp\!\left(8\sum_{i=0}^{J_*}1/x_i\right)
 \le\exp\!\left(\frac8{X_*(1-c)}\right).
\]

Consequently, uniformly in $i$,

\[
B_i=O(\sqrt n\,d\,2^{\sum_{j=0}^i\ell_j})=O(N\sqrt n\,2^{-S_i}).
\]

Write $M(\ell)$ for the packed phase call count of Proposition~\ref{prop:A4}, so
$\log_2((\ell+1)M(\ell))\le0.005\ell$. One visit needs
$k_0=2K_0$ phases at level zero for reading and erasing, and
$k_i=K_i M(\ell_i)$ for $i\ge1$, since one packed extraction prepares an
entire child batch. Hence $\log_2 k_i\le0.506\ell_i$, including the factor
two at level zero. For $i<J_*$,

\begin{gather*}
\beta\ell_{i+1}\ge(493/968)\ell_i>0.506\ell_i,\\
 k_iB_i\le 2^{\ell_{i+1}}B_i\le B_{i+1}.
\end{gather*}

For all visits at level $i<J_*$ put $\ell=\ell_{i+1}$ and $u=S_{i+1}$.
Since $S_i=\ell+u$, the wiring cost for their batches, with the one-hot
inputs charged separately, is

\[
O(C_i(\ell+1)M(\ell)B_{i+1})
 =O(N\sqrt n\,2^{0.506\ell-0.499u}) ,
\]

since $0.501(\ell+u)+0.005\ell-u=0.506\ell-0.499u$.
Summing the adjacent ratio inequalities from $i+1$ to $J_*-1$ gives
$u\ge(9/16)(\ell+u-\ell_{J_*})$, even for the empty sum. Thus
$u\ge(9/7)(\ell-\ell_{J_*})$ and

\[
0.506\ell-0.499u
 \le-\frac{949}{7000}\ell+\frac{4491}{7000}\ell_{J_*}
 \le-\ell/8+2X_* .
\]

The slope $-949/7000<-1/8$ makes the sum over distinct lengths at most
an absolute multiple of $N\sqrt n\,2^{2X_*}\sum_{\ell\ge1}2^{-\ell/8}$.
The outermost table is fixed and its phase can be applied directly by
$\mathrm{CZ}$ gates.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:adaptive}}
\begin{proof}
\textbf{Coarse implementation.} Fix $U$. In the recursive case of Lemma~\ref{lem:D1}
apply Lemma~\ref{lem:C2} from the top down to determine the ideal leaf unitaries and
basis changes. Compile their scalar positions by Lemma~\ref{lem:C3}.

Let $z_i$ comprise the row and column addresses of level $i$, and $\lambda_i$
the concatenation of all $z_j$ with $j>i$, in descending order. Form the
table $A^0_{\lambda_0}$ with the program for $(\lambda_0,z_0)$ in column $z_0$.
For $i\ge1$ pack the tables $A^{i-1}_{(\lambda_i,z_i)}$ over the address
$z_i$ into $A^i_{\lambda_i}$ by Proposition~\ref{prop:A4}. The last table is fixed.
For each visit to $i<J_*$ use $M(\ell_{i+1})$ parent phases to extract
the level $i$ batch on $k_i$ register pairs initialized in $|+\rangle$ on
every qubit. At level zero use one-hot $z_0$ on the column side, padding each field slot
outside its first bit by zeros. Walsh conjugation on the used row bits turns
the graph phase into XOR of the selected word. The word serves only as a
control, so repeating the lookup at the unchanged address erases it.

Decode $\lambda_i$ once per visit. Its one-hot bits supply the feedback of
Lemma~\ref{lem:A1} and by subset XOR give the indicators for $z_{i+1}$ when preparing
the batch. Parent phases use the parent's prefix. Conditional on each prefix,
unused graph states remain a tensor product. Indeed extraction
applies the product of the selected phases, and consumption with the full
prefix correction acts as the logical phase times $2^{-B_i/2}$ for every
outcome. The identity holds on each amplitude, including inputs entangled
with unused registers. While a child batch is live, its prefix
$(\lambda_i,z_i)$ is unchanged. All child resources are consumed and the
child decoding undone before a swap or Walsh transform mixes $z_i$. The
remaining parent resources depend only on $\lambda_i$.

After uncomputation or reset of scratch, every record gives the same logical
unitary $W_c$ times an input-independent positive scalar, even for nonzero
logical work. For $W_c^\dagger$ reverse the logical sequence and take adjoints,
using fresh resources for self-inverse graph phases. For controlled calls
keep preparation, decoding, reading and erasure unconditional. Control marks
and outer operations as in Lemmas~\ref{lem:C2} and~\ref{lem:C3}. The disabled action is the
identity on all logical inputs with the same record scalar. Graph edges need
no quantum control.

\textbf{Coarse cost and accuracy.} Besides the batches in Lemma~\ref{lem:D1}, prefix decoding
and its inverse cost

\begin{gather*}
O\left(\sum_i C_i2^{2S_i}\right)=O(n2^{0.995n}),\\
 2.501(33/83)=82533/83000<0.995 .
\end{gather*}

Separate decoding of $z_0$ costs $O(r_0^2)$ per leaf, or $O(nd^2)$ including
lookup, erasure and scalar gates. Each level
has at most $K_*$ base calls and as many reflections, each using $O(n)$
routing or test operations since $s+1+p=O(n)$. These costs are together
$O(n^2d^2 K_*)$, where

\[
d^2 K_*\le2^{2n-1.499s}\le2^{0.956696n}\le2^{0.96n}.
\]

Proposition~\ref{prop:B3} bounds the basis changes. All these costs are $O(N\sqrt n)$
since $n^k2^{-\gamma n}$ is bounded for fixed $k,\gamma>0$ by its eventual
geometric decay. The same estimates cover temporary space by summing the
individual allocations. Even simultaneous pending batches occupy at most
$\sum_{i<J_*}B_{i+1}\le B_{J_*}/(1-2^{-X_*})$ qubits.

Since $E(2d)\le8d^2$, the scalar position count per coarse call is at most

\[
8\cdot2^{0.96n}+84n^2\,2^{0.70n+5}\le2^{4n+4}
\]

for $n\ge N_0$, using $n^2\le2^{2q}$ and $q\le n/2^{20}$. The direct branch
also respects this bound. With $J_c$ appending the coarse work, Lemma~\ref{lem:C3} gives

\begin{gather*}
B=J_c^\dagger W_cJ_c,\\
 \|B-U\|\le\|W_cJ_c-J_cU\|
 \le24\cdot2^{4n+4-p}<1/(64N).
\end{gather*}

\textbf{Refinement.} Set $z_{ij}=N(U_{ij}-B_{ij})$, of modulus less
than $1/64$. Put $f=\lceil L+7\rceil$. Use the three thresholds of Lemma~\ref{lem:C3}
on $f$ qubits without scalar amplification, obtaining means $s_{ij}$ with
$|s_{ij}-z_{ij}|\le3\cdot2^{-f}$. Apply just the routing identity of
Lemma~\ref{lem:C2} with $r=N$ and scalar children. The resulting unitary $W_r$ uses
$n+f$ logical work qubits and has zero block $B_r=(s_{ij}/N)_{ij}$. Thus

\begin{align*}
\|B_r-(U-B)\|&\le\|B_r-(U-B)\|_F\\
 &=\left(\sum_{i,j}|s_{ij}-z_{ij}|^2/N^2\right)^{1/2}\le3\cdot2^{-f}.
\end{align*}

For word length $w_f=3(f+1)$ split the $2n$ address bits into two parts
with one-hot lengths $S/b_f$ and
$b_f=2^{\max\{0,\lfloor\log_2(N/\sqrt{w_f})\rfloor\}}$.
From the high indicators write $b_f$ candidate words by $\mathrm{CNOT}$
gates. Select by bitwise AND with the low indicators followed by XOR.
Including reversal, this costs $O(S/b_f+b_fw_f)$ in either resource.
Here $b_f$ divides $S$. If $w_f\le S$, then
$N/(2\sqrt{w_f})<b_f\le N/\sqrt{w_f}$. Otherwise $b_f=1$ and $S+w_f<2w_f$.
Since $w_f=\Theta(L)$, including $O(n+f)$ for comparisons and routing
gives $O(N\sqrt L+L)$. Control only routing and threshold marks.
The internal Walsh layers and lookups cancel when disabled.

Combine $W_c,W_r$ by the selector of Lemma~\ref{lem:C1}, obtaining $W$ with
$D=(B+B_r)/2$. Thus $\|D-U/2\|\le(3/2)2^{-f}$ and the common isometry
$V=\mathcal A_3(W)J$ satisfies

\[
\|V-JU\|\le12\cdot2^{-f}<\varepsilon .
\]

This proves pointwise existence for arbitrary $U$. With the certified interface
use Lemma~\ref{lem:C3} to obtain $\|B-U\|<1/(32N)$. The schedule uses rational
comparisons and $K_i$ can be chosen by squaring integers. Approximate each
component of $U_{ij}$ and $B_{ij}$ within $2^{-f-n-4}$. The components of
$z_{ij}$ then have errors at most $2^{-f-3}$ and remain in range.
Rounding these rationals gives entry error at most
$(3+\sqrt2/8)2^{-f}$ and final error below $16\cdot2^{-f}$. If the tolerance
itself is given by certified approximations $|e_t-\varepsilon|\le2^{-t}$,
wait until $e_t>3\cdot2^{-t}$. Then
$\varepsilon/2<e_t-2^{-t}\le\varepsilon$. Taking the least integer $f$ with
$2^{7-f}\le e_t-2^{-t}$ costs at most one extra bit.

All nonzero records give $c_\omega V$ with $c_\omega>0$ and
$\sum_\omega c_\omega^2=1$ by completeness. The two final reflections test
the selector and both work registers, costing $O(n+f)$ each. The three
calls cost only a constant factor. Writing $T$ for the constructed
circuit's worst-branch $T$-count (with $a_{\mathrm{suff}}$ depending only
on $n$ and $\varepsilon$, so
$T_\infty(n,\varepsilon)\le T_{\mathrm{vec}}(n,a_{\mathrm{suff}},\varepsilon)\le\sup_{U\in U(N)}T$),
for every $n\ge1$, $0<\varepsilon\le1/2$, and $U\in U(N)$ we simultaneously obtain

\[
\max\{T,a_{\mathrm{suff}}\}
 =O(N\sqrt{n+2}+N\sqrt L+L),
\]

and in particular $T_\infty(n,\varepsilon)=O(N\sqrt n+N\sqrt L+L)$.

\textbf{Optimality for $L\ge n$.} The isometry estimate holds after tensoring
with any reference identity. Writing $V_0=JU$, the difference
$(V-V_0)YV^\dagger+V_0Y(V-V_0)^\dagger$ has trace norm at most
$2\varepsilon\|Y\|_1$, also after discarding work. Indeed the dual formula
$\|Y\|_1=\sup_{\|Z\|\le1}|\operatorname{tr}(Z^\dagger Y)|$ follows by testing
on singular vectors and matching the two singular bases. Multiplication pulls
back to the test matrix and partial trace tensors it with an identity. Hence
the half-diamond error is at most $\varepsilon$, so $T_{\mathrm{ch}}\le T_{\mathrm{vec}}$
at each width. Proposition~\ref{prop:G1} below gives
$1+T_\infty\ge c_0\max\{N\sqrt L,L\}$ uniformly in width.

We show $T_\infty\ge1$ to absorb the additive one. Take
$U=(\mathrm{T}\mathrm{H}\mathrm{T})\otimes I_{N/2}$ with the first data qubit
in a Bell pair with a reference, all others zero. The target pair is
$(1,\omega,\omega,-i)/2$, $\omega=e^{i\pi/4}$. Each branch without $T$ gates
yields a stabilizer state. Indeed the input on $k$ qubits has $k$ independent
commuting signed Pauli stabilizers, including the Bell generators
$\mathrm{X}\otimes\mathrm{X},\mathrm{Z}\otimes\mathrm{Z}$. Expanding their joint
projector gives trace one. Cliffords conjugate the generators. A commuting
Pauli measurement is deterministic. Otherwise choose one anticommuting
generator, multiply every other anticommuting generator by it, then replace
it by the signed measured Pauli. Independence persists since the new generator
anticommutes with the removed one. Conditional $\mathrm{X}$ implements reset.

Projecting all other qubits onto zero leaves zero or a multiple of norm at most one
of a two-qubit stabilizer state, by including the measured $\mathrm{Z}$ operators as generators
and dropping those factors. A nonidentity diagonal stabilizer limits support
to two strings and overlap to $1/\sqrt2$. Otherwise the four stabilizers give
four different bit translations. Up to common phase the amplitudes are fourth
roots $\zeta_{uv}$ divided by two, with
$\zeta_{00}\zeta_{11}=\pm\zeta_{01}\zeta_{10}$ since a Pauli flipping the
last bit gives ratios differing only by sign. In the overlap, alignment within
both pairs $00,11$ and $01,10$ would force $\zeta_{11}=-i\zeta_{00}$ and
$\zeta_{01}=\zeta_{10}$, impossible. One pair contributes at most $\sqrt2/4$,
so the modulus is at most $(2+\sqrt2)/4<7/8$. Distance at most $1/2$ between
unit vectors requires real overlap at least $7/8$, a contradiction.

Hence $2T_\infty\ge1+T_\infty\ge c_0\max\{N\sqrt L,L\}\ge(c_0/2)(N\sqrt L+L)$,
giving the uniform two-sided bound
$c(N\sqrt L+L)\le T_\infty(n,\varepsilon)\le C(N\sqrt n+N\sqrt L+L)$
with $c=c_0/4$. For $L\ge n$ the upper bound absorbs $N\sqrt n$ into
$N\sqrt L$, yielding the matching order

\[
T_\infty(n,\varepsilon)=\Theta(N\sqrt L+L).
\]

Finally, along any sequence with $n\to\infty$ and $\log_2 L=o(n)$ we have
$L\ge1$ and $L/N=2^{\log_2 L-n}=o(1)$, so taking base-two logarithms of the
two-sided bound gives
$\log_2 T_\infty(n,\varepsilon)/n=1+O\bigl((1+\log_2 n+\log_2 L)/n\bigr)\to1$.
\end{proof}

\section{Segmented Precision Tables, Local Refinement, and the $O(G)$ Tradeoff Bound}
\label{app:E}

\emph{Proof strategy.}---At restricted width $m=n+a$, lookup tables must be streamed in segments rather than decoded in full. Lemma~\ref{lem:E1} provides self-contained two-qubit Gaussian words of length $O(p)$ via quaternion four-square descent, Lemma~\ref{lem:E2} constructs a unified dyadic segmented lookup table with workspace $64A$ and work $16B$, Lemma~\ref{lem:E3} extends actual-zero-block refinement to nested calls sharing logical workspace, and Proposition~\ref{prop:E4} combines local recursive synthesis with block elimination to obtain the all-width $O(G)$ bound.

We refine actual zero blocks first locally, then globally.

\begin{applemma}[{Two-Qubit 13-Instruction Words and Reversible Gaussian Evaluation}]
\label{lem:E1}
Fix $p\in\mathbb Z_{\ge1}$ and $\omega=e^{i\pi/4}$. For each $|z|\le1$, a word of $8p+4$ slots
over thirteen letters and blanks prepares from $|00\rangle$ a unit vector $w$ with

\[
|w_0-z|\le\sqrt2\,2^{-p}.
\]

For a unit vector $v$ on the first two coordinates one can instead achieve
$\|w-v\|\le2\,2^{-p/2}$. Each letter and its inverse act exactly on arbitrary inputs under
read-only program and enable bits with $O(1)$ $T$ gates and at most eight clean scratch
qubits.
\end{applemma}

\begin{proof}
Put $M=2^p$ and truncate both components of $Mz$ toward zero to obtain
$g\in\mathbb Z[i]$. Write $M^2-|g|^2=\sum_{\nu=1}^4 u_\nu^2$. Then

\[
w=M^{-1}(g,u_1+iu_2,u_3+iu_4,0)^{\mathsf T}
\]

has the desired first entry. For the second assertion truncate all four real components of
$Mv$ and use the last two complex coordinates for the four squares. The real part of the inner
product with $v$ is at least $1-2/M$ by Cauchy--Schwarz, giving the asserted distance.

For the four squares, quaternion norm multiplicativity ($\overline{xy}=\bar y\bar x$) reduces
the claim to primes, with $0,1,2$ immediate. Modulo an odd prime $\ell$, the sets of $x^2$ and
$-1-y^2$ intersect since each has size $(\ell+1)/2$. Least absolute representatives give
$0<x^2+y^2+1<\ell^2$ divisible by $\ell$. Minimize $0<h<\ell$ with $|b|^2=h\ell$ for an
integer quaternion $b$. For even $h$, half sums and differences of like-parity pairs halve
$h$. For odd $h>1$ take least absolute residues $r$ modulo $h$. Then $|r|^2=lh\le(h-1)^2$ and
$r\ne0$ since otherwise $h\mid\ell$. As $b\bar r\equiv r\bar r\equiv0\bmod h$, $b\bar r/h$ is
integral of squared length $l\ell$ with $0<l<h$, a contradiction. Thus $h=1$.

Use four single-coordinate phases $-i$, six two-level $\omega\mathrm H$ gates in fixed
coordinate order, and the three swaps of coordinate zero with another. Encode them one-hot,
with the all-zero string blank. Write $w=b/(1+i)^{2p}$ with $b=i^pMw$. At exponent $k>0$,
$\sum_j|b_j|^2=2^k$. Pair the even number of odd-norm entries. Their parity patterns are
$(0,1),(1,0)$, interchanged by $i$. Multiply the second by $i$ if needed to match parities,
then apply

\[
(\omega\mathrm H)^\dagger=\frac1{1+i}
 \begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]

At exponent $k-1$ the numerators are sums and differences divided by $2i$, or unpaired entries
divided by $1+i$, all integral. At exponent zero prepare the sole Gaussian unit by at most one
swap and three phases. Reverse the $2p$ rounds of at most four operations each.

Binary elimination implements invertible affine maps with $\mathrm X$ and $\mathrm{CNOT}$. The
identity

\[
4xyz=x+y+z-(x\oplus y)-(x\oplus z)-(y\oplus z)+(x\oplus y\oplus z)
\]

implements $\mathrm{CCZ}$ with seven $T$ gates by computing and restoring parities, hence also
Toffoli by Hadamard conjugation. For $C=\mathrm S\mathrm H$ and $C_Y=C\mathrm T C^\dagger$,
$C_Y\mathrm ZC_Y^\dagger=(\mathrm Z+\mathrm X)/\sqrt2=\mathrm H$, so conjugating $\mathrm{CZ}$
gives controlled $\mathrm H$. Relabel a pair as $00,01$. Conjoin the unchanged-bit test,
program and enable, apply $\mathrm T$ to this flag and controlled $\mathrm H$ to the varying
bit, then undo the flag and relabeling. A swap uses controlled $\mathrm X$ alone. Single-site
phases test both bits and apply $\mathrm S^\dagger$ to the flag. This needs at most four
controls. In general $r\ge1$ controls need $r-1$ clean ANDs reversed after use, and the empty
test is true. Reverse for adjoints. Between selector Hadamards compute and undo the
conjunction of arm test and outer enable.
\end{proof}

\begin{applemma}[{Unified Segmented Lookup Table at Dyadic Capacity}]
\label{lem:E2}
Let $v\in\mathbb Z_{\ge0}$, $P\in\mathbb Z_{\ge1}$, and let $A\ge v+1$ be a power of two. For
$R_0=2^{2v}$ addresses and $P$ bits per word put $V=R_0P$. One can stream the selected word
coherently, erasing every segment after use, with workspace at most $64A$ and normalized work
at most

\[
16B,\qquad B=\max\{V/A,\sqrt V,P\}.
\]

A slot of Lemma~\ref{lem:E1} may replace each bit. More generally a fixed finite constant-width
alphabet gives $O(B)$ $T$ gates and $O(A)$ space if every controlled letter and inverse
preserves address and program and costs $O(1)$ $T$ gates and $O(1)$ clean scratch.
\end{applemma}

\begin{proof}
Factor $R_0=g\cdot c\cdot d'$ into powers of two. Segment into $r$-slot pieces with
blank padding. Charge per segment

\[
\mathcal W=c+d'+g(1+2v+c+d'r)+r
\]

in units of bounded $T$-count including read, use and erasure.
Decode the middle and low indices into one-hot strings of lengths $c,d'$. Split each tree node
$u$ at bit $x$ into $ux,u\oplus ux$ by one Toffoli and linear gates. A singleton supplies one.
For each high prefix mask the $c$ indicators by its match and form $d'$ candidates by fixed
CNOTs. AND each candidate bit with its low indicator, XOR into the program, then undo
candidates, masks and match. Only the matching triple contributes. Execute the segment and
repeat the lookup to erase it, valid even under entanglement since the address is unchanged.
Both loops are classical.

If $A<2^v$, set $c=d'=A$, $g=R_0/A^2$, $r=1$. Since $1+2v\le2A$, $P\mathcal W\le7V/A$.
Otherwise take

\begin{gather*}
c=2^{\lfloor\log_2\min\{A,R_0,\sqrt V\}\rfloor},\\
 g=1,\qquad d'=R_0/c,\qquad r=c^2/R_0 .
\end{gather*}

Here $2^v\le c\le R_0$, $1\le r\le P$ is integral and $d'r=c$. Either $c<R_0$ or $A,P\ge R_0$,
when $c=r=R_0$ and $d'=1$. In both regimes $d'+r\le c+1$, $v+1\le c$, so $\mathcal W\le6c$
even for $v=0$. Dyadic rounding gives $V/c\le2B$. With $x=c/B\le1$,

\[
\lceil P/r\rceil\mathcal W\le6(c+V/c)
 \le6B\bigl(x+\min\{2,1/x\}\bigr)\le15B .
\]

The maximum on $0<x\le1$ occurs at $1/2$.

Including $v$ row bits and the two-qubit target, workspace is bounded by

\begin{align*}
2(c+d')+2v+c+1&+13(d'r+r)+8+v+2\\
 &\le31A+3v+11\le64A .
\end{align*}

No segment counter is needed. Odd address lengths $j$ pad with one zero to
$v=\lceil j/2\rceil$, doubling the address count.
\end{proof}

\begin{applemma}[{Nested Actual-Zero-Block Refinement}]
\label{lem:E3}
Let $D=2^v$, $U\in U(D)$ and $0<\tau\le1$. Suppose a logical unitary $W_0$ with clean
embedding $J_0$ admits coherent enabling and an adjoint on its full logical space, and

\[
B_{\mathrm{actual}}=J_0^\dagger W_0J_0,\qquad
 \|B_{\mathrm{actual}}-U\|\le1/(64D).
\]

For $p=\lceil\log_2(1/\tau)\rceil+6$, three calls to $W_0$ or its adjoint, a constant number
of segmented table evaluations with $P=8p+4$, and linear-cost routing and reflections give a
logical unitary with the same interface and clean-input error at most $4\sqrt2\,2^{-p}<\tau$.
It adds $v+3$ persistent logical work qubits.
\end{applemma}

\begin{proof}
Store the words of Lemma~\ref{lem:E1} for
$z_{ij}=D(U-B_{\mathrm{actual}})_{ij}$, of modulus at most $1/64$. Given column $j$, create a
uniform row $i$ on $v$ fresh qubits by Walsh--Hadamard gates. Execute the word at $(i,j)$ on
two more qubits, retaining them across all segment boundaries. Swap the registers and apply
Walsh--Hadamard gates to the old column. The zero block $B_1$ has entries $w_0(i,j)/D$ from the
two factors $D^{-1/2}$. Thus

\[
\|B_1-(U-B_{\mathrm{actual}})\|
 \le\|B_1-(U-B_{\mathrm{actual}})\|_F
 \le\sqrt2\,2^{-p}.
\]

Between two Hadamards on a fresh selector apply the two operations on complementary selector
values with disjoint work registers. The resulting $W$ has zero block
$B=(B_{\mathrm{actual}}+B_1)/2$. With $J$ now embedding into all these logical registers,
Lemma~\ref{lem:C1} gives

\begin{align*}
&-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}}WJ
 =WJ(I-4B^\dagger B)+2JB,\\
&\|-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}}WJ-JU\|\\
&\qquad \le8\|B-U/2\|\le4\sqrt2\,2^{-p}.
\end{align*}

Both reflections check the selector and both logical work registers, omitting only exactly
restored scratch. For arms $I,\mathrm X$ on a work bit and target $I$, checking only the
selector would amplify the projection $(I+\mathrm X)/2$ to its negative.

Between the selector Hadamards conjoin the outer enable with each arm's selector test and
uncompute immediately after that arm, before the second $\mathrm H$. Enable both Hadamards,
logical operations, routing, reflections and signs. A controlled swap uses two CNOTs and one
Toffoli. A controlled minus sign uses $\mathrm Z$. Unconditional loads and erasures cancel
when disabled, giving full identity. For adjoints reverse routes, segments and slots and
invert the letters. Prepare fresh measurement resources in logical inverse order, preserving
common positive branch factors by Lemma~\ref{lem:A1}.

Nesting requires compressing the whole shared-work product. Two successive $\mathrm X$ gates
on one work bit have individual zero blocks zero but joint zero block one.
\end{proof}

\begin{appprop}[{Local Block Refinement and the $O(G)$ Upper Bound for All $a\ge0$}]
\label{prop:E4}
For $1\le b\le n$, $D=2^b$, every $b$-qubit unitary admits an enabled implementation of error
less than $2^{-4n-8}$ with local $T$-count, clean space and persistent logical workspace
satisfying

\[
T_c,\ a_c\le C_{\mathrm{loc}}(n+D\sqrt n),\qquad \ell_c\le40(n+1).
\]

Consequently $T_{\mathrm{proj}}\le CG$ for every $a\ge0$ and $T_{\mathrm{vec}}\le CG$ for
every $a\ge1$, for absolute constants.
\end{appprop}

\begin{proof}
\textbf{Local recursion.} Use Appendix~\ref{app:D} with the local approximate $b$-design. For
$b\ge2^{59}$ use Lemma~\ref{lem:D1} with $X=2^{49}$,
$x_i=(25b/83)(33/58)^i$, $J_*=\max\{i:x_i\ge X\}$,
$\ell_i=\lfloor x_i\rfloor$ for $1\le i\le J_*$, and

\begin{gather*}
A_0=\sum_{i=1}^{J_*}\ell_i,\qquad
 \ell_0=\left\lfloor\frac{2(b-A_0)+q}{4}\right\rfloor,\\
 s=A_0+\ell_0,\qquad d=2^{b-s},\qquad r_i=2^{\ell_i}.
\end{gather*}

For $0\le q\le b/2^{20}$ the schedule gives $0.696b\le s\le0.70b$, $A_0\le33b/83$, and
$\ell_{i+1}\ge9\ell_i/16$. Put $S_i=\sum_{j>i}\ell_j$. The $2^{2S_i}$ contractions act on
$b-S_i\ge0.6b$ bits with block side at least $d\ge2^{0.30b}$ and $2^{2S_i}r_i^2\le2^{2b}$.
Thus Proposition~\ref{prop:B3} supplies the common flattening. Lemma~\ref{lem:C2} applies with the least odd
$K_i\ge256\sqrt{r_i}$, undoing the flattening after amplification and dilating only the
leaves.

Write the phase precision of Lemma~\ref{lem:C3} as $8t+20$. The bottom table has $w=3(8t+21)(6d^2-d)$
rows and $r_0^2$ columns. Since $\Delta=2\ell_0-2(b-s)$ satisfies $q-4<\Delta\le q$, both
sides are at least $d^2/16\ge(2^{25}b)^2$. Indeed,

\[
0.6b - 54 \ge 2b/2^{20} \ge 2\lceil\log_2 b\rceil
\]

for $b\ge2^{59}$, by checking the left endpoint of each dyadic interval. This suffices for
Proposition~\ref{prop:A4} at every level. Choosing $(t,q)=(b,\lceil\log_2 b\rceil)$ gives
$q\le b/2^{20}$ and $b\le 2^q<2b$, so $r_0^2=2^\Delta d^2\le 2^q d^2<2bd^2$.
The sum of the two bottom lengths divided by $d\,2^{\ell_0}$ is therefore
$\Theta(b\,2^{-\Delta/2}+2^{\Delta/2})=\Theta(\sqrt b)$.

By Lemma~\ref{lem:D1} the binary endpoint sum grows from $B_0=24(w+r_0^2)$ to
$B_i=O(D\sqrt b\,2^{-S_i})$. There are $C_i=\prod_{j>i}K_j\le2^{0.501S_i}$ visits to level
$i$. Each requires $2K_0$ bottom phases or $M(\ell_i)K_i$ higher phases, at most
$2^{0.506\ell_i}$ since $K_i\le512\sqrt{r_i}$ and $(\ell_i+1)M(\ell_i)\le2^{\ell_i/200}$. This
fits the parent capacity by $(986/1089)(9/16)>0.506$. The top table uses fixed $\mathrm{CZ}$
gates. Elsewhere set $l=\ell_{i+1}$, $u=S_{i+1}$. Batch preparation costs

\[
O(C_i(l+1)M(l)B_{i+1})
 =O(D\sqrt b\,2^{0.506l-0.499u}).
\]

Since $u\ge(9/16)(l+u-\ell_{J_*})$ and $\ell_{J_*}<2X$, the exponent is at most $-l/8+2X$,
summable over distinct $l$. Waiting batches fit in $B_{i+1}$ as $0.506\ell_i\le l$. Outer
prefix decoding costs $O(\sum_i C_i2^{2S_i})=O(b2^{0.995b})$. Leaf processing, routing,
decoding and reflections cost $O(b(b+1)^2d^2\prod_i K_i)$ by the bottom lengths and linear
conjunction cost, where $2(b-s)+0.501s<0.96b$. These bounds cover peak scratch.

Flattening occurs once per visit outside amplification, with at most $42b^2$ factors on at
most $b/4+2$ bits. As $0.501(33/83)+1/2<0.70$, counting at most $2^{b/2+5}$ scalar positions
per factor and $8d^2$ per leaf gives

\[
E_{\mathrm{run}}\le8\,2^{0.96b}+42b^3 2^{0.70b+5}\le2^{4b+4}
\]

using $b^3\le2^{b/2}$. For $b<2^{59}$ direct synthesis uses at most $2D^2$ positions. Thus
$O(b)$ per position fits $O(D\sqrt b)$ in either range, with an absolute constant for the
finite range. Lemma~\ref{lem:C3} gives error $24E_{\mathrm{run}}2^{-8b-20}<1/(64D)$ and at most
$b+1+8b+20=9b+21$ logical work bits.

Each batch fixes the outer address until prefix erasure. Conditional on this address, unused
resources remain tensor factors, so Lemma~\ref{lem:A1} gives input-independent positive branch
multipliers. Prepare resources and load and erase tables unconditionally, enabling scalar
operations, routing, Walsh transforms, reflections and signs. Lemma~\ref{lem:C3}'s unmarked sign
correction ensures full identity when disabled. Reverse calls consume fresh resources.

\textbf{Local correction.} Take $p=4n+14$, $P=32n+116\le148n$ and round $\max\{b+1,D\sqrt P\}$ up
to a power of two $A$. Lemmas~\ref{lem:E2} and~\ref{lem:E3} add $O(n+D\sqrt n)$ $T$ gates and clean qubits,
since $D^2P/A\le D\sqrt P$. The error is at most $4\sqrt2\,2^{-4n-14}<2^{-4n-8}$. This uses
$10b+24\le40(n+1)$ logical work bits at most. Testing up to $n+1$ unchanged bits and undoing
the test costs $O(n)$. Adjoint error is identical since
$W^\dagger J-JU^\dagger=-W^\dagger(WJ-JU)U^\dagger$.
Fix $C_{\mathrm{loc}}\ge2^{14}$ large enough for all local costs.

\textbf{Elimination.} Suppose $a\ge64C_{\mathrm{loc}}(n+1)$. Choose the largest $D=2^b\le N$, $b\ge1$, with
$D\sqrt n\le a/(16C_{\mathrm{loc}})$. The choice $D=2$ is feasible, $a_c\le5a/64<a/8$, and $D<N$ implies
$D>a/(32C_{\mathrm{loc}}\sqrt n)$. Use $h=2N/D$ blocks per side. In each block column combine the pivot row
with each lower row in turn. The stacked block has rank at most $D/2$, so orthonormal
completion gives a $D$-dimensional unitary moving its image into the first half. Earlier
columns vanish on both rows. In the triangular result the first diagonal block is unitary by
column orthogonality, forcing the remaining first row blocks to vanish. Induction gives block
diagonality. Pair the even number of diagonal blocks and undo elimination in at most
$h(h-1)/2+h/2=h^2/2$ calls overall.

Affinely send the selected block indices to $0,1$, test the high $n-b$ bits for zero together
with the external enable, act on the low $b$ bits, and restore the labels. All calls share one
logical workspace without resets. For actual calls $W_i$ and ideal calls $U_i$, telescoping
gives

\begin{multline*}
W_k\cdots W_1J-JU_k\cdots U_1\\
 =\sum_{i=1}^k W_k\cdots W_{i+1}(W_iJ-JU_i)U_{i-1}\cdots U_1 .
\end{multline*}

Ideal prefixes supply clean work and actual suffixes preserve norm. The product's zero block
thus differs from $U$ by at most $h^2 2^{-4n-8}\le1/(256N^2)\le1/(64N)$. Its cost is

\[
T_{\mathrm{coarse,global}}
 =O(Sn/D^2+S\sqrt n/D)=O(N\sqrt n+Sn/a).
\]

Indeed, $D=N$ gives $n+N\sqrt n$, and for $D<N$ the first term is $O(Sn^2/a^2)=O(Sn/a)$.

\textbf{Global correction.} Use Lemma~\ref{lem:E3} at $v=n$ with $p=\lceil L\rceil+6$, $P\le68L$ and the
largest dyadic $A\le a/4096$. Then $A>a/8192$, $A\ge n+1$, and the table costs
$O(SL/a+N\sqrt L+L)$. The selector and both workspaces have at most $44(n+1)$ logical bits.
Reserving these and a reflection tree even in addition to the two circuit budgets gives

\[
a/8+64A+88(n+1)\le a .
\]

Reflections cost $O(n)$ and the error is below $\varepsilon$. Since $m\le2a$, the total is
$O(G)$. For $a<64C_{\mathrm{loc}}(n+1)$ we have $m=O(n)$ and hence $SL/n=\Theta(SL/m)=O(G)$:
for $T_{\mathrm{vec}}$ (with any $n\ge1$ and $1\le a<64C_{\mathrm{loc}}(n+1)$), applying the
unassisted $SU(2N)$ construction of Proposition~\ref{prop:F4} on $n+1\ge2$ wires to
$\operatorname{diag}(U,U^\dagger)\in SU(2N)$ yields $T_{\mathrm{vec}}=O(SL/n)=O(G)$ (and
hence $T_{\mathrm{proj}}\le T_{\mathrm{vec}}=O(G)$ for $a\ge1$); for $T_{\mathrm{proj}}$ at
$a=0$, choosing a special-unitary representative of $U$ and applying Proposition~\ref{prop:F4} for
$n\ge2$, or Proposition~\ref{prop:G2} only for $n=1,a=0$, gives $T_{\mathrm{proj}}=O(SL/n)=O(G)$.
\end{proof}

\section{Sparse Prefix Compression, Paired Conjugation, and Ancilla-Free $\mathrm{SU}(N)$ Synthesis}
\label{app:F}

\emph{Proof strategy.}---When width is severely constrained ($a=O(\sqrt{NL})$ or $a=0$), even a single extra ancilla per reflection becomes unaffordable. Lemma~\ref{lem:F1} constructs dirty-prefix sparse evaluation via four-map linear hashing and three-cycle commutators that restore all borrowed bits exactly. Lemma~\ref{lem:F2} introduces unbiased tree rounding of orthogonal reflection batches, Lemma~\ref{lem:F3} removes ancilla overhead by pairing consecutive reflections with data-only conjugation, and Proposition~\ref{prop:F4} completes the $O(H)$ bound together with elementary, measurement-free, zero-ancilla $SU(N)$ synthesis at optimal cost $O(SL/n)$ for all $n\ge 2$.

\begin{applemma}[{Four-Map Linear Hashing, Three-Cycle Commutators, and Dirty-Prefix Sparse Evaluation}]
\label{lem:F1}
Let $j\ge0$, $4\le k\le7$, $j+k\le n$, and $M=2^j$. A fixed alphabet on $k$ bits with support
at most four points per letter gives phase-sensitive $2^{-q}$-nets of unit vectors by words of
length $O(q+1)$ for integers $q\ge1$. At each $j$-bit prefix $v$ prescribe a word of length at
most $C(P+s_v)$, where $C,P$ are positive integers, $s_v$ are nonnegative integers and

\[
\#\{v:s_v>s\}\le M\,16^{-s}\qquad(s\in\mathbb Z_{\ge0}).
\]

For fixed $C$ the direct sum of the words and its inverse each have measurement-free cost

\[
\begin{cases}
 O(MP/(j+1)) &\text{without ancillas},\\
 O(MP/a+\sqrt{MP}+P) &\text{if }a\ge C_3(n+1)
 \end{cases}
\]

for an absolute $C_3\ge1$. Both implementations restore the prefix and all borrowed or
temporary bits exactly.
\end{applemma}

\begin{proof}
\textbf{Local operations.} With one borrowed bit of arbitrary initial value, an
$r$-controlled flip costs $O((r+1)^2)$. For $r\le2$ use elementary gates. Otherwise toggle the
borrowed bit on the first $u=\lceil(r+1)/2\rceil$ controls, then toggle the target on that bit
and the remaining controls. Repeat both steps. The borrowed value cancels by XOR. Subcalls
borrow the idle target and a first-group control respectively. Measured by controls minus one,
their sizes halve with rounding, giving four branches per level of depth
$\lceil\log_2(r-1)\rceil$. These permutation identities allow entangled inputs.

A basic operation flips one local bit on predicate $f(v)$ and $k-2$ local bit tests. With one
bit free this is a double transposition. Each letter below and its inverse take $O(1)$ basic
operations and $O(1)$ further $T$ gates.

\begin{itemize}
  \item For $A=(0\ 1)(2\ 3)$ and $B=(0\ 4)(8\ 12)$, $(AB)^2=(0\ 1\ 4)$, with the right factor acting
  first. Both are basic operations. Affine relabeling realizes any three-cycle since the two
  differences from the first point are linearly independent.
  \item Write $D_{xy}(h)$ for phases $\omega^h,\omega^{-h}$ on $x,y$ for $h\in\mathbb Z/8$. Choose
  $z$ distinct and apply $\mathrm T^h$ on an affine bit taking values $0,1,0$ on $x,y,z$,
  undoing the change of basis. Call this operation $F_0$. For the conditional cycle
  $\pi=(x\ y\ z)$ the product $\pi^{-1}F_0\pi F_0^{-1}$ gives the desired conditional phases.
  \item For disjoint ordered pairs $(x,y),(x',y')$ with $x\oplus y=x'\oplus y'$, relabel them as
  parallel edges directed from zero to one along one bit. Conjugating $D_{yy'}(4)$ by $C_Y$ of
  Lemma~\ref{lem:E1} on this bit gives simultaneous Hadamards.
\end{itemize}

Write $R_v=I-2vv^\dagger$ for a unit vector $v$. On four points containing a two-point
direction $v$, Lemma~\ref{lem:E1} gives $w$ with $\|w-v\|\le3\,2^{-p/2}$. Protect a point $z$ outside
these four. Compensate each single phase outside these five points and each Hadamard on a
parallel edge missing them. Of $2^{k-1}\ge8$ edges at most five are forbidden. Each pair uses
at most four letters in total: at most one for parity adjustment, two compensated $\omega^{-1}$
phases, and a double Hadamard. Since each of the $2p$ rounds has at most two pairs, the reduction
$Q$ uses at most $16p$ letters, fixes $e_z$, and takes $w$ to a multiple of $e_x$. Thus
$Q^\dagger D_{xz}(4)Q=R_wR_{e_z}$ costs at most $32p+1$ letters.

In a spectral basis every two-level special unitary has the form

\[
\operatorname{diag}(e^{it},e^{-it})=R_{v(t)}R_{v(0)},\qquad
 v(t)=(e_1+e^{-it}e_2)/\sqrt2 .
\]

Transform the directions back to the original plane and use the same four points and $z$
twice. The extra reflections cancel. Since $\|R_v-R_w\|\le4\|v-w\|$, the error is at most
$24\,2^{-p/2}$. Reduce any unit column in dimension $d=2^k$ to $e_0$ by $d-1$ eliminations. On
entries $x,y$ use

\[
(|x|^2+|y|^2)^{-1/2}
 \begin{pmatrix}\bar x&\bar y\\-y&x\end{pmatrix},
\]

skipping double zeros. Invert these steps and take $p=2(q+12)$. Since $24(d-1)<2^{12}$, the
error is below $2^{-q}$ and the length at most $2(d-1)(32p+1)\le2^{19}(q+1)$.

\textbf{Dense predicates without ancillas.} One basic operation costs $O(D_0(j))$,
$D_0(j)=2^j/(j+1)$. For $j<128$ enumerate matches borrowing the free bit, a bounded cost.
Otherwise put

\[
l=\lfloor j/8\rfloor,\quad h=j-l,\quad r=\lfloor\log_2 l\rfloor,\quad B=2^r .
\]

Split the address into $h$ high bits, $r$ bits $u$, and $l-r$ bits $y$. Translate each high
prefix in turn to zero. Let $A$ toggle the free bit $b'$ on the conjunction $c$ of prefix zero
and the local tests, borrowing the target $t$. We need $D$ adding $b'\widetilde f$ to $t$ for
an address function correct on prefix zero.

Use the prefix as workspace. Traverse a binary tree for $u$ depth first, toggling a root bit
by one and each child path bit by the parent AND the matching literal. At a leaf XOR the path
bit into its own bucket. Reverse each path update on return. Traverse $y$ similarly, and at
each row XOR the buckets with table entry one into a parity bit. Toggle $t$ controlled by
parity, row path bit and $b'$, then undo the parity XOR. Reverse the bucket preparation after
the row traversal. This uses $B+2(l+1)+4\le3l+6\le h$ positions including a borrowed bit. With
zero workspace the buckets are one-hot and exactly one row contributes. With arbitrary initial
contents, each path update is undone with unchanged controls, every parity update is undone
with the same buckets, and the inverse traversal restores the original bucket contents. Paths
and buckets are independent of $t,b'$. Thus even several spurious row matches give one XOR
function multiplied by $b'$.

The sequence $A,D,A,D$ in time order restores $b'$ and adds
$(b'\oplus c)\widetilde f\oplus b'\widetilde f=c\widetilde f$ to $t$. Undo the translation.
Every prefix is restored exactly with no residual phase. Charging tree edges and using free
CNOTs for bucket parities gives

\[
O\bigl(2^h((j+1)^2+B+2^l/B)\bigr)=O(D_0(j)),
\]

since $l/2<B\le l$, $j+1\le8(l+1)$ and $(l+1)^3/2^l$ is bounded.

\textbf{Sparse predicates.} For $a\ge C_3(n+1)$ choose the largest dyadic $A\le a/K$ in Lemma~\ref{lem:E2}.
Fix $K$ large enough for the table, padding and four flags, then $C_3$ large enough for
$A\ge\lceil j/2\rceil+1$. Taking $P=1$ gives dense cost $O(D_a(j))$, $D_a(j)=2^j/a+2^{j/2}$.

Suppose the true set has weight $0<w\le M\,16^{-s}$, $s\ge1$, so $4s\le j$. Choose four
independent uniform full-rank binary linear maps to $j-2s$ bits. A nonzero difference belongs
to a given kernel with probability
$(2^{2s}-1)/(2^j-1)\le2^{2s-j}$ by change-of-basis invariance. Test membership in the image of
the true set under each map. All true points pass. By a union bound within each test and
independence across tests, a false point passes all four with probability at most

\[
(w\,2^{2s-j})^4\le2^{-8s}\le16^{-(s+1)}.
\]

Some four maps therefore leave a residual under XOR of weight at most $M\,16^{-(s+1)}$. Complete
each map to an invertible basis, query its first $j-2s$ bits and reverse the basis change.

For five distinct points, let $\alpha=(u\ v\ w)$ and $\beta=(u\ x\ y)$ be controlled by two
predicates. Their commutator $\alpha\beta\alpha^{-1}\beta^{-1}$ is $(u\ v\ x)$ when both hold
and the identity otherwise. Nest two levels to control any three-cycle on the fourfold
intersection. Use
$(x\ y)(z\ t)=(x\ z\ y)(x\ z\ t)$.
Without ancillas each commutator leaf uses the dense construction on the projected bits. With
ancillas each leaf can use the $P=1$ lookup of Lemma~\ref{lem:E2}, restoring address and scratch before
the next leaf. Alternatively XOR the four image predicates into four clean flags, apply the
double transposition on their conjunction and uncompute all four flags. Either assisted method
costs $O(D_a(j-2s))$.

Repeat on XOR residuals at successive scales using the same involutory double transposition.
Beyond $\lfloor j/4\rfloor$ the residual weight is zero. Align the padded words. Use dense
queries by type per slot for the first $CP$ slots without ancillas, or stream them by Lemma~\ref{lem:E2} with ancillas. Tail group $s\ge0$ has $C$ slots active only where $s_v>s$. Charge group
zero densely. Each correction scale $t\ge1$ occurs in at most $t$ groups, so for either dense
cost function $D_{\mathrm{tab}}$ the tail costs

\[
O\left(D_{\mathrm{tab}}(j)+
 \sum_{t=1}^{\lfloor j/4\rfloor}tD_{\mathrm{tab}}(j-2t)\right)
 =O(D_{\mathrm{tab}}(j)).
\]

Indeed the ratios are at most $2\cdot4^{-t}$ without ancillas and $2^{-t}$ with them. Here
$j-2t\ge j/2$, so the initial costs absorb the tails. Reverse the entire padded time axis and
invert each letter for the adjoint, preserving every support bound.
\end{proof}

\begin{applemma}[{Unbiased Tree Rounding and Orthogonal Batch Reflections}]
\label{lem:F2}
Let $n\ge4$, $D_*=2^{11}$, $0<\xi\le1/(16D_*)$, and $P_*=\lceil\log_2(1/\xi)\rceil$. For any
orthonormal columns $U_0=[u_1,\ldots,u_k]$ in $\mathbb C^N$ there are preparable unit columns
$w_i$ such that

\[
\left\|R_{w_1}\cdots R_{w_k}-(I-2U_0U_0^\dagger)\right\|\le108D_*\xi .
\]

Each preparation costs $O(NP_*/n)$ without ancillas or
$O(NP_*/a+\sqrt{NP_*}+n(P_*+n+1))$ for $a\ge C_3(n+1)$.
\end{applemma}

\begin{proof}
\textbf{Rounding a column.} Use $4+(n\bmod4)$ bits first, then blocks of four. At an
internal level with $j$ prefix bits and next dimension $d_j$, set $M=2^j$ and

\[
a_j=d_j M/N,\qquad b_j=\sum_{i\ge j\ \mathrm{internal}}a_i^2,\qquad b_n=0.
\]

Reading backwards, $a_j$ starts at one and shrinks at least sixteenfold. Thus
$\sum a_j\le16/15$ and $1\le b_j\le256/255$ internally. For a unit column $u$ and its subtree
$u[v]$ at prefix $v$, set $m_v=\sqrt{\|u[v]\|^2+\xi^2 b_j/M}$ internally and $m_v=u_v$ at
leaves. The root $\gamma=\sqrt{1+\xi^2 b_0}\le1+\xi^2$ is common to all columns. For children
$c$ put

\[
q_v=(m_c/m_v)_c,\qquad
 \tau_v^2=1-\|q_v\|^2=\frac{\xi^2 a_j^2}{M m_v^2}>0 .
\]

Indeed the children's added squared masses sum to $\xi^2(b_j-a_j^2)/M$.

In these dimensions, for $\|q\|^2=1-\tau^2$, $0<\tau\le1$, the points within $2\tau$ of $q$ in
any finite $\tau^2/8$-net of the sphere have $q$ in their convex hull. In real coordinates
take any unit direction $b'$ and $c=q+\tau^2 b'/4$. Then $7\tau^2/16\le1-\|c\|^2\le3\tau^2/2$.
Extend $c$ to the sphere along a unit vector orthogonal to both $c,b'$ and take a nearest net
point. Its projection along $b'$ exceeds that of $q$ by at least $\tau^2/8$ and its distance
to $q$ is at most $\tau^2/4+\sqrt{3/2}\tau+\tau^2/8<2\tau$. If the convex hull missed $q$, the
direction from its closest point toward $q$ would contradict this property.

Independently sample such net points $y_v$ with means $q_v$. Prepare $y_v$ on the next block
given $v$. The unit output $w$ has path products as coordinates, so $\mathbb E w=u/\gamma$ by
telescoping. Put

\[
s_v=\max\{0,\lceil\tfrac12\log_2(\sqrt M m_v/2)\rceil\}.
\]

Since $\sum_{|v|=j}m_v^2<2$ and $s_v>s$ implies $Mm_v^2>4\cdot16^s$, Lemma~\ref{lem:F1} applies. Indeed
$\log_2(1/\tau_v)\le P_*+n-j+1+2s_v$, so the net exponent $\lceil\log_2(8/\tau_v^2)\rceil$
requires length $O(P_j+s_v)$ with

\[
P_j=P_*+n-j+1 .
\]

Apply Lemma~\ref{lem:F1} with $P=P_j$ in the segmented lookup of Lemma~\ref{lem:E2}. Summability of
$(r+2)2^{-r/2}$ for $r=n-j$ gives $\sum 2^jP_j=O(NP_*)$ and
$\sum\sqrt{2^jP_j}=O(\sqrt{NP_*})$. Also $\sum P_j=O(n(P_*+n+1))$. Without ancillas extract
$2/n$ for $j\ge n/2$ and bound earlier costs by $O(2^{n/2}(P_*+n+1))=O(NP_*/n)$ for every
sample.

\textbf{Directional concentration.} For the actual prefix amplitude $A_v$, $|A_v|\le5m_v$ at every
internal node. The root ratio is at most one, and an internal child has
$m_c\ge\xi/\sqrt{d_jM}$, so

\[
|A_c|/m_c\le(|A_v|/m_v)(1+2\sqrt{128}\,a_j).
\]

Excluding the last level, the product is at most $\exp(2\sqrt{128}/15)<5$. Reveal nodes parent
first. For fixed $z$, the change in conditional expectation of $\Re z^\dagger w$ at $v$ pairs
$z[v]$ with $A_v(y_v-q_v)$ propagated through the mean descendant maps. Their columns are
$u[c]/m_c$ at internal children and coordinate vectors at leaves, of disjoint support and norm
at most one. Thus the centered increment is bounded in modulus by $10\xi a_j\|z[v]\|/\sqrt M$.
The squared bounds sum to at most
$100\xi^2\|z\|^2\sum_j d_j a_j/N\le2^{14}\xi^2\|z\|^2/N$.
For centered increments bounded by $r$, convexity and power series bound the exponential
moment by $\cosh(\lambda r)\le e^{\lambda^2r^2/2}$. Conditioning successively gives, for
$e=w-u/\gamma$,

\[
\mathbb E\exp(\lambda\Re z^\dagger e)
 \le\exp\bigl(\lambda^2 2^{14}\xi^2\|z\|^2/(2N)\bigr).
\]

\textbf{Simultaneous control.} Round columns independently, writing $W_0=U_0/\gamma+E$. Let
$\mathcal T$ retain the strictly upper triangular part. Test each matrix below by
$\Re x^\dagger B y$ for fixed unit vectors. Successive conditioning gives the same moment
bound with $\|z\|$ replaced by $r$ if each direction depends only on earlier columns and the
squared norms sum to at most $r^2$.

\begin{enumerate}
  \item For $E$ take directions $\bar y_i x$, giving $r=1$.
  \item For $B_1=\mathcal T(E^\dagger U_0)$ take $\bar x_i\sum_{j>i}u_j y_j$, using invariance of
   real parts under conjugation. Orthogonality gives $r=1$.
  \item For $B_2=\mathcal T(W_0^\dagger E)$ suppress column $j$ if $\|[w_i]_{i<j}\|>2$. The
   direction is zero or $\bar y_j\sum_{i<j}w_i x_i$, fixed conditionally on the past, giving
   $r=2$.
\end{enumerate}

A maximal $1/4$-separated set is a $1/4$-net of size at most $9^{2N}$ by packing radius-$1/8$
balls in a radius-$9/8$ ball. Approximating maximizing vectors of positive real pairing loses
at most $\|B\|/2$. The exponential Markov inequality at $rD_*\xi/2$ gives

\[
\Pr(\|B\|>rD_*\xi)\le9^{4N}e^{-D_*^2N/(8\cdot2^{14})}=9^{4N}e^{-32N}.
\]

The three failure probabilities sum to less than one. On joint success $\|W_0\|\le1+D_*\xi<2$,
so suppression never occurs. Consequently

\begin{gather*}
H_0=\mathcal T(W_0^\dagger W_0)=B_1/\gamma+B_2,\\
 \|H_0\|\le3D_*\xi,\qquad \|W_0-U_0\|\le2D_*\xi .
\end{gather*}

For arbitrary unit columns, expanding in increasing indices from left to right gives the exact
identity

\begin{align*}
R_{w_1}\cdots R_{w_k}
 &=I+\sum_{l=0}^{k-1}(-2)^{l+1}W_0H_0^lW_0^\dagger\\
 &=I-2W_0(I+2H_0)^{-1}W_0^\dagger .
\end{align*}

Each chain of $l+1$ projections contributes its $l$ consecutive inner products, and $H_0^k=0$.
As $2\|H_0\|\le3/8$, the inverse differs from $I$ by at most
$2\|H_0\|/(1-2\|H_0\|)\le4\|H_0\|$. The product error is therefore at most
$2(16\|H_0\|+3\|W_0-U_0\|)\le108D_*\xi$. The empty batch gives identity.
\end{proof}

\begin{applemma}[{Paired Data-Only Conjugation and Small-Ancilla $O(H)$ Synthesis}]
\label{lem:F3}
For $n\ge4$, each rounded reflection in an even product costs two preparations plus
$O((n+1)^3(P_*+n+1))$. Thus $SU(N)$ synthesis costs $O(SL/n)$ $T$ gates without ancillas or
$O(H)$ for $a\ge C_3(n+1)$ and $L\le n$, without measurements.
\end{applemma}

\begin{proof}
Choose eigenangles $\theta_i$ summing to zero by adjusting the last by full turns.
Place opposite angles $\pm t_i$ on adjacent eigenvectors $i,i+1$, $t_i=\sum_{j\le i}\theta_j$.
Differences recover the target. Edges of each parity are disjoint, so collect their left and
right reflections from Lemma~\ref{lem:F1} separately. In the data basis this gives four orthogonal
batches totaling $2(N-1)$ reflections. With $\xi=2^{-24}\varepsilon$ Lemma~\ref{lem:F2} bounds their
total error by $432D_*\xi<\varepsilon/8$. Fix all choices offline.

Write $w_i=V_i e_0$ and $S_0=R_{e_0}$ on the data. Pair consecutive reflections, even across
batch boundaries. Each pair equals

\[
V_i(S_0V_i^\dagger S_0)(S_0V_{i+1}S_0)V_{i+1}^\dagger .
\]

The middle signs cancel. Use
$\widehat S=S_0\otimes I_{\mathrm{program,scratch}}$ on data alone, leaving padding untouched.
An all-wire test would miss zero data whenever the loaded program is nonzero.

A segment load $L_0$ preserves data labels and commutes with $\widehat S$. Split each slot by
letter type. For the complete controlled letters $Q_1,\ldots,Q_r$ we have

\[
\widehat S L_0^\dagger Q_r\cdots Q_1 L_0\widehat S
 =L_0^\dagger(\widehat S Q_r\widehat S)\cdots
   (\widehat S Q_1\widehat S)L_0 .
\]

Per slot and type choose a nonzero local point outside the letter's support of at most four
points. Extend it to a data string $z\ne0$. Here $Q_i$ denotes the logical controlled letter
for arbitrary program values, extended by identity on temporary scratch; the implemented
identity is needed only on the subspace where temporary scratch is initialized and restored.
The logical letter and inverse fix $|z\rangle\otimes\mathcal H_{\mathrm{aux}}$ pointwise. Hence with
$\widehat R_z=R_{e_z}\otimes I_{\mathrm{program,scratch}}$,

\[
\widehat S Q_i\widehat S=(\widehat S\widehat R_z)Q_i(\widehat S\widehat R_z).
\]

Insert signs outside each complete controlled letter, with sparse correction and flag
restoration inside. To implement both signs together, map $0,z$ affinely to labels differing
in one bit. Impose a phase $-1$ on the common pattern of the other bits by Hadamard
conjugation of a controlled flip, borrowing the differing bit. Lemma~\ref{lem:F1} bounds the cost by
$O((n+1)^2)$.

Since $s_v\le\lfloor j/4\rfloor+1$, each of $O(n)$ levels has $O(P_*+n+1)$ slots of bounded
type count. This proves the overhead bound. With $P_*=\lceil L+24\rceil$, any fixed polynomial
in $n$ times $P_*$ is $O(NP_*/n)$ and, for $L\le n$, $O(\sqrt{NP_*})$. Multiplying by $O(N)$
columns gives the claims since $m=O(a)$ with assistance. For a one-qubit dilation take
$a\ge2C_3(n+1)$. Then $C_3\ge1$ ensures $a-1\ge C_3(n+2)$.
\end{proof}

\begin{appprop}[{Ancilla-Free Measurement-Free $\mathrm{SU}(N)$ Synthesis for $n\ge2$}]
\label{prop:F4}
For every $n\ge2$ and $U\in SU(N)$ there is an ancilla-free measurement-free circuit of
operator error at most $\varepsilon$ with $O(4^nL/n)$ $T$ gates. For all $n\ge1$,

\[
T_{\mathrm{proj}}=O(H)\quad(a\ge0),\qquad
 T_{\mathrm{vec}}=O(H)\quad(a\ge1).
\]
\end{appprop}

\begin{proof}
Lemma~\ref{lem:F3} gives the first claim for $n\ge4$. For $n=2,3$ relabel $\mathrm{CZ}$ or
$\mathrm{CCZ}$ for a single-site sign and conjugate it by $C_Y$ along an edge for a two-level
Hadamard. On two bits $2xy=x+y-(x\oplus y)$ implements a single-site $i$, and an affine
$\mathrm T^\dagger$ gives $\omega^{-1}$ on any pair. On three bits relabeled Toffolis give
arbitrary transpositions, hence cycles and phase differences with compensation outside four
points. Gaussian reduction followed by conjugation of a sign thus approximates any two-point
reflection. Perform the eliminations of Lemma~\ref{lem:F1} on the ideal matrix, where earlier columns stay fixed,
each finished pivot is positive (hence one), and determinant fixes the last entry to one;
approximate the resulting two-level factors and telescope. For $K=N(N-1)/2$ pairs choose
$p=2\lceil\log_2(48K/\varepsilon)\rceil$. The accumulated error is at most
$24K2^{-p/2}\le\varepsilon/2$ at cost $O(L)$.

Choose a special-unitary representative for projective synthesis, invoking Proposition~\ref{prop:G2} only
for $n=1,a=0$. For $n=1,a\ge1$, apply the unassisted two-wire case above to
$\operatorname{diag}(U,U^\dagger)\in SU(4)$ and use $T_{\mathrm{proj}}\le T_{\mathrm{vec}}$.
In general, to retain phase restrict an approximation of
$\operatorname{diag}(U,U^\dagger)\in SU(2N)$ to the first half. Take
$C_3\ge32C_{\mathrm{loc}}$. For $a<2C_3(n+1)$ the unassisted bounds give $O(SL/n)=O(SL/m)$. For $a\ge2C_3(n+1)$ and $L\le n$
apply Lemma~\ref{lem:F3} with unchanged width and at most doubled dimension, using direct synthesis
below dimension $16$. At these budgets for $L>n$ the argument of Proposition~\ref{prop:E4} suffices
since $G\le2F\le2H$.
\end{proof}

\section{Universal All-Width Lower Bounds, Single-Qubit Endpoint, and Phase Obstruction}
\label{app:G}

\emph{Proof strategy.}---Proposition~\ref{prop:G1} proves the universal adaptive channel lower bound by reducing diamond-norm error to Choi-state branch fidelity, bounding Haar column coverage, eliminating arbitrary numbers of free Pauli measurements and resets via containing stabilizer codes and Bell-port magic-state tensors, and establishing a $\mathbb{Q}(\sqrt{2})$ algebraic coordinate floor. Proposition~\ref{prop:G2} resolves the sole single-qubit ancilla-free endpoint $(n,a)=(1,0)$ via Theorem~1 of Bourgain and Gamburd~\cite{BourgainGamburd2012} and commutator phase cancellation, and Proposition~\ref{prop:G3} isolates the exact zero-ancilla global-phase threshold $d_n$ and margin scaling from rank loss and generator determinant groups.

\begin{appprop}[{Universal Adaptive Channel Lower Bound $1+T_{\mathrm{ch}}\ge c_0F$}]
\label{prop:G1}
For all $n\ge1$, $a\ge0$, $0<\varepsilon\le1/2$ the stated inequality holds with an absolute
$c_0>0$.
\end{appprop}

\begin{proof}
Let $t$ bound the worst branch $T$-count for every target. Use a normalized maximally
entangled input, refining all discards by computational-basis measurements. The projector onto
$u=\operatorname{vec}(U)/\sqrt N$ succeeds with probability at least $1-\varepsilon$ by the
channel criterion. Thus some normalized branch $v$ satisfies

\[
|\langle v,u\rangle|^2\ge1-\varepsilon,\qquad
 \min_{|z|=1}\|u-zv\|\le\sqrt{2\varepsilon}.
\]

\textbf{Volume per ray.} Reshape $v$ into columns $\rho_jv_j$, with $\rho_j\ge0$, $\sum\rho_j^2=1$
and unit $v_j$, choosing arbitrary directions for zero columns. Cauchy--Schwarz gives
$\sum_j(1-|v_j^\dagger U_j|^2)\le N\varepsilon$ for the columns $U_j$. At least
$h=\lceil N/4\rceil$ summands are at most $4\varepsilon/3$. For each fixed selection generate
these columns first under Haar measure. After $j$ draws the next is uniform in complex
dimension $d=N-j\ge2$. Projecting the axis can only shorten it, so Lemma~\ref{lem:B1} bounds success by
$(4\varepsilon/3)^{d-1}$. Thus the covered measure is at most

\[
2^N(4\varepsilon/3)^{\sum_{j=0}^{h-1}(N-j-1)}
 \le 2^{N-3SL/32}.
\]

For $N\ge4$ each exponent summand is at least $3N/4$, and for $N=2$ the sum is one. Also
$\log_2(4/3)<1/2$. Hence covering requires $2^{\Omega(SL)}$ rays as $SL$ grows.

\textbf{Counting at fixed width.} Including the reference, pad to $d=m+n\le2m$ qubits. For $r$
independent commuting signed Hermitian Paulis the code projector $2^{-r}\prod_i(I+P_i)$ has
trace $2^{d-r}$ since only identity contributes. Track a containing code of dimension $2^s$,
initially one by paired $\mathrm X\mathrm X,\mathrm Z\mathrm Z$ and individual $\mathrm Z$
stabilizers. Cliffords preserve $s$. Each $\mathrm T$ or inverse is a Pauli rotation up to
phase. Keeping stabilizers commuting with its axis loses at most one constraint since
commutation imposes one binary equation.

Absorb a measurement outcome into the sign of its Pauli $P$. If a stabilizer $D$ anticommutes
with $P$, on the code $I+P=I+PD$. The operator $(I+PD)/\sqrt2$ is Clifford since
$(PD)^\dagger=-PD$, $(PD)^2=-I$, and conjugation fixes commuting Paulis and multiplies
anticommuting ones by $PD$. Otherwise a nonzero projection is trivial or adds an independent
constraint, decreasing $s$ by one. Since $s$ starts at zero and stays nonnegative, at most $t$
genuine projections remain. Reset is measurement and conditional flipping. Fixing any feedback
history and commuting Cliffords to the input end leaves a stabilizer state followed by at most
$2t$ signed Pauli rotations or projections of fixed types. Counting generator lists and Pauli
choices gives at most $(2\cdot4^d)^d 2^{O(dt)}=2^{O(m^2+mt)}$ rays.

\textbf{Eliminating width.} Inject $(|0\rangle+\omega|1\rangle)/\sqrt2$ by a CNOT from data to
resource and measure the resource in the $\mathrm Z$ basis. Outcome zero gives
$\mathrm T/\sqrt2$, and outcome one followed by $\mathrm S$ gives $\omega\mathrm T/\sqrt2$.
Appending $\mathrm S^\dagger$ gives the inverse up to scalar. On a fixed branch replace its
$t'\le t$ resources by Bell halves, leaving the other halves as ports. Contracting with the
transposed resource vectors recovers the original ray by Bell expansion, hence the tensor is
nonzero. It is a stabilizer state up to scale by the preceding argument with $s=0$. Delete each final discarded bit projected in the computational basis (including the spent
injection halves kept separately) by taking its signed $\mathrm Z$ as a generator (membership
follows by Pauli orthogonality in the projector expansion) and multiplying it out of all other
generators. Only $2n+t'$ bits remain. The ray count is at most

\[
(t+1)(2\cdot4^{2n+t})^{2n+t}=2^{O((2n+t)^2)} .
\]

Comparing counts gives $t=\Omega(N\sqrt L)$ since $n/(N\sqrt L)\to0$ as $SL\to\infty$. Also
$m^2+mt\ge c'SL$ for an absolute $c'>0$. If $m^2\le c'SL/2$ this gives $t\ge c'SL/(2m)$, and
otherwise $SL/m=O(N\sqrt L)$.

\textbf{Algebraic precision.} The stabilizer projector is the group average. A nonzero off-diagonal
entry therefore connects its two basis strings by a stabilizer, so any two nonzero amplitudes
differ by a fourth root of unity. After removing a common scalar each contracted coordinate is
a sum of at most $2^t$ eighth roots, and the vector norm is at most $N2^t$. A nonzero
coordinate has a nonzero real or imaginary part $(x+y\sqrt2)/2$ with integers
$|x|,|y|\le2^{t+1}$. Its norm $(x^2-2y^2)/4$ in $\mathbb Q(\sqrt2)$ has modulus at least $1/4$
and its conjugate modulus is below $3\cdot2^t$. Every nonzero normalized coordinate thus has
modulus at least $1/(12N4^t)$.

For $L\ge N^2$ and $L\ge10(n+1)$ use a real rotation in the first two coordinates with sine
$4\sqrt{N\varepsilon}<1$. A Choi coordinate has modulus $4\sqrt\varepsilon$, forcing the good
branch's coordinate to be nonzero and at most $6\sqrt\varepsilon$. Hence

\[
t\ge L/4-n/2-(\log_2 72)/2 .
\]

This yields $\Omega(L)$ for growing $L$ in this range. Elsewhere $L=O(N\sqrt L)$ since either
$L<N^2$ or $L<10(n+1)$. The worst case dominates all three estimates, and the additive one
covers bounded $SL$.
\end{proof}

\begin{appprop}[{Single-Qubit Ancilla-Free Synthesis via Bourgain--Gamburd and Commutators}]
\label{prop:G2}
Every $U\in SU(2)$ admits a measurement-free one-qubit approximation of determinant exactly
one and operator error at most $\varepsilon$ using $O(L)$ $T$ gates.
\end{appprop}

\begin{proof}
We use the $d=2$ case of Theorem~1 of Bourgain and Gamburd~\cite{BourgainGamburd2012} (\emph{J. Eur. Math. Soc.} \textbf{14}(5), 2012, pp.~1455--1511): for a finite symmetric
set of matrices in $SU(2)$ with algebraic entries generating a Zariski-dense subgroup of
$SL_2(\mathbb C)$, the uniform left translation average on mean-zero Haar $L^2(SU(2))$ has
spectral supremum below one. Averaging this self-adjoint contraction with identity gives norm
$\rho<1$ there.

Take $A=e^{-i\pi/8}\mathrm T$, $B=\mathrm H A\mathrm H$ and their inverses, all algebraic of
determinant one. With $c=\cos(\pi/8)$, $s=\sin(\pi/8)$,

\[
AB=c^2I-i(cs\,\mathrm X+s^2\mathrm Y+cs\,\mathrm Z).
\]

Its trace $1+1/\sqrt2$ has quadratic norm $1/2$, excluding algebraic integrality. Finite order
would give a sum of roots of unity, an algebraic integer. Thus its eigenangle is irrational in
units of $\pi$ and its powers are dense in the axis circle. Indeed pigeonholing multiples
modulo $2\pi$ gives arbitrarily small positive steps whose multiples cover the circle to that
resolution. Conjugation by $A$ rotates the axis $(cs,s^2,cs)$ about $\mathrm Z$ by $\pi/4$,
giving a nonparallel axis. Conjugating the second circle by a quarter turn about the first
gives a third axis outside their plane. These rotations follow from the Pauli multiplication
rules. The product of the three circle maps has full rank at zero by independence of the axes.
The inverse function theorem places a neighborhood of identity in the closure, which therefore
equals the connected group $SU(2)$; since $SU(2)$ is Zariski-dense in $SL_2(\mathbb C)$ (its
real Lie algebra spans $\mathfrak{sl}_2(\mathbb C)$ over $\mathbb C$), topological density of
$\langle A,B\rangle$ in $SU(2)$ implies Zariski density in $SL_2(\mathbb C)$, verifying the
hypothesis of Theorem~1 of Bourgain and Gamburd~\cite{BourgainGamburd2012}.

The first column identifies $SU(2)$ with $S^3$. The second column is
$(-\bar y,\bar x)^{\mathsf T}$ for first column $(x,y)^{\mathsf T}$, so operator distance is
chord distance and normalized area is Haar. Balls of radius $\tau/3$, $0<\tau\le1$, have mass
$\mu\ge c'\tau^3$ by the chart $(\sqrt{1-|r|^2},r)$ for $r\in\mathbb R^3$ with
$|r|\le\tau/6$. Pair the indicators of
such balls at identity and target after $k$ lazy averaging steps. The centered indicators have
squared norm $\mu(1-\mu)$, so the pairing is at least $\mu^2-\rho^k\mu$, positive for some
$k=O(1+\log_2(1/\tau))$. A word thus moves a point of the first ball into the second and
approximates the target within $2\tau/3$. Physical letters
$\mathrm T,\mathrm H\mathrm T\mathrm H$ and inverses realize it up to phase.

Write $U=V e^{i\theta\mathrm Z}V^\dagger$, $D=V e^{i\theta\mathrm Z/2}V^\dagger$,
$E=V(i\mathrm X)V^\dagger$. Then $ED^\dagger E^\dagger=D$ and $U=DED^\dagger E^\dagger$.
Approximate $D,E$ projectively within $\varepsilon/4$ each and use the exact adjoints of those
words. The phases cancel exactly, the determinant is one and telescoping gives error at most
$\varepsilon$.
\end{proof}

\begin{appprop}[{Zero-Ancilla Global-Phase Threshold $d_n$ and Margin Scaling}]
\label{prop:G3}
Put

\begin{gather*}
q_n=2^{\max(4-n,0)},\qquad
 \delta_0=\pi/(q_nN),\\
 d_n=2\sin(\delta_0/2)=2\sin\bigl(\pi/(2\max(16,N))\bigr).
\end{gather*}

Then $T_{\mathrm{vec}}(n,0,\varepsilon)=\infty$ for $\varepsilon\le d_n$. For
$d_n<\varepsilon\le1/2$, let $\eta=\varepsilon-d_n$ and $L_\eta=\log_2(1/\eta)+1$. Then

\[
T_{\mathrm{vec}}(n,0,\varepsilon)=\Theta(4^n L_\eta/n).
\]
\end{appprop}

\begin{proof}
A first nontrivial Pauli projection reduces rank to $N/2$, and subsequent operations
cannot restore full rank. This also excludes resets by refinement, since for a rank-one Choi
matrix all nonzero Kraus vectors are collinear. Only gate words remain. Embedded
$\mathrm T,\mathrm H,\mathrm{CNOT}$ have determinants $\omega^{N/2},(-1)^{N/2},(-1)^{N/4}$
respectively, the last for $n\ge2$. As $\mathrm S=\mathrm T^2$, the group is $\mu_{q_n}$ of
all roots of order dividing $q_n=8/\gcd(8,N/2)$, attained with at most seven $T$ gates.

On the slice $\det U=e^{i\pi/q_n}$, if $\|W-U\|\le\varepsilon$, the principal eigenangles of
$U^\dagger W$ satisfy

\[
|\theta_j|\le\delta=2\arcsin(\varepsilon/2),\qquad
 \left|\sum_j\theta_j\right|\ge\pi/q_n=N\delta_0 .
\]

Indeed the angle sum is an odd multiple of $\pi/q_n$. This excludes $\varepsilon<d_n$. At
equality the angles must all equal the same signed $\delta_0$. Each word covers at most two
targets, whereas the slice is uncountable. Conversely rotate any target by a scalar of angle
at most $\delta_0$ in modulus to reach a permitted determinant at cost at most $d_n$ in norm.
Remove a word realizing this determinant, approximate the remaining special unitary within
$\eta$ by Proposition~\ref{prop:F4} or~\ref{prop:G2}, and restore the word. This gives the upper bound.

Put $\sigma=\operatorname{sign}\sum_j\theta_j$ on this slice. Summing nonnegative deficits
gives

\[
0\le\delta-\sigma\theta_j\le N(\delta-\delta_0)\le2N\eta
\]

since $2\arcsin(x/2)$ has derivative below $2$ on $[0,1/2]$. Hence
$\|W-e^{i\sigma\delta}U\|\le2N\eta$. Centering the interval instead at $\sigma(\delta-N\eta)$
improves this to $N\eta$. This slice represents all unitary channels. If $L_\eta\ge2(n+1)$,
the latter tolerance has precision $L_\eta-n-1\ge L_\eta/2$, so Proposition~\ref{prop:G1} at $m=n$ gives
$1+T_{\mathrm{vec}}=\Omega(SL_\eta/n)$. Otherwise $\eta>1/(2N^2)$, whence

\begin{gather*}
1/N<\sqrt{2\eta}<2\sqrt\eta,\\
 \varepsilon\le\pi/N+\eta\le(2\pi+1)\sqrt{\eta/2}
 \le(2\pi+1)\sqrt\eta .
\end{gather*}

Here $\eta\le1/2$. The middle bound gives $L_\eta\le2L+2\log_2(2\pi+1)$, so Proposition~\ref{prop:G1}
applies at the original tolerance.

To remove the additive one uniformly, consider $AB$ of Proposition~\ref{prop:G2} on the first qubit
tensored with identity. A Clifford within $1/2$ conjugates each Pauli on the remaining bits to
distance at most one from itself. Distinct signed Paulis are at least $\sqrt2$ apart by
normalized Frobenius norm. Thus the Clifford commutes with the remaining matrix algebra and
equals $C\otimes I$. On traceless Paulis $C$ acts by a signed permutation. The rotation
induced by $AB$ about $\mathrm X$ then $\mathrm Z$ through $\pi/4$ each has absolute row
entries
$(1/\sqrt2,1/2,1/2)$ twice and $(0,1/\sqrt2,1/\sqrt2)$ once. Thus the trace of the relative
rotation is at most $\sqrt2+1/2$ by selecting distinct columns. Adding the identity direction
gives
$|\operatorname{tr}(C^\dagger AB)|^2\le3/2+\sqrt2$, since conjugation by $V$ has matrix
$\bar V\otimes V$. Yet distance at most $1/2$ would imply
$\Re\operatorname{tr}(C^\dagger AB)\ge7/4$ since $\|C-AB\|_F^2\le1/2$. This contradiction
proves $T_{\mathrm{vec}}\ge1$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:allwidth}}
\begin{proof}
A common isometry $V$ within $\varepsilon$ of $V_0=zJU$, $|z|=1$, gives half diamond error at
most $\varepsilon$. Even with a reference the output difference
$(V-V_0)XV^\dagger+V_0X(V-V_0)^\dagger$ has trace norm at most $2\varepsilon\|X\|_1$, and
partial trace contracts it by duality. Thus
$T_{\mathrm{ch}}\le T_{\mathrm{proj}}\le T_{\mathrm{vec}}$.

Combining Propositions~\ref{prop:E4}, \ref{prop:F4}, \ref{prop:G1}, and~\ref{prop:G2} gives

\begin{align*}
c_0 F&\le1+T_{\mathrm{ch}} &&(a\ge0),\\
 T_{\mathrm{proj}}&\le C\min\{G,H\} &&(a\ge0),\\
 T_{\mathrm{vec}}&\le C\min\{G,H\} &&(a\ge1).
\end{align*}

Thus $O(H)$ holds for $T_{\mathrm{proj}}$ at $a\ge0$ and $T_{\mathrm{vec}}$ at $a\ge1$.
Proposition~\ref{prop:G3} treats $T_{\mathrm{vec}}$ at $a=0$, where $H$ stays bounded for fixed $n$ as
$\varepsilon\downarrow d_n$.

For $L\ge n$, $G\le2F$, and the width term meets the larger remaining term at
$m_*=SL/\max\{N\sqrt L,L\}=\min\{N\sqrt L,S\}$.
For $m\le K\sqrt{NL}$ it remains to consider $L<n$. Dividing the last two terms of $H$ by
$SL/m$ gives $m/\sqrt{NL}\le K$ and $m/N\le K\sqrt{L/N}<K$ since $L<n<N$, whence
$H\le(1+2K)SL/m\le(1+2K)F$. Since $F\ge L\ge1$, we obtain $1+T=\Theta(F)$ in either regime
(with constants depending only on $K$) for $T_{\mathrm{ch}}$ and $T_{\mathrm{proj}}$ at every
$a\ge0$, and for $T_{\mathrm{vec}}$ at every $a\ge1$; one may omit the additive one for
sufficiently large $SL$. Each unitary channel has an $SU(N)$ representative, giving the
matching lower bound at $m=n$.

Finally $F\le G\le(1+n/L)F\le(n+1)F$. For $T\in\{T_{\mathrm{ch}},T_{\mathrm{proj}}\}$ at any
$a\ge0$, and for $T=T_{\mathrm{vec}}$ at any $a\ge1$ (excluding $T_{\mathrm{vec}}$ at $a=0$,
which diverges near $d_n$), taking base-two logarithms along any sequence with $n\to\infty$,
$m=N^{\gamma+o(1)}$, and $L=N^{\lambda+o(1)}$ for fixed $\gamma,\lambda\ge0$ introduces at most
$O(\log_2(n+1))$ additive uncertainty (since $SL\to\infty$ removes the additive one). Hence in
these domains

\[
\frac{\log_2 T}{n}
 =\max\{2+\lambda-\gamma,\ 1+\lambda/2,\ \lambda\}+o(1).
\]

For $\log_2 L=o(n)$ this is $\max\{2-\gamma,1\}+o(1)$.
\end{proof}

\section{Measurement-Free Pure-Unitary Synthesis and Proof of Theorem~\ref{thm:pure}}
\label{app:H}

\emph{Proof strategy.}---Proposition~\ref{prop:H1} builds a single-layer measurement-free coarse circuit achieving error $\le 1/(64N^2)$ at cost $O(N^{5/4}(n+1)^{5/8})$ by balancing block selection against amplitude amplification. Lemma~\ref{lem:H2} then implements residual correction without controlling $W_c$: a controlled swap routes data into a clean buffer on arm~1 so $W_c$ acts unconditionally on $\ket{0^n}$ to produce a guaranteed nonzero pivot $c=B_{y0}$, yielding exact arm blocks $B$ and $cI$. The proof of Theorem~\ref{thm:pure} closes the optimality converse across target-dependent finite widths via the width-eliminated Bell-port count of Proposition~\ref{prop:G1} and the single-target stabilizer obstruction.

One layer of block selection brings the error below $1/(64N^2)$ without measurements. A second table
supplies all additional precision. This division of labor gives the optimal $T$-count once
$L\ge\sqrt N(n+1)^{5/4}$.

\begin{appprop}[{Single-Layer Pure-Unitary Coarse Synthesis}]
\label{prop:H1}
For every $n\ge1$ and $U\in U(N)$
there is a fixed Clifford+$T$ unitary $W_c$ with clean embedding $J_c$ such that

\[
\|W_cJ_c-J_cU\|\le\frac{1}{64N^2}.
\]

Both its $T$-count and its sufficient clean ancilla budget are $O(N^{5/4}(n+1)^{5/8})$.
\end{appprop}

\begin{proof}
Let $r$ be the largest power of two at most $\sqrt N(n+1)^{1/4}$ and put $b=N/r$. Partition
$U$ into an $r$-by-$r$ array of $b$-dimensional blocks. We first construct a left multiplier
$Q_{\mathrm{flat}}$ for which every block of $V=Q_{\mathrm{flat}}U$ has norm less than $16/\sqrt r$.

\textbf{One layer of mixing.} Let $Q_k$ be independent Haar unitaries of order $b$ and set

\[
Q_{\mathrm{flat}}=
(\mathrm H^{\otimes\log_2 r}\otimes I_b)\operatorname{diag}(Q_1,\ldots,Q_r).
\]

Fix a block $(i,j)$ and unit vectors $x,y\in\mathbb{C}^b$. Then

\[
\sqrt r\,y^\dagger V_{ij}x=\sum_{k=1}^r \sigma_{ik} y^\dagger Q_k U_{kj}x,
\qquad
\sum_k\|U_{kj}x\|^2=1,
\]

where $\sigma_{ik}\in\{-1,1\}$. For a uniform complex unit vector $u$, the real coordinate
$\operatorname{Re}(y^\dagger u)$ has vanishing odd moments and even moments

\[
\frac{1\cdot3\cdots(2h-1)}{(2b)(2b+2)\cdots(2b+2h-2)} .
\]

Indeed, separate the radius and direction of a standard real Gaussian in dimension $2b$ and divide
their moments. This is the real-coordinate form of the sphere calculation in Lemma~\ref{lem:B1} and also works
for $b=1$. The exponential series bounds the moment generating function by $\exp(\lambda^2/(4b))$.
Independence and the sum of squares above give the same bound for each real or imaginary coordinate of
the sum. Consequently

\[
\Pr\{\sqrt r\,|y^\dagger V_{ij}x|\ge u_0\}\le4\exp(-bu_0^2/2).
\]

Two $1/4$-nets of size at most $9^{2b}$ each suffice to bound the norm by twice the largest sampled
modulus, as in Lemma~\ref{lem:B1}. At $u_0=6$ the failure probability is at most $4r^2 9^{4b}e^{-18b}<1$ for
all $n\ge n_0$ (for a sufficiently large threshold $n_0\ge2$, which also ensures $r\ge2$ and hence
$\log_2 r\ge1$ in the main branch) since $b$ grows faster than $\log_2 r$. The slack from 12 to 16 permits a
search over dense finite-precision descriptions using certified strict inequalities. For the finitely
many $n<n_0$, apply Proposition~\ref{prop:F4} to $\operatorname{diag}(U,U^\dagger)\in SU(2N)$ at the stated
tolerance and enlarge the absolute constant.

\textbf{Selection and amplification.} Choose the least odd integer $q\ge16\pi\sqrt r$ and put
$\theta=\pi/(2q)$. Each $A_{ij}=r\sin\theta\,V_{ij}$ has norm at most $1/2$. Complete it to a unitary
of order $2b$ by the one-qubit dilation of Lemma~\ref{lem:C2}. On input block column $j$, prepare a uniform row
index $i$ and apply the completion indexed by $(i,j)$ to the dilation qubit and the within-block
register. Swap the two indices and apply the Walsh transform to the old column. Compression onto zero
for the extra index and dilation qubit gives the block $A_{ij}/r$ at $(i,j)$. Thus the ideal selection
unitary $W$ has

\[
J^\dagger WJ=\sin\theta\,V.
\]

Here $J$ includes all logical auxiliary registers for the operation in question. Set
$R_{\mathrm{zero}}=I-2JJ^\dagger$. For a unit input $x$, write $WJx=\sin\theta\,JVx+\cos\theta\,z_x$
with $z_x\perp\operatorname{ran}J$. The projection of $JVx$ onto $\operatorname{ran}(WJ)$ is
$\sin\theta\,WJx$. Hence on the ordered pair $(JVx,z_x)$ the product
$-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}}$ sends the coefficients $(\sin u,\cos u)$ to
$(\sin(u+2\theta),\cos(u+2\theta))$. The scalar minus sign is exact since
$(\mathrm{X}\mathrm{Z})^2=-I$. With $(q-1)/2$ iterations the output is exactly $JVx$. Applying
$Q_{\mathrm{flat}}^\dagger$ on the data recovers $JUx$.

\textbf{Implementation cost.} For $M$ choices of order $d=b$ or $2b$, use a fixed elimination order with
$O(d^2)$ two-level rotations and basis phases. A two-level unitary is a product of diagonal phases and
two Hadamards on the pair. Indeed, diagonal phases on the left and right make the first row and first
column nonnegative, and orthogonality gives the remaining entry up to a free phase at a zero
off-diagonal entry.
This leaves a real plane rotation after a sign change. Conjugating a diagonal phase by $\mathrm{H}$
gives an $\mathrm{X}$-axis rotation up to phase, and diagonal conjugation changes its axis to
$\mathrm{Y}$.

Here is a linear-cost program for a basis phase $e^{i\phi}$. For $z=e^{i\phi}/2$ the probabilities

\[
\tfrac14+\tfrac12\operatorname{Re}z,\quad
\tfrac14+\tfrac12\operatorname{Im}z,\quad
\tfrac14-\tfrac12\operatorname{Re}z,\quad
\tfrac14-\tfrac12\operatorname{Im}z
\]

on $1,i,-1,-i$ have mean $z$. Store the three inner cumulative probabilities on the grid of mesh
$2^{-p}$ with error at most $2^{-p}$. Enclose each to radius $2^{-p-2}$, round the midpoint and clip
to $[0,1]$. Taking successive maxima restores monotonicity without increasing the error bound. No
exact tie decision is required. Each displaced boundary changes the mean by at most $2\,2^{-p}$. On a
uniform $p$-bit register, compare against these thresholds, apply the corresponding power of
$\mathrm{S}$ on a wire prepared in $|1\rangle$ by $\mathrm{X}$, erase the comparisons, restore the
phase wire and undo the Walsh transform. The zero amplitude differs from $z$ by at most $6\,2^{-p}$.
The scalar case of Lemma~\ref{lem:C1} gives phase-sensitive column error at most $\delta=48\,2^{-p}$ with
$O(p)$ counted gates and clean bits.

This column estimate permits reuse of the same logical register. For unit vectors $u,v$ there is a
unitary taking $u$ to $v$ at distance $\|u-v\|$ from the identity. Write $v=\lambda u+\mu u_\perp$
with $\mu\ge0$ and use the two-dimensional matrix with columns $(\lambda,\mu)$ and
$(-\mu,\bar\lambda)$, extended by the identity. For collinear vectors use a scalar on their line. Thus
each phase circuit is within $\delta$ in operator norm of a unitary acting exactly as required on the
zero sector. The same comparison holds for inverses and controlled direct sums.

Decode the address into $M$ indicator bits by a tree of conjunctions. The $O(d^2p)$ program bits are
binary linear functions of these indicators and load by $\mathrm{CNOT}$ gates. For a two-level
position, an affine Clifford permutation brings the labels to a pair differing only on the last wire.
Compute the common-label test for a Hadamard or the full-label test for a phase, enable the entire
operation, and erase the test before reversing the permutation. This costs $O(n+p)$ per position. Each
enabled elementary gate has constant cost by exact conjunctions. In particular
$C=\mathrm{S}\mathrm{H}\mathrm{T}\mathrm{H}\mathrm{S}^\dagger$ satisfies
$C\mathrm{Z} C^\dagger=\mathrm{H}$, giving controlled-$\mathrm{H}$ by conjugating $\mathrm{CZ}$ on its
target. The address stays fixed through program erasure.

Choose $p=O(n+1)$ large enough that $\delta$ is at most a sufficiently small absolute multiple of
$1/(N^2(q+1)(2b)^2)$. Direct sums take the maximum error over addresses. Telescoping over positions,
the $q$ calls including inverses and the final inverse mixer gives error at most $1/(64N^2)$. Include
the logical phase register in the reflections. All temporary Boolean work is erased exactly. Given
certified entries as in Lemma~\ref{lem:C3}, one may search directly for grid programs passing the strict error
budget with slack, avoiding any test for a zero pivot.

Selection with $M=r^2$, inverse mixing with $M=r$, and each zero reflection cost at most
$O(r^2+b^2(n+1))$ in both resources. The zero test takes a linear number of conjunctions in the number
of wires tested. Uncomputing the test restores its temporary bits. The $T$-count is therefore

\[
O\!\left(\sqrt r\,[r^2+(N/r)^2(n+1)]\right)
=O\!\left(N^{5/4}(n+1)^{5/8}\right).
\]

The workspace is reusable between calls.
\end{proof}

\begin{applemma}[{Coherent Bypass Residual Correction}]
\label{lem:H2}
Let $W_c$ be a pure circuit on $n+a_c$ qubits
with $T$-count $t_c$ and actual compression $B=J_c^\dagger W_cJ_c$ satisfying $\|B-U\|\le1/(16N^2)$.
For every $L\ge1$ there is a measurement-free circuit of isometry error at most $2^{-L}$ with three
unconditional calls to $W_c$ or $W_c^\dagger$. Its $T$-count is at most

\[
3t_c+O\!\left(a_c+N\sqrt{n+L}+n+L\right),
\]

and it uses $O(a_c+N\sqrt{n+L}+n+L)$ clean ancillas.
\end{applemma}

\begin{proof}
The first column of $B$ has norm at least $1-1/(16N^2)$. Choose a row $y$ with $c=B_{y0}$
satisfying $|c|>1/(2\sqrt N)$. The strict inequality permits certified search even in the presence of
ties. Put

\[
E=\frac{N}{c}(U-B),\qquad f=\lceil L\rceil+8 .
\]

Every entry of $E$ has modulus at most $1/(8\sqrt N)$. We will encode an approximation to $E/N$ while
retaining the phase of $c$.

Use the four probabilities of Proposition~\ref{prop:H1} with $z=E_{ij}$ and $p=f$. Each interval has length at
least $3/16$. Let $\widetilde E_{ij}$ be the mean after rounding the three thresholds. Then

\[
\|(\widetilde E-E)/N\|\le\max_{ij}|\widetilde E_{ij}-E_{ij}|
\le6\,2^{-f}.
\]

Prepare a uniform row index, query the thresholds by row and column, and realize the mean as the zero
amplitude on the $f$-bit register, without scalar amplification. Erase the table, swap row and column
and apply the Walsh transform to the old column. The resulting zero block is $\widetilde E/N$.

Prepare a selector with $\mathrm{H}$. On arm zero leave the data in place. On arm one swap them into
an empty $n$-qubit buffer. Apply $W_c$ unconditionally and reverse the conditional swap. On arm one
also translate the buffer by $y$ using bitwise exclusive or. Compression on the buffer and coarse
ancillas now gives $B$ on arm zero and $\langle y|B|0\rangle I=cI$ on arm one. Apply the residual
circuit only on arm one, with fresh logical registers. Erase any enables computed from the selector
before applying the final $\mathrm{H}$ on the selector. Thus the complete unitary $W$ has compression

\[
D=J^\dagger WJ=\tfrac12(B+c\widetilde E/N),
\qquad
\|D-U/2\|\le3\,2^{-f}.
\]

Here $|c|\le1$ by contractivity of $B$. The factorization uses disjoint residual and coarse work
registers. In particular the bypass coefficient is $c$, including its complex phase.

Lemma~\ref{lem:C1} bounds the full error of $(-WR_{\mathrm{zero}}W^\dagger R_{\mathrm{zero}})WJ$ by
$8\|D-U/2\|<2^{-L}$. Reflections include the selector, buffer, coarse workspace and all logical
residual registers. The table has $S=N^2=4^n$ addresses and word size $P=3(f+1)$. Apply Lemma~\ref{lem:E2} with $v=n$ and dyadic capacity the least power of two at least
$\max\{n+1,N\sqrt P,P\}$. Reserve a $P$-bit buffer, XOR each streamed segment into its own
slice before erasing the segment (dropping padding), perform and uncompute the threshold
comparisons, and then invert the entire load while both addresses remain unchanged (using
$P\le A$ extra qubits and a constant number of passes). The lookup and its inverse use
$O(N\sqrt P+P+n)$ in both resources. Only the phase action, routing and basis changes need
enabling, since lookup and erasure may run unconditionally around the enabled phase. These additional
operations take $O(n+f)$ gates of type $\mathrm{T}$ or $\mathrm{T}^\dagger$. Linear-cost reflections
give the claimed bounds.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:pure}}
\begin{proof}
Apply Lemma~\ref{lem:H2} to Proposition~\ref{prop:H1}. Since $N\sqrt n+n=O(N^{5/4}(n+1)^{5/8})$, for every $n\ge1$,
$0<\varepsilon\le1/2$, and $U\in U(N)$ we obtain a single measurement-free circuit whose $T$-count
$T$ and sufficient clean ancilla budget $a_{\mathrm{suff}}$ simultaneously satisfy

\[
\max\{T,a_{\mathrm{suff}}\}
=O\!\left(N^{5/4}(n+1)^{5/8}+N\sqrt L+L\right),
\]

and hence $T_{\mathrm{pure}}(n,\varepsilon)=O(N^{5/4}(n+1)^{5/8}+N\sqrt L+L)$.
The first term is at most $N\sqrt L$ precisely when $L\ge\sqrt N(n+1)^{5/4}$.

For the matching lower bound, note that $T_{\mathrm{pure}}(n,\varepsilon)$ allows the finite
ancilla count $a_U$ to depend on the target $U$. Discarding the $a_U$ workspace qubits of each
successful pure circuit gives a channel within half-diamond distance $\varepsilon$ of $\mathcal U$.
In Proposition~\ref{prop:G1}, both the width-eliminated Bell-port stabilizer-tensor count (which projects out
all $a_U$ discarded qubits and bounds the union of reachable Choi rays across all finite widths
$a\ge0$ at cost at most $t$ by $(t+1)(2\cdot4^{2n+t})^{2n+t}=2^{O((2n+t)^2)}$) and the algebraic
precision bound (which likewise depends only on the contracted $(2n+t')$-qubit stabilizer tensor)
are completely independent of $a_U$; for $\varepsilon<1/2$, compactness of $U(N)$ equivalently
yields a finite subcover with a common width $a_*$ at tolerance $\varepsilon+\eta\le1/2$, letting
$\eta\downarrow0$. Consequently,

\[
1+T_{\mathrm{pure}}(n,\varepsilon)\ge c_0\max\{N\sqrt L,L\}
\]

uniformly for all $n\ge1$ and $0<\varepsilon\le1/2$. Moreover, the single-target stabilizer
obstruction $U_0=(\mathrm{T}\mathrm{H}\mathrm{T})\otimes I_{N/2}$ in the Proof of Theorem~\ref{thm:adaptive}
excludes zero-$T$-gate synthesis at every finite width $a\ge0$ for all $n\ge1$ and
$0<\varepsilon\le1/2$, giving $T_{\mathrm{pure}}(n,\varepsilon)\ge1$ uniformly (just as for
$T_\infty(n,\varepsilon)\ge1$). Hence
$2T_{\mathrm{pure}}(n,\varepsilon)\ge1+T_{\mathrm{pure}}(n,\varepsilon)\ge(c_0/2)(N\sqrt L+L)$,
which drops the additive one uniformly and yields $T_{\mathrm{pure}}(n,\varepsilon)=\Theta(N\sqrt L+L)$
for all $n\ge1$ and $L\ge\sqrt N(n+1)^{5/4}$.
\end{proof}

\section{Deterministic Exact-Arithmetic Verification and Finite-Circuit Certificates}
\label{app:I}

\emph{Proof strategy.}---All asymptotic theorems above reduce to finitely many rational inequalities together with purely analytic concentration and counting arguments. This appendix documents how the accompanying exact-arithmetic verification script certifies those finite rational endpoints and executes 36 finite-circuit full-isometry enclosures ($n=2,3,4$), three exact zero-leakage bypasses, and four deep-precision stress bounds ($f=10,50,257,4096$) without floating-point arithmetic.

The accompanying exact-arithmetic verification script uses integers, rational arithmetic, and integer square roots. It
runs under Python 3.9 or later with assertions enabled and uses only the standard library. All inputs
are fixed. The proofs above supply the reductions to finitely many inequalities.
The enumerations and circuit calculations below certify the indicated instances.

\textbf{Numerical inequalities in Theorems~\ref{thm:adaptive}--\ref{thm:pure}.} For Theorem~\ref{thm:adaptive} the script checks the endpoint and
successive-ratio bounds for the field construction, the eight-segment Gram and projection estimates,
and the rounded schedule of Lemma~\ref{lem:D1}. In particular, the projection errors sum to at most $3/128$,
and $c=33/58$ gives a slope margin of $1/66$. For Theorem~\ref{thm:allwidth} it checks 85,093 segmented table shapes,
5,464 comparisons of the tradeoff bounds, 360 refinements of actual zero blocks and the determinant
thresholds for $1\le n\le256$. Squaring nonnegative quantities and clearing denominators keeps the
comparisons exact. For Theorem~\ref{thm:pure} the script checks the amplification recurrence and finite residual error budgets. The concentration and
counting arguments are analytic.

\textbf{Finite algebra.} The polynomial $x^{24}+x^4+x^3+x+1$ passes the degree-24 Frobenius test and the
gcd tests at degrees 8 and 12. The script checks the dual pullback on $24^3$ basis triples and routes
all $8!$ permutations of an eight-port Bene\v{s} network in both directions. The $\mathbb{F}_4$ tests check the Lucas identity separately, enumerate equal-norm candidates
and reconstruct two constant-statistics tiled levels; the $\mathbb{F}_8$ tests apply the
square-bit filters to a mixed table and track coefficients under these selection conditions (both
omitting $P_2$). Deleting a grouping or misaligning the copies changes the decoded table. Each of
the three feedback phases in Lemma~\ref{lem:A1} has 1,152 witnesses to its necessity among 4,096 cases.
Further tests replay 8,530 Gaussian words and check sparse corrections, cycle commutators and
triangular reflection products.

\textbf{Full-isometry enclosures.} At each $n=2,3,4$, the targets are the identity, bit reversal, the
normalized Walsh transform, $\operatorname{diag}(e^{i\pi/8},1,\ldots,1)$ and two deterministic inputs
to a Haar column construction. These last inputs carry no statistical interpretation. Both the
adaptive and bypass circuits decode coarse programs at $p=19$ and form a correction at $f=38$ from the
executed block. In these finite examples each successive scalar position of a decoded word has its
own initially zero $p$-qubit logical phase register, and the final inverse-mixer program uses
registers disjoint from selection (mutually exclusive choices may share one bank, inverses reuse
their forward registers, and each amplification reflects on all logical work of its base call).
Because the zero projector of each finished register commutes past every later position, the word
compression equals the product of its individual scalar compressions; a length-$E$ word here uses
$pE$ logical phase qubits, whereas the asymptotic shared-register construction of Lemma~\ref{lem:C3} uses
$p$ qubits and is analyzed separately by telescoping. All $3\cdot6\cdot2=36$ compilations certify
phase-sensitive error strictly below $2^{-32}$.

To see what the certificate measures, write $X=WJ$, $D=J^\dagger X$ and $K=I-4D^\dagger D$ before the
final amplification. By Lemma~\ref{lem:C1} the amplified isometry $Y=XK+2JD$ satisfies

\begin{align*}
Z=J^\dagger Y&=3D-4DD^\dagger D,\\
I-Z^\dagger Z&=K(I-D^\dagger D)K,\\
(Y-JU)^\dagger(Y-JU)&=2I-U^\dagger Z-Z^\dagger U.
\end{align*}

The last two matrices are the leakage and error Grams. The program proposals use 64 fractional bits.
With $Q=2^{192}$ the decoded calculation bounds the target and coarse-block errors by $2^{14}/Q$ and
$2^{32}/Q$, respectively. After the table is fixed, the cubic and Gram calculations retain full
integer denominators. If $\widehat e$ denotes the computed error trace, the enclosure gives

\begin{align*}
\|Y-JU\|^2&\le\operatorname{tr}\bigl((Y-JU)^\dagger(Y-JU)\bigr)\\
&\le|\widehat e|+N2^{-140}<2^{-64}.
\end{align*}

Both routes certify positive leakage for each determinant example. A leakage trace below the
uncertainty gives no conclusion of exact vanishing. Three separate integer calculations for $n=2,3,4$ (with routed subroutines of dimensions 16, 32 and
64) take exact-bypass targets $U=P/u$, where $P$ is an $N\times N$ integer matrix satisfying
$PP^{\mathsf T}=u^2I$ and $P_{y0}=1$, with $u=(2,4,4)$ and $y=(0,1,0)$ for $n=(2,3,4)$,
respectively. They prepend a Walsh sandwich on $\log_2(2G)=2n+6$ clean qubits ($G=32N^2$) negating
path zero iff input column $j\ne0$, which attenuates columns $j>0$ by $1-1/G$ while leaving column
$0$ and pivot $c=P_{y0}/u=1/u$ unchanged; combining this coarse block with the residual arm gives
$2D=U$ exactly, hence zero leakage. Further nonnormal examples distinguish exact matches from rounding ties. At
$f=10,50,257,4096$, positive leading minors certify strict error below $2\,2^{-f}$ with positive
leakage.

\textbf{Gate and order checks.} A separate calculation propagates both full input columns through a
one-qubit bypass in dimension 2,048. Equality fails on omitting any one of five registers from the
reflections, conjugating the pivot or substituting a forward call for the middle inverse. Shortening
the phase table gives a further failure in dimension 1,024. The larger examples use the column
identities above. The controlled-$\mathrm{H}$ calculation multiplies the gate word over
$\mathbb{Z}[\omega]$, $\omega=e^{i\pi/4}$, with denominator four from four unnormalized Hadamards. For
the Walsh involution $Q_{\mathrm{W}}=\mathrm{H}^{\otimes 2}$ and diagonal signs $\Delta_1,\Delta_2$, the
un-flattening order test uses

\[
V=Q_{\mathrm{W}}\Delta_1 U\Delta_2 Q_{\mathrm{W}},
\qquad U=\Delta_1 Q_{\mathrm{W}}V Q_{\mathrm{W}}\Delta_2.
\]

Recovery and its adjoint pass all 256 sign pairs. The misordered
$Q_{\mathrm{W}}\Delta_1 V\Delta_2 Q_{\mathrm{W}}$ fails on 248.


\begin{thebibliography}{14}

\bibitem{BourgainGamburd2012}
J.~Bourgain and A.~Gamburd,
A spectral gap theorem in $\mathrm{SU}(d)$,
J.\ Eur.\ Math.\ Soc.\ \textbf{14}(5), 1455--1511 (2012),
\href{https://arxiv.org/abs/1108.6264}{arXiv:1108.6264}.

\bibitem{DawsonNielsen2006}
C.~M.~Dawson and M.~A.~Nielsen,
The Solovay--Kitaev algorithm,
Quantum Inf.\ Comput.\ \textbf{6}, 81--95 (2006),
\href{https://arxiv.org/abs/quant-ph/0505030}{arXiv:quant-ph/0505030}.

\bibitem{FangHeunenWang2026}
W.~Fang, C.~Heunen, and Q.~Wang,
Unitary synthesis with near-optimal $T$-count for near-Clifford unitaries,
\href{https://arxiv.org/abs/2607.12907}{arXiv:2607.12907} (2026).

\bibitem{GossetKothariWu2026}
D.~Gosset, R.~Kothari, and K.~Wu,
Quantum state preparation with optimal $T$-count,
Quantum \textbf{10} (2026); Proc.\ ACM--SIAM Symp.\ Discrete Algorithms (SODA 2026),
\href{https://arxiv.org/abs/2411.04790}{arXiv:2411.04790}.

\bibitem{KMM2013a}
V.~Kliuchnikov, D.~Maslov, and M.~Mosca,
Fast and efficient exact synthesis of single-qubit unitaries generated by Clifford and $T$ gates,
Quantum Inf.\ Comput.\ \textbf{13}, 607--630 (2013),
\href{https://arxiv.org/abs/1206.5236}{arXiv:1206.5236}.

\bibitem{KMM2013b}
V.~Kliuchnikov, D.~Maslov, and M.~Mosca,
Asymptotically optimal approximation of single qubit unitaries by Clifford and $T$ circuits using a constant number of ancillary qubits,
Phys.\ Rev.\ Lett.\ \textbf{110}, 190502 (2013),
\href{https://arxiv.org/abs/1212.0822}{arXiv:1212.0822}.

\bibitem{LiuEtAl2026}
D.~Liu, S.~Zhu, W.~A.~de Jong, D.~Fang, D.~Williams-Young, and C.~Yang,
$T$-efficient unitary synthesis via block-sparse Hamiltonian simulation,
\href{https://arxiv.org/abs/2610.18589}{arXiv:2610.18589} (2026).

\bibitem{LowKliuchnikovSchaeffer2018}
G.~H.~Low, V.~Kliuchnikov, and L.~Schaeffer,
Trading $T$ gates for dirty qubits in state preparation and unitary synthesis,
\href{https://arxiv.org/abs/1812.00954}{arXiv:1812.00954} (2018).

\bibitem{Rosenthal2023}
G.~Rosenthal,
Efficient quantum state synthesis with one query,
\href{https://arxiv.org/abs/2306.01723}{arXiv:2306.01723} (2023).

\bibitem{RossSelinger2016}
N.~J.~Ross and P.~Selinger,
Optimal ancilla-free Clifford+$T$ approximation of $z$-rotations,
Quantum Inf.\ Comput.\ \textbf{16}, 901--953 (2016),
\href{https://arxiv.org/abs/1403.2975}{arXiv:1403.2975}.

\bibitem{Sun2026Unary}
F.~Sun,
Unitary synthesis with a unary tracker,
\href{https://arxiv.org/abs/2611.34740}{arXiv:2611.34740} (2026).

\bibitem{Tan2026}
X.~Tan,
Unitary synthesis with fewer $T$ gates,
PRX Quantum (2026),
\href{https://arxiv.org/abs/2509.25702}{arXiv:2509.25702}.

\bibitem{YuanZhangZi2026}
P.~Yuan, S.~Zhang, and W.~Zi,
Quantum circuit for general unitary: Improved $T$-count via block flattening and dilation,
\href{https://arxiv.org/abs/2608.17846}{arXiv:2608.17846} (2026).

\bibitem{YuanZiZhang2026Exact}
P.~Yuan, W.~Zi, and S.~Zhang,
Exact unitary synthesis: Simultaneously optimal in size and depth-ancilla tradeoff,
\href{https://arxiv.org/abs/2610.07010}{arXiv:2610.07010} (2026).

\end{thebibliography}
\end{document}